%% file: bundles.tex
\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}

\usepackage{tikz,flafter}
\usetikzlibrary{arrows.meta,patterns,calc}
\definecolor{sea}{HTML}{006F83}
\definecolor{fire}{HTML}{B83E0D}
\definecolor{plum}{HTML}{7041A0}
\definecolor{ink}{HTML}{30445A}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdfauthor={Haibo Lu},
 pdftitle={Spectral bundles and slow manifolds for fast reactions with fixed cross diffusion}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}

\newtheorem{con}[thm]{Construction}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathcal A}

\newcommand{\LL}{\mathcal L}

\newcommand{\NN}{\mathcal N}

\newcommand{\SSS}{\mathcal S}

\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\D}{\mathrm D}
\newcommand{\di}{\,\mathrm d}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert #1\rVert}
\newcommand{\no}[2]{\lVert #1\rVert_{#2}}

\newcommand{\hd}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\stp}[2]{\hd{Step #1. #2}}
\newcommand{\pt}[1]{\par\noindent\textbf{(#1)}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Spectral bundles and slow manifolds]{Spectral bundles and slow manifolds for fast reactions with fixed cross diffusion}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{3 January 2027}
\tikzset{
  study/.style={x=1mm,y=1mm,font=\small,text=ink,draw=ink,line width=.6pt,
    line cap=round,line join=round,>={Stealth[length=2mm,width=1.6mm]},
    every node/.style={draw=none,inner sep=1pt}},
  head/.style={font=\small\bfseries},
  axis/.style={->,draw=ink,line width=.55pt},
  tick/.style={draw=ink!75,line width=.5pt},
  guide/.style={draw=ink!45,line width=.48pt,densely dashed},
  thinlead/.style={draw=ink!80,line width=.5pt},
  stroke/.style={line width=1.1pt},
  map/.style={->,line width=.8pt}}
\input{vertices}
\begin{document}
\begin{abstract}
We study fast reactions with affine relaxation, nonlinear kinetics
and fixed cross diffusion on the cubic three-torus. We assume
that the reduced diffusion and the full principal decay matrix
at every positive frequency have spectra in the open right
half-plane. We characterize which coefficients of the current
slow field parametrize locally invariant $C^1$ graphs through
equilibrium with uniformly bounded slopes and uniform positive
normal domination as the rank grows. For reaction time $\eps$,
our tests cover transverse positive levels with uniformly
conditioned eigenbases and growing rates $o(\eps^{-1})$.
With free coordinates we determine the attainable rank scales. Identical
dispersion relations and reduced heat equations can yield
different sharp rank exponents. In a nonlinear family with
parabolic limit, a three-mode collision sharply bounds the
common Fourier cutoff even for invariant Lipschitz graphs
through equilibrium on a fixed ball. We compare flows and first
variations after separating the initial layer.
\end{abstract}
\maketitle
\input{introduction}
\input{test}
\input{rank}
\input{necessity}
\input{construction}
\input{selection}
\input{collision}
\input{arithmetic}

\input{limits}
\input{endpoint}
\input{orders}
\input{recovery}
\input{references}

\end{document}

%% file: vertices.tex
\def\verticalFast{%
  (0.00000,36.42771) (0.86000,36.38938) (1.72000,36.35128) (2.58000,36.31341)%
  (3.44000,36.27576) (4.30000,36.23834) (5.16000,36.20115) (6.02000,36.16418)%
  (6.88000,36.12743) (7.74000,36.09091) (8.60000,36.05461) (9.46000,36.01854)%
  (10.32000,35.98268) (11.18000,35.94705) (12.04000,35.91164) (12.90000,35.87645)%
  (13.76000,35.84148) (14.62000,35.80673) (15.48000,35.77220) (16.34000,35.73789)%
  (17.20000,35.70380) (18.06000,35.66993) (18.92000,35.63627) (19.78000,35.60283)%
  (20.64000,35.56960) (21.50000,35.53660) (22.36000,35.50380) (23.22000,35.47123)%
  (24.08000,35.43886) (24.94000,35.40672) (25.80000,35.37478) (26.66000,35.34306)%
  (27.52000,35.31155) (28.38000,35.28025) (29.24000,35.24917) (30.10000,35.21829)%
  (30.96000,35.18763) (31.82000,35.15718) (32.68000,35.12693) (33.54000,35.09690)%
  (34.40000,35.06708) (35.26000,35.03746) (36.12000,35.00805) (36.98000,34.97885)%
  (37.84000,34.94986) (38.70000,34.92107) (39.56000,34.89249) (40.42000,34.86412)%
  (41.28000,34.83595) (42.14000,34.80799) (43.00000,34.78023) (43.86000,34.75267)%
  (44.72000,34.72532) (45.58000,34.69817) (46.44000,34.67123) (47.30000,34.64448)%
  (48.16000,34.61794) (49.02000,34.59160) (49.88000,34.56546) (50.74000,34.53953)%
  (51.60000,34.51379) (52.46000,34.48825) (53.32000,34.46291) (54.18000,34.43777)%
  (55.04000,34.41283) (55.90000,34.38809) (56.76000,34.36355)%
}
\def\receiverSlow{%
  (0.00000,0.00000) (0.87135,0.38579) (1.73542,0.76974) (2.59219,1.15184)%
  (3.44167,1.53210) (4.28385,1.91052) (5.11875,2.28710) (5.94635,2.66185)%
  (6.76667,3.03475) (7.57969,3.40583) (8.38542,3.77508) (9.18385,4.14250)%
  (9.97500,4.50809) (10.75885,4.87186) (11.53542,5.23381) (12.30469,5.59395)%
  (13.06667,5.95226) (13.82135,6.30876) (14.56875,6.66345) (15.30885,7.01633)%
  (16.04167,7.36740) (16.76719,7.71667) (17.48542,8.06413) (18.19635,8.40979)%
  (18.90000,8.75365) (19.59635,9.09572) (20.28542,9.43599) (20.96719,9.77447)%
  (21.64167,10.11116) (22.30885,10.44607) (22.96875,10.77919) (23.62135,11.11052)%
  (24.26667,11.44008) (24.90469,11.76786) (25.53542,12.09386) (26.15885,12.41809)%
  (26.77500,12.74055) (27.38385,13.06124) (27.98542,13.38016) (28.57969,13.69732)%
  (29.16667,14.01272) (29.74635,14.32636) (30.31875,14.63824) (30.88385,14.94836)%
  (31.44167,15.25674) (31.99219,15.56336) (32.53542,15.86824) (33.07135,16.17137)%
  (33.60000,16.47276) (34.12135,16.77240) (34.63542,17.07031) (35.14219,17.36649)%
  (35.64167,17.66093) (36.13385,17.95364) (36.61875,18.24462) (37.09635,18.53387)%
  (37.56667,18.82140) (38.02969,19.10721) (38.48542,19.39130) (38.93385,19.67368)%
  (39.37500,19.95434) (39.80885,20.23328) (40.23542,20.51052) (40.65469,20.78606)%
  (41.06667,21.05988) (41.47135,21.33201) (41.86875,21.60243) (42.25885,21.87116)%
  (42.64167,22.13820) (43.01719,22.40354) (43.38542,22.66719) (43.74635,22.92916)%
  (44.10000,23.18943) (44.44635,23.44803) (44.78542,23.70495) (45.11719,23.96019)%
  (45.44167,24.21375) (45.75885,24.46565) (46.06875,24.71587) (46.37135,24.96442)%
  (46.66667,25.21131) (46.95469,25.45654) (47.23542,25.70010) (47.50885,25.94201)%
  (47.77500,26.18226) (48.03385,26.42086) (48.28542,26.65781) (48.52969,26.89311)%
  (48.76667,27.12677) (48.99635,27.35878) (49.21875,27.58916) (49.43385,27.81789)%
  (49.64167,28.04499) (49.84219,28.27046) (50.03542,28.49430) (50.22135,28.71650)%
  (50.40000,28.93709) (50.57135,29.15605) (50.73542,29.37339) (50.89219,29.58911)%
  (51.04167,29.80322) (51.18385,30.01571) (51.31875,30.22660) (51.44635,30.43587)%
  (51.56667,30.64354) (51.67969,30.84961) (51.78542,31.05408) (51.88385,31.25695)%
  (51.97500,31.45822) (52.05885,31.65790) (52.13542,31.85599) (52.20469,32.05250)%
  (52.26667,32.24742) (52.32135,32.44075) (52.36875,32.63251) (52.40885,32.82269)%
  (52.44167,33.01129) (52.46719,33.19832) (52.48542,33.38378) (52.49635,33.56767)%
  (52.50000,33.75000)%
}
\def\receiverFast{%
  (0.00000,45.00000) (0.87135,44.98764) (1.73542,44.97401) (2.59219,44.95909)%
  (3.44167,44.94290) (4.28385,44.92542) (5.11875,44.90665) (5.94635,44.88659)%
  (6.76667,44.86525) (7.57969,44.84261) (8.38542,44.81867) (9.18385,44.79344)%
  (9.97500,44.76691) (10.75885,44.73907) (11.53542,44.70994) (12.30469,44.67949)%
  (13.06667,44.64774) (13.82135,44.61468) (14.56875,44.58030) (15.30885,44.54461)%
  (16.04167,44.50760) (16.76719,44.46927) (17.48542,44.42962) (18.19635,44.38865)%
  (18.90000,44.34635) (19.59635,44.30272) (20.28542,44.25776) (20.96719,44.21147)%
  (21.64167,44.16384) (22.30885,44.11487) (22.96875,44.06456) (23.62135,44.01291)%
  (24.26667,43.95992) (24.90469,43.90558) (25.53542,43.84989) (26.15885,43.79285)%
  (26.77500,43.73445) (27.38385,43.67470) (27.98542,43.61359) (28.57969,43.55112)%
  (29.16667,43.48728) (29.74635,43.42208) (30.31875,43.35551) (30.88385,43.28758)%
  (31.44167,43.21826) (31.99219,43.14758) (32.53542,43.07551) (33.07135,43.00207)%
  (33.60000,42.92724) (34.12135,42.85103) (34.63542,42.77344) (35.14219,42.69445)%
  (35.64167,42.61407) (36.13385,42.53230) (36.61875,42.44913) (37.09635,42.36457)%
  (37.56667,42.27860) (38.02969,42.19123) (38.48542,42.10245) (38.93385,42.01226)%
  (39.37500,41.92066) (39.80885,41.82765) (40.23542,41.73323) (40.65469,41.63738)%
  (41.06667,41.54012) (41.47135,41.44143) (41.86875,41.34132) (42.25885,41.23977)%
  (42.64167,41.13680) (43.01719,41.03240) (43.38542,40.92656) (43.74635,40.81928)%
  (44.10000,40.71057) (44.44635,40.60041) (44.78542,40.48880) (45.11719,40.37575)%
  (45.44167,40.26125) (45.75885,40.14529) (46.06875,40.02788) (46.37135,39.90902)%
  (46.66667,39.78869) (46.95469,39.66690) (47.23542,39.54365) (47.50885,39.41893)%
  (47.77500,39.29274) (48.03385,39.16507) (48.28542,39.03594) (48.52969,38.90532)%
  (48.76667,38.77323) (48.99635,38.63965) (49.21875,38.50459) (49.43385,38.36804)%
  (49.64167,38.23001) (49.84219,38.09048) (50.03542,37.94945) (50.22135,37.80693)%
  (50.40000,37.66291) (50.57135,37.51739) (50.73542,37.37036) (50.89219,37.22183)%
  (51.04167,37.07178) (51.18385,36.92023) (51.31875,36.76715) (51.44635,36.61257)%
  (51.56667,36.45646) (51.67969,36.29883) (51.78542,36.13967) (51.88385,35.97899)%
  (51.97500,35.81678) (52.05885,35.65304) (52.13542,35.48776) (52.20469,35.32094)%
  (52.26667,35.15258) (52.32135,34.98269) (52.36875,34.81124) (52.40885,34.63825)%
  (52.44167,34.46371) (52.46719,34.28762) (52.48542,34.10997) (52.49635,33.93077)%
  (52.50000,33.75000)%
}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}
Consider a reaction that relaxes $u$ towards $Hv$ on a time
scale $\eps$, while the field $v$ has no fast reaction.
In a reaction--diffusion system, short waves of $v$ can decay
on the time scale of $u$. One approach to constructing a slow
manifold is to prescribe only part of $v$ at the current time
\cite[\S5]{HK}, \cite[Theorem 3.1]{KS}.
Which coefficients can one prescribe when the flux of each
field also involves the gradient of the other?

On the periodic cube $\T^3=(\R/2\pi\Z)^3$ we consider
\[
 z_t=D\Delta z+\eps^{-1}\mathcal R z+F(x,z),\qquad
 z=\binom uv,\qquad \mathcal R z=\binom{-A(u-Hv)}{0},
\]
where $u$ and $v$ may have any fixed finite numbers of components.
The diffusion matrix $D$ is constant, symmetric and positive
definite, with a cross block independent of $\eps$. The matrix
$A$ has its spectrum in the open right half-plane, and $F$ is
smooth, may be nonlinear in both rows, and vanishes at zero.
With $Kv=(Hv,v)$ and $V(u,v)=v$, the reduced diffusion is
$S=VDK$. We assume that $S$ and the full decay matrix
\begin{equation}\label{introB}
 B(\rho)=\rho D-\mathcal R,\qquad \rho=\eps|k|^2>0
\end{equation}
have spectra in the open right half-plane for every $\rho>0$.
On a Fourier wave $k$, the principal decay rates are
the real parts of the eigenvalues of $B(\rho)$ divided by $\eps$.
The eigenvectors determine how the two physical fields combine
in each mode. For instance, a simple eigenline can have rate
exactly $|k|^2$ yet lose its entire $v$ component at a finite
value of $\rho$, even for a parabolic limit with $S=1$
(Section~\ref{sec:vertical}).

\subsection{Coordinates, gaps and dimension}
Our graphs are parametrized by $p=Pv$, where $P$ is an orthogonal
projection onto a finite-dimensional space of slow trigonometric
polynomials. The graph specifies the fast field and all omitted
slow coefficients. Both its domain and its slope are measured
in $H^4$. By normal domination with relative exponent $\beta>0$
we mean a bound $C e^{-\beta t}$ on the product of two norms,
the forward norm on the quotient by the tangent space and
the inverse norm on the tangent space. We seek bounds uniform
as $\eps\to0$ and the rank grows.

Let $\Lambda$ denote the principal rate at the requested rank,
counting all multiplicities, and suppose $\eps\Lambda\to\theta$.
Consider first a regular level $\theta>0$. This includes simple
real rates crossing $\theta$ transversally at
distinct positive radii, with no eigenvalue of real part $\theta$
at $\rho=0$. We also treat semisimple groups, complex conjugate
pairs, and $\theta=0$ under a corresponding condition on the slow
branches. Two distinct selection questions arise.

\begin{itemize}
\item For \emph{given} projections, Theorem~\ref{A}
characterizes the existence, on some fixed neighborhood of zero,
of locally invariant $C^1$ graphs through zero with uniformly
bounded slopes and uniform positive normal domination. On a band
of principal rates about $\Lambda$, we add the compression of
$M(x)=\D_zF(x,0)$ to the principal generator. A real shift
$\lambda$ with $|\lambda-\Lambda|=O(1)$ must give exponential
decay backwards on the spectral subspace for positive real parts
and forwards on that for negative real parts, with no spectrum
on the imaginary axis. Let $E$ be the direct
sum of this positive subspace and \emph{all} principal modes
strictly below the band. The second test asks whether
$PV|_E:E\to\ran P$ has a bounded inverse \eqref{lift}.
Both tests require uniform bounds as the band matrices grow.
\item When the coordinates may be chosen freely,
Theorem~\ref{exists} supplies a criterion in terms of
\eqref{introB} alone. At a positive regular level, the projection
$V$ must be injective on the sum of all generalized eigenspaces
of $B(\rho)$ with real parts at most $\theta$ at every $\rho\ge0$.
This condition suffices for every smooth $F$ as above on a
sufficiently small fixed ball, and the principal rate can be
placed within bounded distance of $\theta/\eps$ for every
sufficiently small $\eps$.
\end{itemize}

In either setting, the leading dimension for $\theta>0$ is
\[
 2\pi\eps^{-3/2}\int_0^\infty
       \sqrt\rho\,\#\{\zeta\in\spec B(\rho):\Re\zeta<\theta\}
                    \di\rho ,
\]
where the count includes algebraic multiplicities.
On a prescribed ball Theorem~\ref{ball} gives a sufficient test
using the spatial mean of $\D_zF(x,Kv(x))$ in left and right
frames at each crossing. We compare the corrected rates on fixed
invariant summands at the \emph{same} slow field $v$. Under the
gap and wave separation hypotheses the absolute normal decay
rate is at least $\Lambda-O(1)$. If the observed coordinates
stay inside the chart with a fixed margin and the initial graph
error is small, one graph trajectory with adjusted initial data
tracks the solution. The auxiliary and original vector fields
agree on a neighborhood of the graph.

Theorem~\ref{necessaryfast} bounds every limiting level
$\theta$ by $\min\Re\spec A$. If $D$ and $\mathcal R$ are
self-adjoint in a common inner product, this upper bound is
attained even with coincident rates (Corollary~\ref{attainedmetric}).
More generally, suppose the modes meeting the cutting line
have uniformly conditioned eigenbases up to and across it and
their real parts cross with nonzero derivatives. Equality at
zero frequency is allowed. By Theorem~\ref{attained}, attainment
as a limiting level is then equivalent to a uniform lower bound
for $V$ on the spectral spaces strictly below the line.

\subsection{Which ranks are attainable below the fast time scale?}
When $\eps\Lambda\to0$, the attainable ranks depend on the
Taylor expansion of \eqref{introB} on the slow space issuing
from the kernel of $B(0)$. Beginning with the linear term $\rho S$,
we split each block according to the distinct eigenvalues of its
first nonscalar Taylor coefficient and repeat as long as that
coefficient is diagonalizable. Let $p$ be the lowest order at
which a nondiagonalizable coefficient occurs. By
Theorem~\ref{subcritical}, the sharp restriction on a growing
rate scale for graphs through zero with uniformly bounded slopes
and uniform positive normal domination is
\[
 s_p(\Lambda):=\eps^{p-1}\Lambda^p=O(1).
\]
If no defective coefficient appears, every growing subcritical
scale is attainable. At every admissible scale we also obtain a
finite matrix test for prescribed coordinates. In \eqref{path},
two systems sharing the same $D$, the same eigenvalues of
$B(\rho)$ at every $\rho$, and $S=I$ nevertheless exhibit sharp
rank scales $\eps^{-3/4}$ and $\eps^{-9/8}$. Even a bounded
defective term can alter the optimal relative domination
exponent, and Theorem~\ref{jetoptimal} combines that term with
the linearized kinetics to compute the exponent on specified
scales.

If $s_p(\Lambda)\to\infty$ along a subsequence, we shift the
linearized generator by $\Lambda I$ and use physical time
$t=\tau/s_p(\Lambda)$. Prescribing some components at the
terminal time and others initially gives separate bounds on
the inverse tangent and the adjoint normal evolution. Two waves
approaching the cutting line from opposite sides would then give
a bounded exponential for a nontrivial Jordan block on the
imaginary axis. When $s_p(\Lambda)$ stays bounded, we can
instead include the matrix remainder in the band compression.

\subsection{How a graph can fail}
In the two-component linear example of Section~\ref{sec:collision},
two real eigenvalues coalesce and become a conjugate pair.
We retain one eigenline per observed wave, with conjugate
choices on opposite waves. The resulting real graphs admit
uniform tracking even at the collision. At any observed wave
with nonreal eigenvalues, the retained and omitted lines have
the same decay rate, precluding positive normal domination.

In Theorem~\ref{collision} a third rate meets the pair.
For the nonlinear system \eqref{example} on the unit ball, suppose
$P$ retains all constant slow fields. Let $J_{\rm all}$ denote
the largest Fourier energy through which all slow components
are retained. For invariant Lipschitz graphs through zero the
sharp limiting upper bound on $\eps J_{\rm all}$ is $1/4$,
without any attraction or common slope bound.
At the first Fourier energy $j\ge1/(4\eps)$ we tune a conserved
mean $s$ so that $a(s)=\eps^{-1}+12\sin^2(\pi s)=4j$.
Any such graph retaining all slow components through $j$ would
contain the corresponding equilibrium. There a nonzero transfer
produces a Jordan chain of length three. An invariant plane
would need three directions per independent amplitude of the
field supplying the transfer, with only two slow fields in the
block. Theorem~\ref{ball} gives graphs below the collision
on the same ball. Contact near zero matters. Proposition~\ref{unanchored}
gives graphs at larger cuts whose solutions exit the chart
within $O(\eps)$ time.

\subsection{Curvature and the singular limit}
At regular levels, Theorem~\ref{optimal} determines the supremal
relative exponent on the scales in Definition~\ref{position}. For
instance, at reduced speeds $1$ and $2$ the optimal exponent for
\eqref{curved} is $2+\kappa/4$ when
$\eps\Lambda^2\to\kappa\in[0,4]$. Although $\eps\Lambda\to0$,
the second Taylor coefficient of the inverse dispersion curve
shifts one family of Fourier energies relative to the other.

Let $z_0,v_0$ be bounded $C^1$ data maps into $H^4$ with
$Vz_0=v_0$ and $V\D z_0=\D v_0$ on the inputs under study.
We compare the full solution with the lift by $K$ of the
reduced solution on a fixed interval with a common reduced
$H^4$ bound. We subtract the difference of the linear evolutions,
$U_\eps(t)z_0-Ke^{tS\Delta}v_0$, where $U_\eps$ solves the
homogeneous full equation ($F=0$). By Proposition~\ref{flow}, the
remainder and its first variations through matching data are
$O(\eps)$ in $H^4$. This initial layer can persist on the fast
time scale even when $z_0=Kv_0$.

For the graphs $\Gamma$ in Theorem~\ref{limits}(1) we compare
$v\mapsto\Gamma(Pv)$ with $Kv$ on a slightly smaller ball.
The error in values and first derivatives from $H^4$ to $H^2$
is comparable to $\nm{I-P}_{H^4\to H^2}$. For cuts retaining
all slow components through $c\Lambda$ and none above $C\Lambda$,
the graph flow from $\Gamma(Pv_0)$ differs from the lifted
reduced flow from $v_0$ by $O_T(\eps+\Lambda^{-1})$ in this
norm under the reduced bound and the interior condition
\eqref{interior}. If diffusion fails to preserve the critical
plane, such cuts also give a lower bound of order
$\min(1,\eps\Lambda)$ for the supremum of
$\nm{\Gamma(p)-Kp}$ in $H^4$. The corresponding lower bound
relative to $KV\Gamma(p)$ requires a uniform $H^4$ value bound
on the graph.

\subsection{Relation to earlier work}
Hummel and Kuehn \cite[Proposition 5.2]{HK} use a split of
the slow space and backward histories. Kuehn and Sulzbach
\cite[\S3.1, (Y7)]{KS} impose a quantitative gap condition
and ask about existence when it fails \cite[\S4]{KS}.
Here we fix the singular relaxation and ask which physical
observations admit graphs with uniform estimates. Sulzbach
\cite[Theorem 4.6]{JS} applies fast--slow splitting to a
Holling type II reduction. The thin-domain
construction also uses spectral separation
\cite[Remark 4.11, Theorem 4.25]{Thin}. The spectral
renormalization of \cite[Theorems 3.2, 4.5, 8.3]{Ren}
gives exact manifolds for equations with extra high-mode
damping and an approximate comparison with the original
semiflow. The same work discusses a natural gap for the
original system and compares two graphs on the projected
attractor of a scalar periodic equation
\cite[Remark 5.3, Proposition 5.4]{Ren}. The graphs here
solve the unaltered equations in their physical charts.

In the nonlinear results of Desvillettes, Kuehn, Sulzbach,
Tang and Tran \cite[(1.5), (S1), (G), Theorems 2.1--2.2]{DKSTT},
the cross coefficient tends to zero. Their Remark~3.2 relates
this hypothesis to the non-self-adjoint operator. Their linear
Fourier calculation \cite[\S5.1, (5.1)--(5.2), Remarks 5.1--5.2]{DKSTT}
already permits a fixed cross coefficient $\delta$.
In normalized difference and sum coordinates the diffusion
in that example has diagonal entries $d+\delta/2$ and cross
entry $\delta/2$, with $A=2$ and $H=0$.
For the equal diffusivities of \cite[(2.1), Theorem 3.3]{KLS},
the same linear map at every wave lifts the slow coefficient
to the attracting invariant line. Fast-reaction limits leading
to cross diffusion include the subsequential convergence of
very weak solutions in \cite[Theorem 3]{DDJ}. The relation to
diffusion-driven instability is studied in \cite{BS}. Here the
graph must exist at positive $\eps$.

In chemical kinetics Mengers and Powers \cite{MP} study slow
invariant manifolds after Galerkin projection. Engel, Hummel
and Kuehn \cite[Theorem 3.1]{EHK} compare slow manifolds
constructed directly and by Galerkin approximation.
For a linear kinetic equation Kogelbauer and Karlin
\cite[\S6, Remark 6.3]{KK} describe a change from spectral
to macroscopic coordinates and critical wave numbers.

Mallet-Paret and Sell \cite{MS} developed the method of
spatial averaging for inertial manifolds.
We use the separation of waves and compression
of multiplication operators familiar from
\cite[Theorem 4.2, Propositions 6.1--6.2]{KLSZ}. For the complex
Ginzburg--Landau equation, Kostianko \cite[Theorem 1.1]{Kostianko}
uses spatial and temporal averaging for bi-Lipschitz Ma\~n\'e
projections. Kostianko, Sun and Zelik
\cite[Theorem 1.1, \S3]{KSZ} use it for inertial manifolds.
The change of variables for conjugate modes in
Section~\ref{sec:selection} uses the same oscillation mechanism.
For a different operator with Jordan blocks, Kostianko and
Zelik \cite[Theorems 1.1--1.2]{KZ} give sharp conditions for
inertial manifolds under classes of Lipschitz perturbations.
The obstruction in Theorem~\ref{subcritical} applies to each
fixed smooth kinetic term, including zero.
Anikushin \cite[Theorem 7]{Ani} obtains an indefinite
quadratic form from an exponential dichotomy and a frequency
inequality. Romanov \cite[Lemmas 3.2--3.3]{Rom} uses spectral counts
at equilibria to obstruct normal hyperbolicity. Here a
prescribed physical projection and uniform estimates across a
family of ranks enter in addition to the count.

The closest antecedents are the unpublished manuscripts
\cite{LuScalar,LuClusters} on scalar and block-diagonal diffusion.
They already give exact graphs in current slow coordinates
and single-orbit tracking. We use their mixed boundary
estimates, jump argument, arithmetic selection and passage
from a Lipschitz graph to linear spaces. They allow more
general singular reaction branches. We give the arguments
needed for the common class here. Cross diffusion changes
the principal spaces, the passage from domination to a
uniform splitting, the arithmetic translations and the
initial layer. Section~\ref{sec:recovery} identifies the common
results when the cross block vanishes. The fold problem of
\cite[\S6]{Fold} and the questions about Galerkin resolution
in \cite{LuFold,LuT} concern passage through a loss of fast
stability on an interval. Here the reaction branch remains
attracting and the rank counts current coordinates of the PDE.

\hd{Organization}
Sections~\ref{sec:test}--\ref{sec:rank} formulate the two
tests \eqref{exp}--\eqref{lift} and derive rank and projection
restrictions even at singular levels. The proof of
Theorem~\ref{A} recovers the tested space from the invariant
tangent in Section~\ref{sec:necessity} and uses its physical
inverse to prescribe terminal coordinates in
Section~\ref{sec:construction}. Section~\ref{sec:selection}
constructs the projections used in the collision analysis
of Section~\ref{sec:collision} and the rate optimization of
Section~\ref{sec:arithmetic}. Section~\ref{sec:limits}
compares graphs and flows with the critical limit.
Sections~\ref{sec:endpoint} and~\ref{sec:orders} extend
selection to coincident and defective rates.
Section~\ref{sec:recovery} determines the slope infimum
and recovers the common results for separate diffusion blocks.

\hd{Conventions and notation}
Write $\av f$ for the spatial mean on $\T^3$ and $j=|k|^2$ for
the energy of a wave $k\in\Z^3$. We use the norms
\[
 \no f s^2=\sum_{k\in\Z^3}(1+|k|^2)^s|\widehat f(k)|^2,\qquad
 \widehat f(k)=\av{e^{-ik\cdot x}f(x)},\qquad \nm f=\no f4 .
\]
For real fields, opposite nonzero waves together account for a
sine and a cosine. Matrix norms use Euclidean lengths unless
otherwise specified. Spaces are real, with
complexification for spectral calculations. For a
conjugation-invariant subset of the spectrum, the real spectral
subspace is the real form of the sum of its complex generalized
eigenspaces. We write $\sym$ for the Hermitian part.
Constants $C,c>0$ may change at each use and are uniform in
the small parameter along the specified families. For nonnegative
quantities we write $f\asymp g$ when $cg\le f\le Cg$.

%% file: test.tex
\section{A test for prescribed coordinates}\label{sec:test}
The test uses a band of bounded width in physical decay rate.
Its spatial frequencies need not form a single annulus. At a
given wave vector even the part strictly below this band can
involve both fields. We first specify the class of equations
and define graphs in the physical coordinates.

\subsection{Physical fields and invariant graphs}
We work with the system
\begin{equation}\label{pde}
 z_t=\A_\eps z+F(x,z),\qquad
 \A_\eps=D\Delta+\eps^{-1}\mathcal R,\qquad
 z=\binom{u}{v},\qquad
 \mathcal R=\begin{pmatrix}-A&AH\\0&0\end{pmatrix}.
\end{equation}
Here $u\in\R^l$ and $v\in\R^m$ pointwise, $l,m\ge1$ are fixed,
and all matrices are real and constant. We assume that
$D=D^{\mathsf T}>0$ and $A$ is positive stable (all eigenvalues
have positive real part). The function $F$ is smooth on
$\T^3\times\R^{l+m}$ with
$F(x,0)=0$. Translation by a constant equilibrium accommodates
an affine branch. We write
\begin{equation}\label{maps}
 K=\binom H I,\qquad V=(0,I),\qquad Y=(I,-H),\qquad
 S=VDK,\qquad B(\rho)=\rho D-\mathcal R .
\end{equation}
Our stability assumptions are
\begin{equation}\label{stable}
 S\ \text{is positive stable},\qquad B(\rho)\ \text{is positive stable for every }\rho>0 .
\end{equation}
Substituting $z=Kv$ into the slow row yields
\begin{equation}\label{limit}
 v_t^0=S\Delta v^0+V F(x,Kv^0).
\end{equation}
The second condition in \eqref{stable} tests the full system on
the reaction scale. Both conditions reduce to real polynomial
inequalities, for instance by excluding roots of the
characteristic polynomials with nonpositive real part. For
algebraic data we invoke effective real quantifier elimination
\cite[\S2.1, Theorem 2.27]{Basu}, which reduces finite formulas
built from real polynomial equalities and inequalities, Boolean
operations, and real quantifiers to quantifier-free formulas.
Only a bounded interval of $\rho$ needs to be checked, since
$\sym B(\rho)\ge(\rho\min\spec D-\nm{\mathcal R})I$.

Let $\X=H^4(\T^3,\R^{l+m})$ and $\Y=H^4(\T^3,\R^m)$, and denote
by $B_R$ the open ball of radius $R$ about zero in $\Y$. Let $P$
be any nonzero real orthogonal projection in $\Y$ with finite
Fourier support, meaning that its range is spanned by finitely
many trigonometric polynomials. It may mix wave vectors. We set
$\pi=PV$.

\begin{defn}\label{graphs}
A graph on $P B_R$ is a map $\Gamma:P B_R\to\X$ with
$\pi\Gamma(p)=p$. Its coordinates are the present coefficients
$p=Pv$. It is locally forward invariant if a solution starting on
it stays on it while its coordinates stay in the chart. For a
germ through zero it suffices to have this property locally at zero.
On a $C^1$ graph we denote the tangent evolution by $T(t)$ and the
induced evolution between the Hilbert quotients by the tangent
spaces by $N(t)$. A family has uniform normal domination with
relative exponent $\beta>0$ if
\begin{equation}\label{dom}
 \nm{N(t)}\,\nm{T(t)^{-1}}\le C e^{-\beta t}
\end{equation}
along graph trajectories in the charts with a common constant.
At zero \eqref{dom} is required for all $t\ge0$.
\end{defn}

Where we allow $\beta=0$ in \eqref{dom}, we require only a
uniformly bounded product. Positive normal domination always
means $\beta>0$. Since $V\mathcal R=0$, the exact equation on
a locally invariant graph is
\begin{equation}\label{base}
 \dot p=PV D\Delta\Gamma(p)+PV F(x,\Gamma(p)).
\end{equation}
The first term includes the cross flux. Because $P$ has finite
Fourier support, the operator $PVD\Delta$ extends to a bounded
map from $\X$ to $\ran P$ for each fixed $P$. Hence \eqref{base}
is a finite-dimensional $C^1$ ODE whenever $\Gamma$ is $C^1$,
which justifies the tangent inverse in \eqref{dom}. A decay bound on
$N$ alone measures absolute attraction of variations. Tracking
means approximation by a single graph orbit,
possibly with adjusted initial coordinates.

The measurement in \eqref{base} is part of the problem.
Under a change of variables $\tilde z=Tz$ with $T$ an
invertible constant matrix, we use $\tilde D=TDT^{-1}$,
$\tilde{\mathcal R}=T\mathcal R T^{-1}$,
$\tilde F(x,\tilde z)=TF(x,T^{-1}\tilde z)$ and
\[
 \tilde K=TK,\qquad \tilde V=VT^{-1},\qquad
 \tilde Y=YT^{-1},\qquad \tilde\pi=P\tilde V .
\]
Then $\tilde V\tilde D\tilde K=S$. In the transported norm
$|\tilde z|_T=|T^{-1}\tilde z|$, the diffusion matrix remains
self-adjoint and positive definite, the graph becomes $T\Gamma$,
and the tangent and quotient norms are unchanged. Because the
matrix pencil and its spectral projections transform by
similarity, the matrix tests below are unaffected. This applies
in particular to the shear $(u,v)\mapsto(u-Hv,v)$. If we rotate
to diagonalize $D$, reading the last $m$ rotated entries as
slow coordinates would in general change the problem.

For later reference we collect the elementary analytic properties
of \eqref{pde}. At a wave $k$ of energy $j=|k|^2$, the linear
solution operator is
\begin{equation}\label{linear}
 U_\eps(t,j)=\exp[-t B(\eps j)/\eps].
\end{equation}
For fixed $\eps$, the Fourier multipliers \eqref{linear} form a
strongly continuous semigroup on each $H^s$. The bound
$\exp(t\nm{\mathcal R}/\eps-tj\min\spec D)$ on their norms gives
a gain of one derivative with bound $C_{\eps,T_0}t^{-1/2}$ for
$0<t\le T_0$. For integers $2\le s\le 5$, pointwise
multiplication and smooth substitution map bounded sets in $H^s$
into bounded sets in $H^s$, with substitution derivatives given
pointwise. Indeed, multiplication follows from convolution,
$\sum_k|\widehat f(k)|\le C\no f2$, and
$(1+|k+h|)^s\le C_s((1+|k|)^s+(1+|h|)^s)$. For substitution at
order $s=2$, we apply the embeddings $H^2\subset L^\infty$ and
$H^1\subset L^4$ to the chain rule, and then differentiate once
and proceed by induction using multiplication. Taylor's formula
yields the derivative estimates. On bounded sets in $H^4$, the
same one-derivative argument bounds the $H^5$ norm of a
substitution by $C(1+\no z5)$, and the convolution estimate
yields $\no{fg}5\le C(\no f5\no g2+\no f2\no g5)$, so this
growth bound holds jointly for a substitution and its first
variation.

We also require Lipschitz substitution estimates on bounded sets
at real Sobolev orders $2\le s\le 4$. First, multiplication by
an $H^2$ function is bounded on $H^r$ for all $0\le r\le 2$ by
real interpolation between $L^2$ and $H^2$. For $0<r<2$,
\[
 \int_0^\infty t^{-r}
 \inf_{g+h=f}\big(\no g0^2+t^2\no h2^2\big)\,\frac{\di t}t
 =C_r\no f r^2,
\]
as seen by minimizing each Fourier summand and rescaling $t$ by
$1+j$. Applying the $L^2$ and $H^2$ product bounds to any
decomposition $f=g+h$ establishes the multiplier bound. For
$2<s\le 3$, we apply this multiplier bound with $r=s-1$ to the
differentiated substitution. For $3<s\le 4$, we use the bound
at order $s-1$ together with the algebra estimate there. Applying
the same estimates to the derivative of the substitution and
integrating gives the Lipschitz bound, and Fourier approximation
extends these estimates from smooth fields to all of $H^s$.

For fixed $\eps$ we solve the integral equation on a ball of
continuous $\X$-valued paths containing the linear solution in
its interior. On a sufficiently short interval the integral
map preserves the ball and is a contraction. Both the bound on
the nonlinear integral and its Lipschitz constant contain the
interval length times a local semigroup bound.
Differentiating this contraction produces a $C^1$ semiflow and
the corresponding variational integral equation. Bounded
solutions continue forward in time, and smoothing over a
positive past interval yields an $H^5$ bound via the integrable
kernel above. The same properties hold for the globally Lipschitz
smooth extensions introduced below, for which $H^4$ bounds on the
source already suffice for the $H^5$ gain. Time derivatives are
continuous in $H^2$, as follows by differentiating in $H^2$ (or
by integrating first on finite sets of Fourier modes).

\subsection{Regular levels of the matrix pencil}
We call the spectral subspaces of $B(\rho)$, followed continuously
as $\rho$ varies over intervals of spectral separation,
\emph{spectral bundles}. On any interval where a fixed contour
encloses a spectral cluster, the corresponding spectral projection
equals $(2\pi\mathrm i)^{-1}\oint(\zeta I-B(\rho))^{-1}\di\zeta$,
as follows from the Jordan form. This representation gives
analytic dependence on $\rho$ even through collisions inside the
cluster.

\begin{defn}\label{regular}
A positive number $\theta$ is a regular level if no eigenvalue
of $B(0)$ has real part $\theta$ and the following holds at every
radius $\rho_i$ where $\Re\spec B(\rho_i)$ contains $\theta$.
The part meeting this line consists locally of a real analytic
eigenvalue $b_i(\rho)$, or of one analytic conjugate pair
$b_i(\rho)\pm i\omega_i(\rho)$ with $\omega_i(\rho_i)>0$.
Each eigenvalue in this description is semisimple of constant
multiplicity nearby, and $d_i=b_i'(\rho_i)\ne0$. The $\rho_i$
are distinct. Write $m_i$ for the real dimension of the corresponding
cluster and $r_i$ for the local inverse of $b_i$ at $\theta$.
\end{defn}

At level zero we restrict $B(\rho)$ to the slow cluster and
divide by $\rho$. At $\rho=0$ the kernel $\ran K$ has invariant
complement $\ker V$, on which $B(0)$ acts by $A$. Thus zero
is semisimple with spectral projection $KV$. Let $P_s(\rho)$
be the continued cluster projection. Since $VP_s(0)K=I$, we
can use the analytic frame
\[
 L_s(\rho)=P_s(\rho)K[VP_s(\rho)K]^{-1}.
\]
We have $VL_s(\rho)=I$ and $L_s(0)=K$. By invariance of the
cluster, the matrix of the restriction is $VB(\rho)L_s(\rho)$.
Since $V\mathcal R=0$,
\begin{equation}\label{slow}
 B(\rho)L_s(\rho)=L_s(\rho)\rho S(\rho),\qquad
 S(\rho)=VDL_s(\rho)=S+O(\rho).
\end{equation}
We call $\theta=0$ \emph{regular} if the eigenvalues of $S(\rho)$
near $\rho=0$ take the real or conjugate-pair form of
Definition~\ref{regular}, with constant semisimple multiplicities
and distinct real parts at zero for different groups. Write
$b_i,\omega_i$ for the real and positive imaginary parts
\emph{after} multiplication by $\rho$, and put $\rho_i=0$.
The distinct slopes $d_i=b_i'(0)$ are positive by \eqref{stable}.
For a complex pair, $\omega_i'(0)$ is the positive imaginary
part at zero before multiplication, so $\omega_i'(0)>0$.
In both conventions we obtain analytic frames by projecting a
basis at the reference radius, using \eqref{slow} at level zero.
We choose conjugate frames on conjugate spaces.

\begin{defn}\label{visible}
At a positive regular level let $E_\theta(\rho)$ be the real
spectral subspace of $B(\rho)$ for $\Re b\le\theta$, including
the full group at equality. We require for some results that
\begin{equation}\label{angle}
 |Vw|\ge a |w|\qquad(w\in E_\theta(\rho),\ \rho\ge0)
\end{equation}
for some $a>0$. At zero use $E_0(0)=\ran K$ and $E_0(\rho)=0$
for $\rho>0$, so \eqref{angle} is automatic.
\end{defn}

At a positive regular level it suffices to check injectivity of
$V|_{E_\theta(\rho)}$ at each $\rho\ge0$. Away from crossings
the projections are continuous. At a crossing both one-sided
limits of the spaces lie in the space including equality.
For large $\rho$ the space is zero. Compactness therefore
gives \eqref{angle}.
The same compactness argument yields a common lower bound $a>0$
for levels close to $\theta$ and for small extensions that
include a crossing group throughout a neighborhood of its
crossing radius. At level zero, we use the entire slow cluster
for small $\rho$. For algebraic data the Kronecker sum in the
proof of Proposition~\ref{countprop} gives a polynomial whose
real roots include every radius where $\Re b=\theta$. At the
nonnegative roots and on the intervening intervals, rank and
injectivity reduce to real polynomial conditions on generalized
eigenvectors by separating real and imaginary parts. The checks
require exact data.

\subsection{The band matrix}
We order the principal rates, the real parts of the eigenvalues
of $B(\eps j)/\eps$ over all $k\in\Z^3$, with algebraic
multiplicities, as $\lambda_1\le\lambda_2\le\cdots$.
Opposite nonzero waves count twice, as appropriate for real
fields. We consider families satisfying
\begin{equation}\label{scale}
 n=\rank P\longrightarrow\infty,\qquad
 \Lambda=\lambda_n,\qquad \eps\to0,\qquad
 \eps\Lambda\longrightarrow\theta\quad\text{regular}.
\end{equation}
All eventual assertions may refer either to sequences or to all
sufficiently small $\eps$.

Taking $\Lambda$ as the band reference, for each fixed half-width
$L>0$ we define $I_\ell,I_b,I_h$ to be the Fourier spectral
projections of the decay matrices $B(\eps|k|^2)/\eps$ onto the
intervals
\[
 (-\infty,\Lambda-L),\qquad [\Lambda-L,\Lambda+L],\qquad
 (\Lambda+L,\infty)
\]
in real part. Their ranges are $X_\ell,X_b,X_h$. These
projections are in general oblique. The finite band matrix
\begin{equation}\label{matrix}
 C_L=\A_\eps|_{X_b}+I_b M|_{X_b},\qquad M(x)=\D_z F(x,0)
\end{equation}
includes the compression of multiplication by $M$. From wave
$k$ to wave $k'$ this second term has block
$I_b(k')\widehat M(k'-k)|_{X_b(k)}$. The principal term is
diagonal in the wave index. All norms use the $H^4$ weights.

\begin{defn}\label{test}
The family passes the matrix test at $d>0$ if some $C_0$ works
for arbitrarily large fixed $L$, eventually for each such $L$,
as follows. For each parameter choose a real spectral shift
$\lambda$ with $|\lambda-\Lambda|\le C_0$. The shift may depend
on $L$. The matrix $C_L+\lambda I$ must have no spectrum on the
imaginary axis. Write $R_+,R_-$ for its spectral projections
on $X_b$ for positive and negative real parts. Require
\begin{align}
 \nm{e^{\mp t(C_L+\lambda I)}R_\pm}&\le C_0 e^{-dt}\quad(t\ge0),\label{exp}\\
 \pi:E=X_\ell\oplus\ran R_+&\longrightarrow\ran P
 \quad\text{bijective},\qquad J=(\pi|_E)^{-1},\quad \nm J\le C_0 .
 \label{lift}
\end{align}
\end{defn}

For \eqref{lift} we check $\dim E=\rank P$ and the least
singular value of $\pi|_E$. Testing the band alone could miss
cancellation with the slow image of $X_\ell$ at the same wave.
Even \eqref{exp} admits a finite check with a strict loss.
Given $0<d'<d$, choose $t_0>0$ with $C_0e^{-(d-d')t_0}<1$.
Test the norms with weight $e^{d't}$ on a grid including both
endpoints of $[0,t_0]$ with mesh at most
$(1+d'+\nm{C_L+\lambda I})^{-1}$. A bound $C_0$ at each grid
point and a bound strictly below one at $t_0$ imply
\eqref{exp} at $d'$ with prefactor $eC_0$. The last fractional
step from a grid point costs at most $e$, and one can iterate
the weighted map at $t_0$ on each invariant range.
The family quantifiers in Definition~\ref{test} remain essential.

\begin{main}\label{A}
Under \eqref{scale} the following statements hold.
\begin{enumerate}
\item If locally invariant $C^1$ graph germs through zero have
uniformly bounded derivatives there and satisfy \eqref{dom} at zero
with $\beta>0$, the test holds at every $0<d<\beta/2$, for all
sufficiently large fixed $L$.
\item If the test holds at $d>0$, for each $0<\beta<2d$ there are
$R>0$ and locally invariant $C^1$ graphs through zero on $P B_R$
for all sufficiently small parameters of the family. Their slopes
are bounded uniformly and along the graphs
\begin{equation}\label{rates}
 \nm{T(t)^{-1}}\le C e^{(\lambda-\beta/2)t},\qquad
 \nm{N(t)}\le C e^{-(\lambda+\beta/2)t}.
\end{equation}
For each fixed $\eta>0$ one can arrange
\begin{equation}\label{approx}
 \sup_{P B_R}\nm{\Gamma-Jp}\le C/\Lambda,\qquad
 \sup_{P B_R}\nm{\D\Gamma-J}\le\eta ,
\end{equation}
where $J$ comes from one sufficiently wide fixed band.
The radius may depend on $\eta$ and $\beta$.
\end{enumerate}
\end{main}

In part (2), $\lambda$ in \eqref{rates} and $J$ in \eqref{approx}
come from the same fixed band. The constants are uniform along
the family for fixed test data, $\beta$ and $\eta$.
The supremum of positive relative exponents on some fixed
neighborhood is twice the supremum of the admissible $d$ when
these exist. Section~\ref{sec:necessity} proves necessity and
Section~\ref{sec:construction} proves sufficiency.

\hd{\hypertarget{oneband}{Sufficiency with one band}}
When selecting $P$ via \eqref{matrix} and \eqref{lift}, we also
use Theorem~\ref{A}(2) with an arbitrary band reference
$\Lambda\to\infty$ satisfying $\eps\Lambda\to\theta$ at a regular
level. Fix $C_0,d,\eta>0$ and $0<\beta<2d$ first. There is
a threshold $L_0$ such that it suffices to verify all matrix
requirements of Definition~\ref{test} on \emph{one} fixed band
of half-width $L\ge L_0$ for all sufficiently small parameters.
The parameter threshold may depend on $L$. In particular, one must find a shift with
$|\lambda-\Lambda|\le C_0$ giving both the spectral split and
\eqref{exp}--\eqref{lift}. Only the choice of reference and
the quantifier on $L$ change.
\begin{center}
\begin{tabular}{@{}l@{\qquad}l@{\qquad}l@{}}
 & Before choosing $L$ & Fixed half-widths $L$ \\
Theorem~\ref{A}(1) & for each $0<d<\beta/2$, some $C_0$ & all sufficiently large \\
Definition~\ref{test} & for given $d>0$, some $C_0$ & arbitrarily large \\
One band & fix $C_0,d,\eta>0$ and $0<\beta<2d$ & one sufficiently large
\end{tabular}
\end{center}
For variants of Theorem~\ref{A} at positive and zero levels
see Theorems~\ref{attained}(1) and~\ref{subcritical}(2), respectively.

\subsection{Ordinary cutoffs with coupled waves}\label{sec:ordinary}
The band may contain many pairs of neighboring wave vectors.
We give a class for which one can still verify
\eqref{exp}--\eqref{lift} for every sufficiently large cut.
Take $l=m=1$, $H=0$, $A=1$ and
\[
 D=\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix},\qquad
 M(x)=m_0 I+M_1(x),\qquad \sup_x\nm{M_1(x)}\le a<1/4 ,
\]
where $M_1(x)$ is symmetric. No smallness is assumed on
derivatives of $M_1$ with respect to $x$, on $m_0\in\R$, or on
the higher-order terms of $F$. Let $P$ retain all slow waves of
energy at most a represented integer $N$, with $N\to\infty$ and
$\eps N\to r\in[0,3/4]$. Then Theorem~\ref{A} applies for every
relative exponent $0<\beta<1/2-2a$.

To verify this, note that the scaled eigenvalues of $B(\rho)$ are
$b_\pm(\rho)=\rho+(1\pm\sqrt{1+\rho^2})/2$ and $S=1$. Both
branches are positive for $\rho>0$, with $b_+\ge1$ and
$b_-'>1/2$. Hence $\Lambda=t_N$ where $t_j=b_-(\eps j)/\eps$, the
limiting level is regular, and each fixed band eventually
contains only modes from the lower branch. A unit lower
eigenvector has ratio of fast to slow component equal to
$-\rho/(1+\sqrt{1+\rho^2})$, so its slow component has modulus
at least $1/\sqrt2$. Letting $N'$ be the next represented energy
above $N$, equation \eqref{three} and its three-unit gap bound
give $N'-N\le3$, and therefore $g=t_{N'}-t_N\in[1/2,3]$. We
choose the shift
\[
 \lambda=(t_N+t_{N'})/2-m_0,\qquad
 |\lambda-\Lambda|\le |m_0|+3/2 .
\]

For instance, $M_1(x)=\tfrac18\cos(x_1)I$ couples waves at
distance one along the first axis. The corresponding $L^2$
entries equal $1/16$ times the inner product of the unit
eigenvectors and are nonzero. Figure~\ref{fig:band} shows four
blocks in complex Fourier coordinates for $N=9$, $\eps=1/18$
and $L=7/2$. The band consists of lower modes at $5\le j\le13$.
The reference is $t_9$ and the shift is $(t_9+t_{10})/2-m_0$.
Circles mark prescribed slow coefficients. The positive spectral
subspace can tilt under coupling, but its dimension in each
block is the circle count. To test \eqref{lift} we adjoin
$X_\ell$ to this subspace before applying $PV$.

\input{band}

In $L^2$, the compressed operator $C_L$ is self-adjoint and
differs from $C_L^0=\A_\eps|_{X_b}+m_0 I$ by operator norm at
most $a$. By the Rayleigh principle on $X_b$, the eigenvalues of
$C_L+\lambda I$ remain at distance at least $g/2-a$ from zero,
and the dimension of $\ran R_+$ equals the number of retained
modes in the band. The same reasoning applies to each block in
Figure~\ref{fig:band}, since both $C_L$ and $C_L^0$ preserve
those blocks. Consequently \eqref{exp} holds in $L^2$ with
$d=1/4-a$. Next, let $S_-$ denote the orthogonal projection in
$X_b$ onto modes with $j>N$, and set $X=S_-|_{\ran R_+}$. The
restrictions $D_-$ of $C_L^0+\lambda I$ to $\ran S_-$ and $D_+$
of $C_L+\lambda I$ to $\ran R_+$ satisfy the Sylvester equation
\[
 D_-X-XD_+=-S_-(C_L-C_L^0)|_{\ran R_+}.
\]
Because the eigenvalues of $D_-$ are at most $-g/2$ and those of
$D_+$ are at least $g/2-a$, we have
\[
 X=\int_0^\infty e^{tD_-}S_-(C_L-C_L^0)|_{\ran R_+}e^{-tD_+}\di t,
\]
by integrating the derivative of $e^{tD_-}X e^{-tD_+}$.
Thus $\nm X\le a/(g-a)<1$ uniformly. Projection of
$\ran R_+$ onto the retained band modes has least singular
value at least $(1-\nm X^2)^{1/2}$, with equal domain and target
dimensions. For each fixed $L$ the band satisfies
$|j-N|\le2L$, so the ratio of its largest and smallest $H^4$
weights tends to one as $N\to\infty$. Both estimates transfer
to $H^4$ with uniform constants. All waves in $X_\ell$ are
retained and disjoint from those in the band. The lower
eigenvector bound now gives \eqref{lift} on the full sum.

At the parameters of Figure~\ref{fig:band}, replace the observed
pair $\pm(1,0,0)$ by $\pm(4,0,0)$. The rank and band calculation
remain unchanged, yet $PV$ vanishes on the lower modes of
$\pm(1,0,0)$ in $X_\ell$, so \eqref{lift} fails.

%% file: band.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[study]
 \node at (10,49) {$(k_2,k_3)$};
 \node at (66,55) {$k_1$};
 \node at (121,49) {$\rank R_+$};
 \foreach \i in {-2,-1,0,1,2}
   \node at ({66+17*\i},49) {$\i$};
 \draw[tick] (-1,45.2)--(132,45.2);
 \foreach \p/\q/\y/\a in {1/2/39/5,2/2/28.5/3,3/0/18/1,1/3/7.5/0}{
    \node at (10,\y) {$(\p,\q)$};
    \node at (121,\y) {$\a$};
    \foreach \i in {-2,-1,0,1,2}{
       \pgfmathtruncatemacro{\j}{\p*\p+\q*\q+\i*\i}
       \pgfmathtruncatemacro{\x}{66+17*\i}
       \ifnum\j<14
        \ifnum\i<2
         \pgfmathtruncatemacro{\last}{\p*\p+\q*\q+(\i+1)*(\i+1)}
         \ifnum\last<14
           \draw[ink,line width=.8pt] (\x,\y)--++(17,0);
         \fi
        \fi
        \ifnum\j<10
          \draw[sea,fill=sea!13,line width=.9pt] (\x,\y) circle (3.8);
          \node[sea] at (\x,\y) {$\j$};
        \else
          \draw[fire,fill=white,line width=.8pt]
           ({\x-3.6},{\y-3.6}) rectangle ({\x+3.6},{\y+3.6});
          \node[fire] at (\x,\y) {$\j$};
        \fi
       \fi
    }
 }
\end{tikzpicture}
\caption{Four blocks at $N=9$. Circles mark observed slow
coefficients ($j\le9$), squares the omitted ones. Lines join
coupled waves.}\label{fig:band}
\end{figure}

%% file: rank.tex
\section{Counting modes and testing singular levels}\label{sec:rank}
The leading dimension in Section~\ref{sec:test} depends only
on the pencil $B(\rho)$. We compute it without a crossing
hypothesis and use the count to test the tangent and quotient
evolutions. These necessary conditions apply also at multiple
eigenvalues where the band test need not apply.

\subsection{A counting function}
For $q>0$, let $m(\rho,q)$ denote the number of eigenvalues of
$B(\rho)$ with real part strictly less than $q$, counted with
algebraic multiplicities, and set
\begin{equation}\label{count}
 \NN(q)=2\pi\int_0^\infty m(\rho,q)\sqrt\rho\di\rho .
\end{equation}
This integral also accounts for groups that leave and later
reenter the retained space as the frequency increases.

\begin{prop}\label{countprop}
The function $\NN$ increases strictly and continuously from zero
to infinity. The number of principal rates below $q/\eps$ is
\begin{equation}\label{weyl}
 \eps^{-3/2}\NN(q)+O(1+q/\eps)
\end{equation}
uniformly for $q$ in bounded positive intervals, including as
$q\downarrow0$. The same formula holds with equality allowed.
At a positive regular level, locally in $q$,
\begin{equation}\label{signed}
 \NN(q)=\frac{4\pi}{3}\sum_i \operatorname{sign}(d_i)m_i r_i(q)^{3/2}.
\end{equation}
At zero, if regular, all signs are positive, and for $\eps\Lambda\to0$,
$\Lambda\to\infty$, the corresponding count is
\begin{equation}\label{lowweyl}
 \frac{4\pi}{3}\Lambda^{3/2}\sum_i m_i d_i^{-3/2}
       +O(\Lambda+\eps\Lambda^{5/2}).
\end{equation}
These estimates apply to $n$ in \eqref{scale} and to the
dimension in \eqref{lift} for the
\hyperlink{oneband}{one-band sufficient condition}
with a general reference $\Lambda$.
\end{prop}

\begin{proof}
Whenever an eigenvalue of $B(\rho)$ has real part $q$, the
Kronecker sum $B(\rho)\otimes I+I\otimes B(\rho)$ has eigenvalue
$2q$, obtained by pairing that eigenvalue with its complex
conjugate. Its characteristic determinant evaluated at $2q$ is a
polynomial in $\rho$ with nonzero leading coefficient because
$D\otimes I+I\otimes D>0$. Thus the number of equality radii
is bounded independently of $q$. Some roots of the polynomial
may be extraneous. Between actual equality radii, $m(\rho,q)$
is constant. Large radii are excluded uniformly for bounded
$q$ by positivity of $D$. For $q$ small, \eqref{stable}
excludes radii bounded away from zero, and \eqref{slow} gives
$\rho\le Cq$ on the support and at every equality radius.
This estimate extends to every bounded range of $q$.
Continuity of $\NN$ follows from dominated convergence. For
strict monotonicity, note that the least real part among the
eigenvalues of $B(\rho)$ is continuous in $\rho$, vanishes at
$\rho=0$, and tends to infinity as $\rho\to\infty$. Hence it
lies strictly between any two distinct positive levels on a
nonempty open interval of radii. Finally, every bounded interval
of radii is eventually counted with full multiplicity as
$q\to\infty$, so $\NN(q)\to\infty$.

The number of lattice points $k\in\Z^3$ with $|k|<r$ (or
$|k|\le r$) equals $4\pi r^3/3+O(1+r^2)$, because the union of
the unit cubes centered at those points differs from the ball of
radius $r$ only within bounded distance of its boundary.
At each equality radius the sphere $|k|=\sqrt{\rho/\eps}$
itself contains $O(1+q/\eps)$ points. Summing over intervals
and endpoints gives \eqref{weyl} with either convention, since
the radial volume element is $2\pi\eps^{-3/2}\sqrt\rho\di\rho$.
Summation by the jumps yields \eqref{signed}, since a
branch with $d_i>0$ exits the count at $r_i(q)$ while one with
$d_i<0$ enters it. At a regular zero level,
$r_i(q)=q/d_i+O(q^2)$, which gives \eqref{lowweyl}. The
counts with strict and weak inequalities at $\lambda_n$ bound
$n$ from below and above. The dimension in \eqref{lift} lies
between the counts at $\Lambda\pm L$. At either kind of regular
level each energy $r_i(\eps\Lambda)/\eps$ moves by $O(L)$
under this change of reference, so these counts differ by
$O_L(1+\Lambda)$ by the same lattice estimate.
\end{proof}

In particular, if $n\to\infty$ then $\lambda_n\to\infty$ as
$\eps\to0$, because bounded rates can occur only at bounded
energies. For $0<\theta<\infty$, the limit $\eps\lambda_n\to\theta$
is equivalent to $\eps^{3/2}n\to\NN(\theta)$ by comparison at
$\theta\pm\delta$ for $0<\delta<\theta$. The corresponding
equivalences at $\theta=0$ and $\theta=\infty$ follow by
one-sided comparison.

\subsection{What the tangent must contain}
Fix $0<\theta<\infty$, possibly singular. We call a radius
$\rho\ge0$ \emph{strict} if no eigenvalue of $B(\rho)$ has real
part $\theta$. At a strict radius, we write $E^<=E_\theta^<(\rho)$
and $E^>=E_\theta^>(\rho)$ for the real spectral subspaces of
$B(\rho)$ corresponding to real parts strictly below and strictly
above $\theta$, respectively. A bar over a linear map denotes the
induced map on the quotient by $E^<$, equipped with the Euclidean
quotient norm.

\begin{main}\label{necessaryfast}
Suppose $n\to\infty$, $\eps\to0$ and locally invariant $C^1$
graphs through zero have uniformly bounded slopes at zero and
satisfy \eqref{dom} there, even with $\beta=0$.
Then $n=O(\eps^{-3/2})$. If $\eps\lambda_n\to\theta>0$, then
$\theta\le\min\Re\spec A$ and at all strict radii
\begin{align}
 |Vw|&\ge a|w|\qquad (w\in E^<),\label{strictangle}\\
 \nm{e^{s(B(\rho)-\theta I)}|_{E^<}},\quad
 \nm{\overline{e^{-s(B(\rho)-\theta I)}}}&\le C
                  \qquad(s\ge0).\label{strictbounds}
\end{align}
The constants are independent of the strict radius. At a regular
level \eqref{strictangle} implies \eqref{angle}.
\end{main}

The first obstruction \eqref{strictangle} concerns the physical
projection $V$. The second, \eqref{strictbounds}, can rule out an
endpoint even when all strictly retained subspaces project well.
In particular, if the entire space lies strictly above $\theta$
along radii approaching a collision on $\Re b=\theta$, then
\eqref{strictbounds} excludes a nontrivial Jordan block at that
collision.

\begin{proof}
We first derive separate estimates for the tangent and quotient
evolutions, then test them on a single wave and remove the
exponential losses. Let $G$ be the tangent space at zero and
let $U(s)$ be the linearized solution operator at physical time
$\eps s$. For each fixed $s\ge0$, the integral equation with
bounded perturbation $\eps M$ in scaled time (together with the
bound $e^{s\nm{\mathcal R}}$ on the unperturbed semigroup) gives
\begin{equation}\label{scaled}
 \nm{U(s)-\diag_k e^{-s B(\eps |k|^2)}}=O_s(\eps).
\end{equation}
Throughout this proof, all tangent and quotient norms are
evaluated at time $\eps s$.

\stp{1}{Coarse exponential estimates}
Consider first a finite positive limiting level and choose
$0<2\delta<\theta$. For all sufficiently small parameters, the
sum of the principal subspaces with scaled rates strictly below
$\theta-\delta$ has dimension less than $n$. Hence there exists
a unit vector in $G$ whose projection onto this sum along the
remaining principal spaces vanishes. On the complementary range
the unperturbed semigroup norm is at most
$C_\delta e^{-(\theta-2\delta)s}$. To see this, restrict each
matrix to the complementary invariant subspace in an orthonormal
basis. At bounded radii the matrix norm is bounded.
Triangularization and successive integration give a fixed
polynomial in $s$ times $e^{-(\theta-\delta)s}$ as an upper
bound. At large radii the symmetric part suffices. No projection
bound at the auxiliary line $\theta-\delta$ is needed.

Similarly, the subspace of scaled rates at most $\theta+\delta$
has dimension greater than $n$. Its unperturbed inverse has
norm at most $C_\delta e^{(\theta+2\delta)s}$. Choose a unit
vector there whose $U(s)$ image is orthogonal to $G$. The initial
quotient norm is at most one, and the final quotient norm equals
the length of the image. By \eqref{scaled} the two choices give
\[
 \liminf\nm{T(\eps s)^{-1}}\ge C_\delta^{-1}e^{(\theta-2\delta)s},
 \qquad
 \liminf\nm{N(\eps s)}\ge C_\delta^{-1}e^{-(\theta+2\delta)s}.
\]
By \eqref{dom}, the upper limits of the inverse tangent norm
and the quotient norm are therefore bounded by
$C'_\delta e^{(\theta+2\delta)s}$ and
$C'_\delta e^{-(\theta-2\delta)s}$, respectively.

If instead $\eps\lambda_n\to\infty$ along a subsequence, the
first dimension count holds for an arbitrarily large fixed lower
threshold, so the upper limit of the quotient norm is at most
$C_b e^{-bs}$ for every fixed $b>0$. We derive a contradiction
from this in Step~2.

\stp{2}{Limits at one wave}
For a strict radius $\rho$, choose $j=|k|^2$ such that
$\eps j\to\rho$ (for instance by rounding along a coordinate
axis). Using a normalized real cosine---or the constant mode when
$\rho=0$---we identify one copy of $\R^{l+m}$ isometrically with
that wave space and denote this embedding by $\iota$ (which may
vary with $\eps$). For any $w\in E^<$, writing
$w=e^{-sB(\rho)}e^{sB(\rho)}w$ and combining \eqref{scaled} with
the quotient bound from Step~1 gives
\[
 \limsup\dist(\iota w,G)
 \le C'_\delta e^{-(\theta-2\delta)s}|e^{sB(\rho)}w|.
\]
Choosing $2\delta$ smaller than the spectral gap below $\theta$
at $\rho$ and letting $s\to\infty$, we see that
$\dist(\iota w,G)\to0$. Estimate \eqref{strictangle} then
follows from $\nm g\le C\nm{\pi g}\le C\nm{Vg}$ on $G$. In the
infinite-level case we can take $b>\max\Re\spec A$ on the
constant modes. The same estimate would give $|w|\le C|Vw|$
even on $\ker V$, a contradiction. Thus $\eps\lambda_n$ is
bounded and \eqref{weyl} gives the rank bound. Likewise, if
$\theta>\min\Re\spec A$, we have $\dim(E^<)>m$ at strict radii
near zero, contrary to \eqref{strictangle}.
At a regular level, approaching each
crossing from the side that retains the full crossing group
yields \eqref{angle}.

Next, let $Q^>$ denote the spectral projection onto $E^>$ at the
fixed strict radius $\rho$. For any unit vector $g\in G$, write
$g=U(s)T(\eps s)^{-1}g$. Applying $Q^>\iota^*$ and using
\eqref{scaled} gives
\[
 \limsup\nm{Q^>\iota^*|_G}
 \le \nm{e^{-sB(\rho)}Q^>}\,C'_\delta e^{(\theta+2\delta)s}.
\]
Choosing $2\delta$ smaller than the spectral gap above $\theta$
at $\rho$ and letting $s\to\infty$, we deduce that
$\nm{Q^>\iota^*|_G}\to0$. Consequently, for every $w\in\R^{l+m}$,
\begin{equation}\label{distance}
 \dist(\iota w,G)\longrightarrow\dist(w,E^<).
\end{equation}
Here the lower bound follows by projecting a nearest point of $G$
onto the wave via $\iota^*$ and using $\nm{Q^>\iota^*|_G}\to0$,
while the upper bound follows from $\dist(\iota w',G)\to0$ for
all $w'\in E^<$.

\stp{3}{Removing the exponential losses}
For fixed $s\ge0$, approximating a unit vector in $E^<$ by
vectors in $G$ as in Step~2 and applying \eqref{scaled} gives
$\liminf\nm{T(\eps s)^{-1}}\ge\nm{e^{sB(\rho)}|_{E^<}}$ after
minimizing the norm of the image. For $w\notin E^<$, the
quotient norm is at least the ratio of the distances to $G$
of $U(s)\iota w$ and $\iota w$. By \eqref{scaled} and
\eqref{distance}, taking the limit of this ratio and then
the supremum over $w$ yields
$\liminf\nm{N(\eps s)}\ge\nm{\overline{e^{-sB(\rho)}}}$. Since
the two strict radii may be chosen independently, condition
\eqref{dom} bounds the product of these two lower bounds by a
uniform constant $C$. By continuity of the least real part and
finiteness of the equality radii, scaled rates approach $\theta$
from both sides along strict radii. By spectral radii, the
suprema of the two norms over strict radii are therefore at
least $e^{\theta s}$ and $e^{-\theta s}$, respectively, which
establishes \eqref{strictbounds}.
\end{proof}
\subsection{A simple separated eigenline can become vertical}\label{sec:vertical}
The lower bound \eqref{strictangle} can fail even when the
number of retained directions at each wave never exceeds the
number of slow variables. Take $l=2$, $m=1$ and
\begin{equation}\label{vertical}
 D=\begin{pmatrix}
 1&1/2&-1/2\\1/2&1&0\\-1/2&0&1
 \end{pmatrix},\qquad
 A=\begin{pmatrix}6&-1/2\\12&0\end{pmatrix},\qquad H=\binom02 .
\end{equation}
The diffusion eigenvalues are $1$ and $1\pm1/\sqrt2$, the fast
eigenvalues at $\rho=0$ are $3\pm\sqrt3$, and the reduced
diffusion is $S=1$. Subtracting $\rho I$ from $B(\rho)$ gives
\[
 \begin{pmatrix}
 6&(\rho-1)/2&1-\rho/2\\12+\rho/2&0&0\\-\rho/2&0&0
 \end{pmatrix},
\]
so one eigenvalue and its eigenvector, together with the
remaining two eigenvalues, are
\begin{equation}\label{vanish}
 b(\rho)=\rho,\qquad q(\rho)=(0,2-\rho,1-\rho)^{\mathsf T},
 \qquad b_\pm(\rho)=\rho+3\pm\tfrac12\sqrt{12+21\rho+2\rho^2}.
\end{equation}
We have $b_-(\rho)>51/50$ for all $\rho\ge0$, because the
quadratic $(2\rho+99/25)^2-(12+21\rho+2\rho^2)$ has positive
leading coefficient and negative discriminant. Hence
\eqref{stable} holds, and for every $0<\theta\le51/50$ there is
a single simple crossing, located at $\rho=\theta$. However,
the slow projection $Vq(\rho)=1-\rho$ vanishes at $\rho=1$.
For any limiting level $\theta\ge1$, strict radii approaching
one from below retain $q(\rho)$, even if other branches also
meet the level. Since $|q(1)|=1$, this violates
\eqref{strictangle}. For every smooth $F$ in \eqref{pde},
Theorem~\ref{necessaryfast} therefore excludes invariant $C^1$
graphs through zero with uniformly bounded slopes and uniform
domination along such a family. For $0<\theta<1$ we have
\eqref{angle}, so Theorem~\ref{exists} gives existence.
Figure~\ref{fig:vertical} compares the two lower scaled
eigenvalues in \eqref{vanish} with the direction of $q(\rho)$.

\input{angle}

This loss of the angle condition persists on an open set of
matrices. Choose a closed interval about one lying below
$51/50$, on which $b$ is simple. Under small perturbations of
$(A,H,D)$ the corresponding real branch remains below $51/50$
on the interval. The projection of $q(\rho)$ onto the perturbed
eigenline has slow components of opposite signs at the endpoints
and remains nonzero. At a zero of the slow component, or along
strict radii approaching it, we again contradict \eqref{strictangle}
for every $\theta\ge51/50$. All other real parts remain above
$51/50$ by compactness and the large-radius bound. The simple
crossing of $51/50$ persists by its nonzero derivative. Stability
persists near zero by \eqref{slow} and on the remaining radii
by compactness and the large-radius bound.

%% file: angle.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[study]
\begin{scope}[shift={(7,0)}]
 \node[head] at (27,50) {Scaled decay rates};
 \draw[axis] (0,0)--(60.5,0) node[right] {$\rho$};
 \draw[axis] (0,0)--(0,43);
 \foreach \x/\lab in {0/{0.90},21.5/{0.95},43/1,51.6/{1.02}}{
   \draw[tick] (\x,0)--++(0,-1.1) node[below] {$\lab$};}
 \foreach \y/\lab in {0/{0.90},12.25/{0.95},24.5/1,36.75/{1.05}}{
   \draw[tick] (0,\y)--++(-1.1,0) node[left] {$\lab$};}
 \draw[guide] (43,0)--(43,24.5)--(0,24.5);
 \draw[fire,stroke,dashed] plot coordinates {\verticalFast};
 \node[fire] at (18,39.3) {$b_-(\rho)$};
 \draw[plum,stroke,dash pattern=on .15pt off 2.2pt] (0,29.4)--(56.76,29.4);
 \node[plum,anchor=north west] at (0.6,29.2) {$\theta=1.02$};
 \draw[sea,stroke] (0,0)--(56.76,32.34);
 \node[sea,anchor=west] at (27,12.25) {$b(\rho)=\rho$};
 \fill[ink] (43,24.5) circle (1.08);
 \draw[guide] (51.6,0)--(51.6,29.4);
 \draw[plum,fill=white,line width=.75pt] (50.7,28.5) rectangle (52.5,30.3);
\end{scope}
\begin{scope}[shift={(104,0)}]
 \node[head] at (8,50) {Eigenvectors in the plane $u_1=0$};
 \draw[axis] (-14,0)--(32,0) node[right] {$v$};
 \draw[axis] (0,-2)--(0,43.4) node[above left] {$u_2$};
 \node[below left] at (0,0) {$0$};
 \draw[tick] (0,20)--++(-1.1,0) node[left] {$1$};
 \draw[tick] (0,40)--++(-1.1,0) node[left] {$2$};
 \draw[tick] (20,0)--++(0,-1.1) node[below] {$1$};
 \draw[tick] (5,0)--++(0,-1.1) node[below] {$1/4$};
 \draw[guide] (20,0)--(20,40)--(0,40);
 \draw[guide] (5,0)--(5,25);
 \draw[stroke,sea,->] (0,0)--(20,40);
 \draw[stroke,plum,dashed,->] (0,0)--(5,25);
 \draw[ink,line width=1.1pt,->] (0,0)--(0,20);
 \node[sea,right] at (21.5,40.5) {$\rho=0$};
 \node[plum,anchor=east] at (-3.9,30.4) {$\rho=3/4$};
 \draw[thinlead] (-3.9,29.4)--(4.1,25.2);
 \draw[thinlead] (-.5,14.5)--(-4.8,14.5);
 \node[anchor=east] at (-4.6,14.5) {$\rho=1$};
 \node[fill=white,anchor=west] at (13.8,9) {$Vq=1-\rho$};
\end{scope}
\end{tikzpicture}
\caption{Scaled decay rates from \eqref{vanish} (left) and
eigenvectors $q(\rho)$ (right). The slow component vanishes
at $\rho=1$ (dot), before $b$ reaches $\theta=1.02$ (square).}\label{fig:vertical}
\end{figure}

%% file: necessity.tex
\section{Recovering the finite test from domination}\label{sec:necessity}
The fast-time estimates of Section~\ref{sec:rank} do not resolve
spectral gaps of order one. For these gaps we need a uniform
splitting in physical time. Projecting the generator along a
graph can introduce a term of order $\Lambda$ through the
cross flux. We derive the splitting on short time intervals
without estimating this term as a bounded perturbation.

\subsection{Uniform estimates for the principal equation}
We begin with the exterior and band estimates used in both
directions of Theorem~\ref{A}. They hold for any family of
references $\Lambda\to\infty$ with $\eps\Lambda\to\theta$
regular. By the three-square theorem \cite[Theorem 4.9]{Pollack},
the positive integers absent from $\SSS=\{|k|^2:k\in\Z^3\}$
are precisely
\begin{equation}\label{three}
 4^a(8b+7),\qquad a,b\in\Z_{\ge0}.
\end{equation}
Since these missing integers are congruent to $0,4,7$ modulo $8$,
consecutive represented energies differ by at most $3$.

\begin{lem}\label{res:exterior}
For each fixed $L\ge1$ the projections $I_\ell,I_b,I_h$ are
eventually bounded by a common $C$ independent of $L$.
Writing $A_0=\A_\eps+\Lambda I$, one has for $t\ge0$
\begin{align}
 \nm{e^{-tA_0}I_\ell},\ \nm{e^{tA_0}I_h}
   &\le C e^{-Lt},&
 \nm{e^{\pm tA_0}I_b}&\le C e^{Lt}.\label{exterior}
\end{align}
At a split at $\Lambda$ itself one can put equality on either side,
and the two one-sided bounds hold with $L=0$. All band waves have
$j\asymp\Lambda$ and lie in one of the intervals
\begin{equation}\label{annuli}
 |j-x_i|\le C L,\qquad x_i=r_i(\eps\Lambda)/\eps.
\end{equation}
The intervals for different $i$ have distances of order $\Lambda$.
The distance from $\Lambda$ to the nearest principal rates strictly
on either side is bounded by a fixed constant.
\end{lem}

\begin{proof}
On small disjoint neighborhoods of the positive crossing radii,
the crossing blocks are scalar in their complex frames with
uniformly bounded changes of basis, so their projections and the
bound \eqref{exterior} follow directly. The remaining clusters
stay separated in real part from $\theta$ by a fixed positive
amount in scaled units. The same separation holds on the compact
complement of these neighborhoods up to a fixed large radius.
Contour projections on a finite cover are therefore uniformly
bounded, and triangularization on each side (as in the proof of
Theorem~\ref{necessaryfast}) absorbs polynomial growth into half
of the separation on the time scale $t/\eps$. At large radii,
the symmetric part controls the entire forward evolution.
At a regular level zero we use the scalar blocks of the
divided slow matrix in \eqref{slow} on a fixed small interval.
The fast cluster there and the full spectrum at the remaining
radii stay separated from zero. In both cases we may take
$\eps$ small after fixing $L$.

The mean value theorem gives \eqref{annuli}. For $\theta>0$
the distinct radii separate the intervals by order $\Lambda$.
At zero the same follows from $x_i/\Lambda\to1/d_i$.
There is at least one crossing by continuity of the least real
part, or by \eqref{slow} at zero. Since $x_i\to\infty$,
\eqref{three} gives a represented energy strictly on each side
of $x_i$ within distance three. The derivatives of $b_i$ are
bounded and have constant nonzero sign there.
\end{proof}

\subsection{A uniform splitting for the linearized PDE}
Write $\LL=\A_\eps+M$ and let $G$ be the invariant tangent space
at zero. We show that \eqref{dom} implies an exponential
splitting for $\LL+\lambda I$ with $\Lambda=\lambda_n$ as in
\eqref{scale}. The argument also supplies a uniformly bounded
solution operator for a jump at time zero.

\begin{lem}\label{fulldich}
Under the hypotheses of Theorem~\ref{A}(1), for every
$0<d_1<\beta/2$ one can choose $\lambda=\Lambda+O(1)$ so that
the shifted evolution decays backwards on $G$ and forwards on
an invariant complement with bounds $C e^{-d_1t}$ at time distance
$t\ge0$. Both projections are uniformly bounded.
\end{lem}
\begin{proof}
We first establish separate bounds on the tangent and quotient
evolutions, and then construct the invariant complement together
with a bound on its angle.

\stp{1}{Short times}
On any interval $[0,t]$ of sufficiently small fixed maximum
length $t_0$, every solution $z$ of the equation shifted by
$\Lambda I$ satisfies
\begin{equation}\label{short}
 \sup_{[0,t]}\nm z\le C(\nm{P_-z(t)}+\nm{P_+z(0)}),
\end{equation}
where $P_-$ projects onto principal rates strictly below
$\Lambda$ and $P_+$ onto the complement (or equality may be
assigned to $P_-$). We integrate the lower component
backwards and the upper component forwards. By
Lemma~\ref{res:exterior} the forcing $Mz$ contributes at
most $Ct\nm M\sup_{[0,t]}\nm z$, which we absorb for small
$t_0$. The same estimate holds for the adjoint equation with the
adjoint projections.

Assigning equality to $P_+$, we have $\rank P_-<n$, so we can
choose a unit initial vector in $G$ with $P_-z(t)=0$.
Estimate \eqref{short} bounds its shifted image by $C$. The
adjoint principal subspace for rates at most $\lambda_{n+1}$
has dimension at least $n+1$, hence intersects $G^\perp$
nontrivially. For a unit vector in this intersection, we use
\eqref{short} at $\lambda_{n+1}$ with equality in the lower
part. Now the upper initial component vanishes, so the shifted
adjoint image has norm at least $1/C$. Since
$\lambda_{n+1}-\Lambda$ is bounded by Lemma~\ref{res:exterior}
and the adjoint restriction to $G^\perp$ is dual to the
quotient evolution, we obtain for $0\le t\le t_0$
\[
 a(t)=e^{-\Lambda t}\nm{T(t)^{-1}}\ge c,\qquad
 b(t)=e^{\Lambda t}\nm{N(t)}\ge c .
\]
Because $a(t)b(t)\le Ce^{-\beta t}$ by \eqref{dom}, both
functions are also bounded above on $[0,t_0]$. By
submultiplicativity, both are bounded by $Ce^{Ct}$ for all
$t\ge0$.

\stp{2}{Centering}
Choose a fixed $t_1>0$ large enough that
$Ce^{-(\beta-2d_1)t_1}\le1$ in the product bound. Then the
interval
\[
 d_1+t_1^{-1}\log a(t_1)\ \le\ \lambda-\Lambda\
 \le\ -d_1-t_1^{-1}\log b(t_1)
\]
is nonempty, taking $\log 0=-\infty$. The separate upper bounds
on $a$ and $b$ give a choice with $|\lambda-\Lambda|$ uniformly
bounded. Denote the tangent and quotient maps of
$U(t)=e^{t(\LL+\lambda I)}$ by $T_0(t)$ and $N_0(t)$, identifying
the quotient with $G^\perp$. Both $\nm{T_0(t_1)^{-1}}$ and
$\nm{N_0(t_1)}$ are at most $e^{-d_1t_1}$. Iteration and the
bounds on $[0,t_1]$ give the estimates at rate $d_1$ for all $t$.

\stp{3}{A bounded correction over one step}
We claim that for all sufficiently large fixed $L$,
\begin{equation}\label{highG}
 \nm{I_h|_G}\le C/L .
\end{equation}
To verify this, extend a unit vector in $G$ backwards over time
$1$ using $T_0^{-1}$, and integrate its high component forwards
over that interval using Lemma~\ref{res:exterior}. The initial
term contributes at most $Ce^{-L+|\lambda-\Lambda|}$ and the
forcing from $M$ contributes at most $C/(L-|\lambda-\Lambda|)$,
yielding \eqref{highG}. Now choose $h>0$ small enough that
$e^{(L+|\lambda-\Lambda|)h}\le2$. Repeating the argument of
\eqref{short}, but integrating the entire band $X_b$ backwards
together with $X_\ell$, we obtain
\begin{equation}\label{one}
 \sup_{0\le t\le h}\nm{U(t)z}
 \le C\big(\nm{U(h)z}+\nm{I_h z}\big),
\end{equation}
with $C$ independent of $L$ provided $h$ is sufficiently small.
For each $f\in G^\perp$, the invertibility of $T_0(h)$ gives a
unique $Qf\in G$ such that $U(h)(f+Qf)\in G^\perp$. This
terminal value equals $N_0(h)f$, of norm at most $C\nm f$.
Since $\nm{Qf}\le\nm{f+Qf}$, we can absorb the term
$C\nm{Qf}/L$ in \eqref{one} coming from \eqref{highG}.
Fixing $L$ large and then $h$ small, uniformly in the
parameters, we obtain
\[
 \nm Q+\sup_{0\le t\le h}\nm{U(t)(I+Q)|_{G^\perp}}\le C.
\]

\stp{4}{The invariant complement}
Since $\nm{T_0(jh)^{-1}Q N_0(jh)}\le C e^{-2d_1 jh}$, the series
\[
 X=\sum_{j=0}^\infty T_0(jh)^{-1}Q N_0(jh)
\]
converges in operator norm to a uniformly bounded map
$X:G^\perp\to G$ satisfying $X=Q+T_0(h)^{-1}XN_0(h)$.
Consequently, $U(h)(I+X)=(I+X)N_0(h)$ on $G^\perp$. For
$0\le t\le h$, the operator $U(t)(I+X)$ is uniformly bounded by
Step~3 together with $T_0(t)T_0(h)^{-1}=T_0(h-t)^{-1}$. Iterating
yields forward exponential decay at rate $d_1$ on
$\ran(I+X)$ for all $t\ge0$. Every nonzero $g\in G$ satisfies
$\nm{U(t)g}\ge c e^{d_1t}\nm g$. Hence the graph consists
precisely of initial data with bounded forward orbits and is
invariant for continuous time. The two projections have norms
at most $1+\nm X$.
\end{proof}

The short-time argument also provides a sharp upper bound on the
absolute decay rate, independently of normal domination.

\begin{cor}\label{absolute}
Under \eqref{scale}, suppose locally invariant $C^1$ germs
through zero satisfy $\nm{N(t)}\le C e^{-\alpha_\eps t}$ there.
Then $\alpha_\eps\le\Lambda+O(1)$. The same bound holds if the
slopes at zero are uniformly bounded and the following tracking
estimate holds on a common interval $[0,T_0]$, $T_0>0$.
For each solution starting sufficiently close to zero there is
one graph trajectory $z_*$ on this interval with
\[
 \nm{z(t)-z_*(t)}
 \le C e^{-\alpha_\eps t}\nm{z(0)-\Gamma(\pi z(0))}.
\]
The constants $C$ and $T_0$ are independent of the parameter.
The neighborhood of initial data may depend on it.
\end{cor}
\begin{proof}
Step~1 of Lemma~\ref{fulldich} yields
$\nm{N(t_0)}\ge c e^{-\Lambda t_0}$ for any sufficiently small
fixed $t_0>0$, without invoking \eqref{dom}. Comparison with
the assumed upper bound proves the first assertion.
For tracking take $t_0\le T_0$ and $z(0)=r w$ with $w$ a unit
vector orthogonal to the tangent space at zero. Then
$\nm{z(0)-\Gamma(\pi z(0))}\le r(1+\nm{\D\Gamma(0)}+o(1))$
as $r\downarrow0$. At fixed parameters $z(t_0)=O(r)$, hence
$z_*(t_0)=O(r)$. The class of $z_*(t_0)$ modulo the tangent
space is $o(r)$ by differentiability of $\Gamma$ at zero.
Passing to the quotient in the tracking inequality, dividing
by $r$ and taking the limit gives
$\nm{N(t_0)[w]}\le C(1+\nm{\D\Gamma(0)})e^{-\alpha_\eps t_0}$.
Taking the supremum yields the required uniform upper bound
on $\nm{N(t_0)}$ and thus the same restriction on $\alpha_\eps$.
\end{proof}

\subsection{A jump on the band}
When we prescribe a jump at time zero inside the band $X_b$, the
exterior modes contribute the forcing term $I_b M(I_\ell+I_h)z$
to the band equation. Following \cite[\S7]{LuClusters}, we cancel
this term by introducing an auxiliary source
$f=-I_b M(I_\ell+I_h)z$, and then compare the full tangent
projection $\Pi$ with $I_\ell+R_+I_b$ in operator norm. Retaining
the low part $I_\ell$ allows us to recover the observation
condition \eqref{lift}.

\begin{proof}[Proof of Theorem~\ref{A}(1)]
Fix $0<d<d_1<\beta/2$, and let $\Pi$ be the projection onto $G$
along the invariant complement constructed in
Lemma~\ref{fulldich}. We use the weighted norm
$|z|_d=\sup_{t\in\R}e^{d|t|}\nm{z(t)}$, allowing distinct
one-sided limits $z(0\pm)$ at $t=0$. For a source $f$ continuous
on each closed half-line with $|f|_d<\infty$ and a jump
$v=z(0+)-z(0-)$, the shifted equation on $\R$ admits a solution
satisfying
\begin{equation}\label{green}
 |z|_d\le C_d(\nm v+|f|_d).
\end{equation}
For a source at time $s$ we use the shifted evolution of
$I-\Pi$ for $s<t$ and the negative of the shifted evolution
of $\Pi$ for $s>t$. We integrate over $s$, including the point
mass $v$ at zero. The weighted kernel is bounded by
$Ce^{-(d_1-d)|t-s|}$. When $f=0$, we have $z(0-)=-\Pi v$.

We first take $v$ and the values of $f$ in $X_b$. The exterior
components have no jump and are forced only by the projections
of $Mz$. We integrate $I_\ell z$ backwards from $+\infty$
and $I_h z$ forwards from $-\infty$. By \eqref{exterior}
and \eqref{green} we obtain
\[
 |I_\ell z|_d+|I_h z|_d\le (C_d/L)(\nm v+|f|_d)
\]
for all $L>2(|\lambda-\Lambda|+d+1)$. The band component
satisfies the equation with generator $C_L+\lambda I$ and total
source $f+I_bM(I_\ell+I_h)z$. Because the second summand depends
linearly on $(v,f)$ with operator norm at most $C_d/L$, for
sufficiently large $L$ we may solve $f=-I_bM(I_\ell+I_h)z$ by a
Neumann series in the weighted space of continuous functions on
the two closed half-lines. The resulting band trajectory solves
the homogeneous matrix equation on $\R\setminus\{0\}$ with jump
$v$ and norm at most $C_d\nm v$. Hence every vector in $X_b$
decomposes as a sum of a forward-decaying vector and a
backward-decaying vector at rate $d$. The generalized eigenspace
decomposition therefore excludes any spectrum of $C_L+\lambda I$
on the imaginary axis. The limits at $0+$ and $0-$ are
$R_-v$ and $-R_+v$, respectively, proving \eqref{exp}.

We now take an arbitrary jump $v\in\X$ and set $f=0$. Each
exterior component differs from its free jump solution by at most
$C_d\nm v/L$ in weighted norm. The free high component evolves
forwards from $I_hv$ on the positive half-line and the free low
component backwards from $-I_\ell v$ on the negative half-line.
Each vanishes on the opposite half-line and has $L^1$ norm
$O(\nm v/L)$. In the band equation we integrate the exterior
forcing against the splitting \eqref{exp}. We use the supremum
of the kernel for the free terms and its integral for the
errors. Thus at $0-$ the band value differs from $-R_+I_bv$
by at most $C_d\nm v/L$. Together with $z(0-)=-\Pi v$ this gives
\begin{equation}\label{closeplanes}
 \nm{\Pi-(I_\ell+R_+ I_b)}\le C_d/L.
\end{equation}
Whenever two projections differ in operator norm by strictly less
than $1$, each restricts injectively to the range of the other,
so their finite ranks agree. On $G$, the uniform derivative bound
at zero gives $\nm g\le C\nm{\pi g}$. Applying this inequality to
$\Pi e$ for $e\in E$ and using \eqref{closeplanes} to absorb the
error $C_d\nm e/L$ yields a uniform lower bound on $\pi|_E$,
which establishes \eqref{lift}.
\end{proof}

%% file: construction.tex
\section{Constructing a graph in the physical coordinates}\label{sec:construction}
For Theorem~\ref{A}(2), we retain the entire linearized band
operator $\A_\eps|_{X_b}+I_bM|_{X_b}$ inside an auxiliary
equation. Its invariant splitting may differ from that of the
principal generator. For Theorem~\ref{ball}, we place the spatial
mean \eqref{mean} at zero in the linear part and use a
state-dependent mean and shift to estimate variations. In both
constructions we adopt the mixed boundary-value conditions of
\cite[\S\S9--11]{LuClusters}, prescribing $PV$ of the full
variation at the terminal time.

\subsection{A common estimate for two choices of extension}
Fix a band as in Lemma~\ref{res:exterior} and a bounded real
operator $B_*=I_b B_* I_b$ with $\nm{B_*}\le C_0$. Consider the
auxiliary system
\begin{equation}\label{aux}
 z_t=(\A_\eps+B_*)z+\mathcal H(z),\qquad
 \mathcal H(0)=0,\qquad \sup_z(\nm{\mathcal H(z)}+\nm{\D\mathcal H(z)})\le C_* ,
\end{equation}
where $\mathcal H$ is smooth on $\X$. Let $R_\pm$ be
complementary projections on $X_b$ with norms bounded by $C_0$,
invariant under $\A_\eps|_{X_b}+B_*|_{X_b}$, and assume
\eqref{lift}. Suppose that along each trajectory there is a
reference band equation $\dot b=C^0(z)b$ preserving the same
splitting, with $C^0(z)-\A_\eps|_{X_b}$ and $\lambda(z)-\Lambda$
continuous and bounded in norm by $C_0$. We require the evolution
$U_b(t,s)$ of the reference equation shifted by $+\lambda(z(t))I$
to satisfy
\begin{equation}\label{reference}
 \nm{U_b(t,s)R_\pm}\le C_0 e^{-d|t-s|}
                  \qquad\text{for }\ \pm(t-s)\le0 .
\end{equation}
The sole smallness condition on the derivative is
\begin{equation}\label{banderr}
 \sup_z\nm{(\A_\eps+B_*)|_{X_b}
                + I_b\D\mathcal H(z)|_{X_b}-C^0(z)}\le\delta .
\end{equation}

Fix $0<\nu<d$, $C_0$ and the bounds in Lemma~\ref{res:exterior}.
We first choose $\delta$ small and allow $C_*$ to depend on
this choice. Then we fix $L$ sufficiently large and take
$\Lambda$ sufficiently large for that $L$. We use the weights
\begin{equation}\label{shiftedweights}
 D_\pm(t)=\int_0^t(\lambda(z(s))\pm\nu)\di s,\qquad
 w_\pm(t)=e^{D_\pm(t)},
\end{equation}
together with the projections $Q_-=I_h+R_-I_b$ and
$\Psi=I-J\pi$. Both projections have kernel $E$. The first projects
onto $X_h\oplus\ran R_-$ and $\Psi$ onto $\ker\pi$. For a
variation $Z$, we estimate $I_hZ$ and $R_-I_bZ$ forward from
$t=0$, and $I_\ell Z$ and $R_+I_bZ$ backward from $t=T$, where
only $\pi Z(T)$ is prescribed.

\begin{lem}\label{res:mixed}
For a variation $Z$ on $[0,T]$, set $M_w=\sup_{0\le t\le T}w(t)\nm{Z(t)}$
with $w=w_+$ or $w=w_-$. For any $\xi>0$ the choices above
can be made so that
\begin{align}
 M_w&\le C\big(w(T)\nm{\pi Z(T)}+\nm{Q_- Z(0)}\big),\label{mixed}\\
 \sup_t w(t)\nm{Q_-Z(t)}
 &\le C\nm{Q_- Z(0)}+\xi M_w .\label{mixed2}
\end{align}
The constant $C$ may be fixed in terms of $C_0$ and the principal
projection and evolution bounds, independently of $T,C_*,\xi$
and $d-\nu$.
\end{lem}
\begin{proof}
After multiplying by the weight $w$, we integrate $Z_\ell=I_\ell Z$
backwards from $T$ and $Z_h=I_h Z$ forwards from $0$. Centering
at $\Lambda$, the scalar weight alters the exponent in
\eqref{exterior} by at most $C_0+\nu$. Choosing $L\ge2(C_0+\nu)$
and setting $k=L/2$, we obtain
\begin{align*}
 w(t)\nm{Z_\ell(t)}&\le C e^{-k(T-t)}w(T)\nm{Z_\ell(T)}
                                  +C C_* M_w/L,\\
 w(t)\nm{Z_h(t)}&\le C e^{-kt}\nm{Z_h(0)}+C C_* M_w/L.
\end{align*}
For the band component $b=I_bZ$, the forcing relative to the
reference equation has weighted norm at time $s$ bounded by
$\delta w(s)\nm b+CC_*w(s)(\nm{Z_\ell}+\nm{Z_h})$. Convolving
this bound with $e^{-(d-\nu)|t-s|}$ over $[0,T]$ yields a
uniform upper bound of
\[
 C\left(\frac{\delta}{d-\nu}+\frac{C_*}{L}
                 +\frac{C_*^2}{L(d-\nu)}\right)M_w ,
\]
since each endpoint exponential has integral at most $1/k$
and the band kernel has integral at most $2/(d-\nu)$. We first
make $\delta/(d-\nu)$ small and then, with $C_*$ known, make
the other two terms small by increasing $L$. Integrating $R_-b$
forward from zero with \eqref{reference} and using the high
component estimate gives \eqref{mixed2}. For $R_+b$ we
integrate backwards from $T$. Together with the estimate for
$Z_\ell$ this gives the analogous bound with terminal data
$(I-Q_-)Z(T)\in E$. By \eqref{lift},
\[
 (I-Q_-)Z(T)=J\big(\pi Z(T)-\pi Q_-Z(T)\big),
\]
so $w(T)\nm{(I-Q_-)Z(T)}\le Cw(T)(\nm{\pi Z(T)}+\nm{Q_-Z(T)})$.
Choosing the error coefficients sufficiently small, we use
\eqref{mixed2} at $T$ and absorb the resulting multiple of
$M_w$ to obtain \eqref{mixed}. The factor $(d-\nu)^{-1}$ enters only the error
terms, so the prefactor in \eqref{mixed} is independent of it.
\end{proof}

Suppose now that for a linear lift $L_p$ the initial condition
has the form
\[
 Z(0)=L_p h+e,\qquad \pi L_p=I,\quad \nm{L_p-J}\le\kappa,
 \quad \pi e=0 .
\]
Because $h=\pi Z(0)$ satisfies $\nm h\le M_w$, we have
$\nm{Q_-Z(0)}\le C(\kappa M_w+\nm e)$. Fixing $\kappa$
sufficiently small and substituting into \eqref{mixed} gives
\begin{equation}\label{liftedmixed}
 M_w\le C\big(w(T)\nm{\pi Z(T)}+\nm e\big).
\end{equation}
In particular, on any graph satisfying this slope condition, the
projected derivative of the time-$T$ flow is injective regardless
of the length $T$ of the time interval.

\subsection{The forward images}
We now construct a global invariant graph for \eqref{aux}. For
fixed parameters, the smooth bounded source guarantees global
forward existence via the integral equation.

\begin{prop}\label{build}
For each $\eta>0$ and $0<\nu<d$, with the choices following
\eqref{banderr}, equation \eqref{aux} has an invariant $C^1$
graph $\Gamma$ on $\ran P$ through zero such that
\begin{equation}\label{stage}
 \sup_p\nm{\Gamma(p)-Jp}\le C C_*/\Lambda,\qquad
 \sup_p\nm{\D\Gamma(p)-J}\le\eta.
\end{equation}
On this graph
\begin{equation}\label{tworates}
 \nm{T(t)^{-1}}\le C e^{D_-(t)},\qquad
 \nm{N(t)}\le C e^{-D_+(t)}.
\end{equation}
\end{prop}

\begin{proof}
We estimate the forward images of $\ran J$ and prove convergence
of the resulting graphs and their derivatives.

\stp{1}{Graphs at finite time}
Set $L_*=\A_\eps+B_*$. We show that for every $T\ge0$ the image
of $\ran J$ at time $T$ is a graph $\Gamma^T$ over all of
$\ran P$. By \eqref{liftedmixed} with $e=0$, the map from initial
to final coordinates is a local diffeomorphism. For fixed
parameters and fixed $T$, the integral equation shows that this
map differs from the linear map $\pi e^{TL_*}J$ by a bounded
function. Since $E$ is invariant and finite dimensional,
\eqref{lift} implies that $\pi e^{TL_*}J$ is invertible.
The coordinate map is therefore proper. Its image is closed,
and local invertibility gives openness. By compactness of
preimages and local invertibility, each
point in the image has a small ball covered by finitely many
disjoint inverse sheets. Because $\ran P$ is simply connected and
the domain is connected, this covering is one-to-one.

The complementary subspace $\ran Q_-$ is invariant under $L_*$
and satisfies $\nm{e^{tL_*}Q_-}\le Ce^{-(\Lambda/2)t}$ for large
$\Lambda$. On $X_h$ this follows from \eqref{exterior}. On
$X_b$ the integral equation gives $Ce^{(-\Lambda+L+CC_0)t}$,
which suffices for $\Lambda$ large after $L$. Since $Q_-J=0$,
integrating the source gives $\nm{Q_-\Gamma^T}\le CC_*/\Lambda$.
From $\Psi=\Psi Q_-$ we get the same bound for $\Gamma^T(p)-Jp$.
For a variation with $Z(0)=Jh$,
\eqref{mixed2} and \eqref{liftedmixed} give
$\nm{\Psi Z(T)}\le C\xi\nm{\pi Z(T)}$. Thus
$\nm{\D\Gamma^T-J}\le C\xi$. We choose $\xi$ so that
$C\xi\le\min(\kappa,\eta)$.

\stp{2}{An invariant limit}
For any $s\ge0$, interpolate linearly between $J$ and $\Gamma^s$
at fixed coordinates. Every intermediate graph satisfies the
derivative condition for \eqref{liftedmixed} and differs from $J$
by a bounded map, so the properness argument of Step~1 applies to
its forward image at time $T$. By the inverse function theorem,
we may differentiate with respect to the interpolation parameter
at fixed terminal coordinates. In \eqref{liftedmixed}, the vector
$e$ is now the difference of the two starting graphs at the
current initial coordinate. Applying \eqref{liftedmixed} with
weight $w_+$ and integrating over the interpolation parameter
yields, uniformly in $s\ge0$,
\[
 \sup_p\nm{\Gamma^{T+s}(p)-\Gamma^T(p)}
 \le (C C_*/\Lambda)e^{-(\Lambda-C_0+\nu)T}.
\]
Thus $\Gamma^T$ converges uniformly as $T\to\infty$ to a
Lipschitz graph $\Gamma$ that contains zero and is forward
invariant by continuous dependence. For fixed parameters,
$\pi\A_\eps$ is bounded on $\X$, so the projected vector field on
$\Gamma$ is globally Lipschitz. Solving this ODE backwards
gives a complete history for every point on $\Gamma$, by
forward invariance and uniqueness.

\stp{3}{Differentiability at fixed parameters}
Shift the terminal time to $0$. Whenever $T_j\to\infty$ and
$p_j\to p$, the histories on $[-T_j,0]$ ending at
$\Gamma^{T_j}(p_j)$ converge uniformly on compact past intervals
to the graph history ending at $\Gamma(p)$. At time $s\le0$
the history lies on $\Gamma^{T_j+s}$. The projected vector fields
share a Lipschitz bound for fixed parameters and converge
uniformly on each such interval. Hence the histories converge by
backward integration of the projected equations.

For a fixed terminal coordinate increment $h$, applying
\eqref{liftedmixed} with weight $w_-$ shows that the variations
$Z_j$ along these histories satisfy
\begin{equation}\label{back}
 \nm{Z_j(s)}\le C\exp\left(\int_s^0(\lambda(z_j(r))-\nu)\di r\right)
                       \nm h,\qquad -T_j\le s\le0 .
\end{equation}
On each compact past interval we can start a unit earlier for
large $j$. Smoothing gives a uniform $H^5$ bound and the time
derivatives are bounded in $H^2$. Interpolation gives
equicontinuity in $H^4$ and the uniform Fourier tail estimate
gives compactness there. By diagonal extraction and the integral
equations, each limit is a variation along the limiting graph
history with terminal projection $h$ satisfying \eqref{back}.
For two such limits let $W$ be their difference. Applying
\eqref{mixed} on $[s,0]$ with $w_+(0)=1$ gives
\[
 \sup_{s\le r\le0} w_+(r)\nm{W(r)}
 \le Cw_+(s)\nm{W(s)}\le Ce^{2\nu s}\nm h
\]
by \eqref{back} and $\pi W(0)=0$. Letting $s\to-\infty$ proves
uniqueness on the whole past.

Applying this to a basis of $\ran P$ establishes convergence of
the derivatives along every converging sequence of terminal
coordinates. The limiting derivative field is continuous, since
its values along any such sequence can be approximated within
$1/j$ by finite stages with $T_j\ge j$. Hence the convergence is
uniform on compact sets, and integrating along line segments
shows that $\Gamma$ is $C^1$. This gives \eqref{stage}.
The tangent variation with the prescribed terminal projection
exists by the projected ODE. The limiting variation lies in the
tangent spaces since at each fixed past time the finite-stage
derivatives converge there too. Thus \eqref{back} gives the
inverse tangent bound in \eqref{tworates}.

\stp{4}{Quotient estimate}
Let $u$ be the least-norm representative of an initial quotient
vector. Write $e=u-\D\Gamma(p)\pi u$. Then $\pi e=0$ and
$\nm e\le(1+\nm{\D\Gamma(p)})\nm u$. To $e$ we add the unique
tangent vector for which $\pi Z(t)=0$ at the terminal time.
By \eqref{liftedmixed} with $w_+$ and $L_p=\D\Gamma(p)$,
\[
 \nm{N(t)[u]}\le\nm{Z(t)}\le Ce^{-D_+(t)}\nm e
 \le C'e^{-D_+(t)}\nm u .
\]
\end{proof}

\subsection{Tracking and restriction to the original equation}
We now use the terminal projection to select a single tracking
orbit. This allows us to estimate differences between solutions
without a uniform bound on $PVD\Delta$ applied to the deviations.

\begin{prop}\label{res:track}
For \eqref{aux} let $E(t)=\nm{z(t)-\Gamma(\pi z(t))}$.
On $0\le t\le T\le\infty$ there exists a single graph
solution $z_*(t)$ such that
\begin{equation}\label{track}
 E(t)+\nm{z(t)-z_*(t)}\le C e^{-(\Lambda-C_0+\nu)t}E(0).
\end{equation}
If $\lambda$ is fixed, the exponent in the exponential can be
replaced by $-(\lambda+\nu)t$. Suppose \eqref{aux} agrees with
\eqref{pde} in a uniform $\X$ neighborhood of the graph over
$P B_R$. Then \eqref{tworates} holds for \eqref{pde} in this
chart. For each $r<R$, \eqref{track} holds for original solutions
with $\nm{\pi z(t)}\le r$ throughout the interval and $E(0)$
sufficiently small independently of $\eps$.
\end{prop}
\begin{proof}
For finite $T$, we propagate the family of translates
$\Gamma(p)+se$ ($0\le s\le1$) forward over $[0,T]$, where
$e=z(0)-\Gamma(\pi z(0))$. Each translate differs from $J$
by a bounded map and satisfies the same derivative bound as
$\Gamma$. As in Proposition~\ref{build}, we fix the terminal
coordinate $\pi z(T)$ and differentiate the selected trajectories
in $s$. At $s=1$ we recover $z(t)$ and at $s=0$ a graph
trajectory $z_*(t)$. Estimate \eqref{liftedmixed} with weight
$w_+$ bounds this derivative at every $t\in[0,T]$ by the right side of
\eqref{track}. Integrating in $s$ and applying the uniform graph
slope bound yields \eqref{track}. For $T=\infty$, finite
dimensionality of $\ran P$ and the bound at $t=0$ allow us to
extract a convergent subsequence of the initial graph coordinates
obtained on finite intervals increasing to infinity. Continuous
dependence gives the estimate on the entire half-line.
For \eqref{pde} we apply the estimate up to a possible first exit
from the agreement neighborhood. Small $E(0)$ excludes this exit
and ensures $\nm{\pi z_*(t)}\le r+CE(0)<R$. Along the graph
the equations and their derivatives agree, so \eqref{tworates}
also holds in the chart.
\end{proof}

In fact, any solution of \eqref{pde} that meets the graph
$\Gamma$ lies on it throughout the entire preceding connected
time interval spent in the chart. Locally this follows by solving
\eqref{base} backwards and invoking backward uniqueness. For
uniqueness, the difference $w$ of two solutions on a compact
interval satisfies $w_t=-A_Dw+g$, where $A_D=-D\Delta$ is
self-adjoint and nonnegative and $\nm g\le C_\eps\nm w$. At
positive times both solutions are spatially smooth, as follows
by iterating the one-derivative smoothing estimate of
Section~\ref{sec:test} on shorter subintervals. Wherever $w\ne0$,
setting $q=(A_Dw,w)/\nm w^2$ in $H^4$ gives
\[
 q'=\frac{-2\nm{(A_D-q)w}^2+2((A_D-q)w,g)}{\nm w^2}
 \le C_\eps^2/2,\qquad
 (\log\nm w)'\ge-q-C_\eps ,
\]
so a nonzero difference cannot vanish at a later time. Local
continuation of the projected orbit together with continuity of
$\Gamma$ extends the conclusion to the entire interval.

\begin{proof}[Proof of Theorem~\ref{A}(2)]
We set $B_*=I_bMI_b$, $C^0=C_L$, and $\nu=\beta/2$, enlarging
$C_0$ if needed to bound the fixed operator constants. For
$0<a\le1$ let $c_a(y)=\chi(\nm y/a)y$, where $\chi$ is a smooth cutoff
function equal to $1$ on $[0,1]$ and $0$ on $[2,\infty)$, and
define
\[
 \bar z=c_a(I_b z)+c_a((I-I_b)z),\qquad
 \mathcal H(z)=F(x,\bar z)-B_*\bar z .
\]
The cutoff $c_a$ has derivative bounded independently of $a$. On
an input in $X_b$, the derivative $\D\bar z$ takes values in
$X_b$, where $I_bM-B_*$ vanishes. Since $\nm{\bar z}\le Ca$,
smooth substitution gives \eqref{banderr} with $\delta\le Ca$.
By Lemma~\ref{res:exterior} we can take $C_*$ independent of
$a$ and of the fixed width $L$. First choose $a$ small enough
for Lemma~\ref{res:mixed} and the accuracy $\eta$ in
Proposition~\ref{build}, then take a sufficiently wide fixed
band. Its shift and lift give \eqref{rates} and \eqref{approx}.
For fixed test and principal bounds, the prefactors can be
kept fixed as $\eta$ and $d-\beta/2$ decrease, by making the
errors in Lemma~\ref{res:mixed} small enough. The band width
and parameter thresholds can depend on these choices. We used
$|\lambda-\Lambda|\le C_0$ in advance, so this argument also
applies to a general reference in the
\hyperlink{oneband}{one-band sufficient condition}.

Because \eqref{aux} and \eqref{pde} agree whenever $\nm z\le ca$
for a fixed constant $c>0$, estimate \eqref{stage} and the
uniform bound on $J$ ensure that the graph over $PB_R$ lies
strictly inside this region for a sufficiently small fixed $R>0$.
Propositions~\ref{build} and~\ref{res:track} now yield all
assertions of Theorem~\ref{A}(2).
\end{proof}
\subsection{Dependence on the reaction time at fixed rank}\label{sec:parameters}
Changing the rank need not produce a continuous family of graphs.
At a fixed band, however, the construction accommodates a moving
coordinate space. We record the precise local regularity
statement used in Section~\ref{sec:recovery} for block-diagonal
diffusion.

\begin{prop}\label{joint}
Consider a compact interval of positive $\eps$ with
$D,\mathcal R,F$ fixed and a common finite Fourier support for
the varying projections $P,I_b$ of constant ranks. Suppose the
estimates for Proposition~\ref{build} hold uniformly there with
continuous references $\Lambda$ and shifts $\lambda(z)$, and
fixed $\nu>0$. Suppose $P,I_b,B_*,R_\pm I_b,J P$
are $C^1$ in operator norm, and $\mathcal H$ is jointly $C^1$
with
\[
 \nm{\partial_\eps\mathcal H(z)}
   \le C_I(1+\nm z),\qquad
 \nm{(C^0(z)-\A_\eps|_{X_b}-B_*|_{X_b})I_b z}\le C_I.
\]
Here $C_I$ may depend on the interval and ranks. Then the graphs
of Proposition~\ref{build} are jointly $C^1$ in $\eps$ and the
coordinates in any local $C^1$ frame of $\ran P$, with one-sided
derivatives at included endpoints.
\end{prop}
\begin{proof}
We consider the finite-stage histories of Proposition~\ref{build}
on $[-T,0]$ over a compact set of terminal parameters. By the
integral equation with principal operator $D\Delta$ and the
inverse function theorem, each finite-stage map is jointly $C^1$.
Normalizing $w_-(0)=1$, we first obtain
\[
 \sup_{[-T,0]} w_-(s)\nm{z(s)}\le C_I'
\]
uniformly in $T$. We integrate the low component backwards from
the bounded terminal value and the high component forwards
from its zero initial value. For the band we use
\eqref{reference} in both directions. Its initial $R_-$ part
vanishes, and the error from replacing the band generator by
$C^0(z)$ is bounded by hypothesis and \eqref{aux}. The kernels
are integrable and $w_-\le1$ since the rates are large.

Differentiating with respect to $\eps$ produces the additional
source term
\[
 -\eps^{-2}\mathcal R z+(\partial_\eps B_*)z+
          \partial_\eps\mathcal H(z),
\]
whose weighted supremum is bounded independently of $T$.
Integrating this extra source in each component with the same
kernels before absorption adds at most a constant times this
supremum to the right side of \eqref{mixed}. Write
$Z=\partial_\eps z$. Differentiating $z(-T)=(JP)Vz(-T)$ and
$\pi z(0)=p(\eps)$ gives
\[
 Q_-Z(-T)=Q_-\partial_\eps(JP)Vz(-T),\qquad
 \pi Z(0)=p'(\eps)-(\partial_\eps\pi)z(0).
\]
The first term is bounded with weight $w_-(-T)$ and the second
without a weight. Hence $\sup_{[-T,0]}w_-(s)\nm{Z(s)}\le C_I''$.

The stage convergence of Proposition~\ref{build} is uniform
on the compact parameter set. The projected equations in local
frames therefore give convergence of histories on compact
past intervals even for converging parameters. The extra
sources converge there by joint continuity. The same compactness
argument applies to the variations. Two limits have difference
solving the homogeneous variational equation with zero terminal
projection, so the $w_+$ argument again gives uniqueness.
Integration in the local coordinates and the parameter proves
the assertion.
\end{proof}

The operator hypotheses hold locally for the cutoff of
Theorem~\ref{A}(2) whenever the spectral ranges and physical
coordinates vary smoothly with the stated uniform bounds, in
which case $(C^0-\A_\eps|_{X_b}-B_*|_{X_b})I_b z=0$. In
Section~\ref{sec:selection}, the change in the reference matrix
acts only where the band argument is bounded. In both settings,
differentiating each cutoff produces at most linear growth in
$\nm z$, since its projected argument has parameter derivative
bounded by $C_I\nm z$.

%% file: selection.tex
\section{Selecting physical coefficients on a prescribed ball}\label{sec:selection}
To use the construction of Section~\ref{sec:construction} on a
prescribed ball, we select the physical coordinates from the
pencil. On suitably separated bands we can approximate
compressed multiplication by its spatial mean. This gives a
sufficient test using a matrix of fixed size at each crossing.
For a conjugate pair we must also separate the two motions at
the same wave vector.

\subsection{Left and right spectral coordinates}
Fix a regular level $\theta$ satisfying \eqref{angle}, and
consider $\Lambda\to\infty$ with $\eps\Lambda\to\theta$ without
prescribing the rank in advance. At crossing $i$, we select the
real eigenspace in the real case and the eigenspace associated
with $b_i+\mathrm i\omega_i$ in the case of a conjugate pair.
Denote its right frame by $L_i(\rho)$ and its left coordinate map
by $W_i(\rho)$, so that
\begin{equation}\label{frames}
 W_i L_i=I,\qquad L_i W_i\ \text{is the corresponding spectral projection}.
\end{equation}
At $\rho=0$, these projections are the limits taken from positive
radii using the distinct groups of $S(\rho)$ in \eqref{slow}. The
associated spatial mean at a slow field $v$ is
\begin{equation}\label{mean}
 M_i(v)= W_i(\rho_i)\av{\D_z F(x,Kv(x))} L_i(\rho_i).
\end{equation}
For a conjugate pair, we always take the complex-conjugate
construction on the opposite eigenvalue. The coordinate space is
real for a real crossing, and complex of dimension $m_i/2$ for a
conjugate pair. Changing the basis at a crossing conjugates
\eqref{mean}. We use the chosen frames also away from the
crossing. A smooth change of frame equal to the identity there
changes the band coordinates by $o(1)$ for fixed width, so the
same estimates apply.

Let $e(n)$ denote the successor of $n$ in $\SSS$. Given a fixed
direct-sum decomposition of the coordinate space into subspaces
$E_{ia}$, we assign one integer $n_{ia}\in\SSS$ to each summand
satisfying
\begin{equation}\label{boundedoffset}
 |n_{ia}-x_i|\le C_1,\qquad x_i=r_i(\eps\Lambda)/\eps .
\end{equation}
A single summand is permitted. We define
\[
 (n_{ia}^{\rm in},n_{ia}^{\rm out})=
 \begin{cases}
 (n_{ia},e(n_{ia})),&d_i>0,\\
 (e(n_{ia}),n_{ia}),&d_i<0,
 \end{cases}
 \qquad
 t_{ia}^{\rm in,out}=\eps^{-1}b_i(\eps n_{ia}^{\rm in,out}).
\]

\begin{con}\label{select}
Start with the spectral subspaces at each wave for rates
$<\Lambda$. In the crossing neighborhoods replace the decision
for group $i$ by keeping $L_i(\eps j)E_{ia}$ when $j\le n_{ia}$
if $d_i>0$ and when $j>n_{ia}$ if $d_i<0$. At zero use the
small-radius neighborhood of \eqref{slow} for every slow group.
Take the resulting real sum $E$, and let $P$ be the orthogonal
projection of $\Y$ onto $VE$.
\end{con}

The modifications occur only at bounded distance in rate from
$\Lambda$, so for sufficiently small $\eps$ the resulting
projection $P$ is independent of the choice of sufficiently small
fixed crossing neighborhoods. The same selection rule is applied
at opposite wave vectors $k$ and $-k$. By \eqref{angle} and its
extension across the crossing neighborhoods, $V:E\to VE$ is
invertible with a uniformly bounded inverse $J$. Here $VJp=p$,
so this lift has no omitted slow component. Moreover, there
exist constants $0<c<C$ such that
\begin{equation}\label{core}
 P\text{ retains all slow fields on }j\le c\Lambda
 \quad\text{and vanishes on }j\ge C\Lambda .
\end{equation}
Indeed, at a positive regular level $\theta$, the zero-frequency
fast spectrum must lie strictly above $\theta$ by \eqref{angle}
and regularity, so near $\rho=0$ the slow cluster projects onto
the entire slow coordinate space. At level zero the same holds
for $j\le c\Lambda$ by the positive slopes in \eqref{slow}.
For the upper cutoff, \eqref{stable} and the large-radius
bound give $\rho\le C\eps\Lambda$ on the principal sublevel
as in Proposition~\ref{countprop}. The modified modes satisfy
\eqref{annuli}.

\subsection{A condition along the critical branch}
Fix $0<R<R_{\mathrm{out}}$, and suppose that $M_i(v)$ preserves
each summand $E_{ia}$ whenever $\nm v\le R_{\mathrm{out}}$. With
respect to a fixed inner product on $E_{ia}$, denote the smallest
and largest eigenvalues of the Hermitian part (or symmetric part,
for real spaces) of $M_i(v)|_{E_{ia}}$ by $\alpha_{ia}(v)$ and
$\beta_{ia}(v)$. We define
\begin{equation}\label{margin}
 \Delta_*=\inf_{\nm v\le R_{\mathrm{out}}}\left[
 \min_{ia}\{t_{ia}^{\rm out}-\beta_{ia}(v)\}
  -\max_{ia}\{t_{ia}^{\rm in}-\alpha_{ia}(v)\}\right],
\end{equation}
where all comparisons inside the brackets are evaluated at the
same field $v$. For a finite sufficient test we may bound
the differences of the real parts of the Rayleigh quotients
pointwise at $|v|\le c_4R_{\mathrm{out}}$ and then integrate,
where $c_4$ is the embedding constant of $H^4$ into $C^0$.
Alternatively, to resolve a strict margin, truncate $v$ at
$|k|\le b$. The pointwise error is at most
$CR_{\mathrm{out}} b^{-5/2}$ by Cauchy--Schwarz on the Fourier tail.
We can then use a finite net of the truncated ball and quadrature
in $x$. Derivative bounds for $F$ on the compact range give the
Lipschitz constants, and the $H^4$ bound controls the first
spatial derivative uniformly.

\begin{main}\label{ball}
Assume \eqref{boundedoffset} and the stated invariance of the summands.
Fix $\gamma>\beta>0$ and $\eta>0$. For some $L,b_0$, the following
suffice along the family for all large $\Lambda$ and small $\eps$.
\begin{enumerate}
\item $\Delta_*\ge\gamma$.
\item For each $i$, distinct wave vectors in its band
$|b_i(\eps |k|^2)/\eps-\Lambda|\le L$ in the crossing
neighborhood have distance greater than $b_0$.
\end{enumerate}
Then \eqref{pde} has locally invariant $C^1$ graphs through zero
on $P B_R$ for Construction~\ref{select}, with \eqref{stage}
and \eqref{tworates}, where $\nu=\beta/2$ and
$|\lambda(z)-\Lambda|\le C_0$. In particular the relative
exponent is $\beta$, the absolute normal rate is at least
$\Lambda-C$, and the graph can be taken on a slightly larger ball.

As in Proposition~\ref{res:track}, tracking \eqref{track} holds if
$\nm{\pi z(t)}\le r<R$ throughout and $E(0)$ is small
independently of $\eps$.
For fixed equation, crossing data, inner products, offset bound and radii,
the larger radius, the bound on $|\lambda-\Lambda|$, the
prefactors in \eqref{tworates} and \eqref{track} and the allowed
initial tracking error for each $r<R$ can be fixed independently
of $\gamma,\beta,\eta$. The separation requirements, parameter
thresholds and $C_*$ in \eqref{stage} may depend on them.
\end{main}

For a sufficiently small ball we can instead use the spectrum
of $M_i(0)$. We group its generalized eigenspaces by the real
parts $c$ of their eigenvalues, taking a single sum for each
$c$. The groups need not be invariant under $M_i(v)$ for
$v\ne0$. Jordan blocks of $M_i(0)$ can affect the prefactors.

\begin{cor}\label{localmean}
At a regular level satisfying \eqref{angle}, use these groups
in Construction~\ref{select} with \eqref{boundedoffset}. Fix
$0<\beta<\gamma$ and $\eta>0$. Suppose
\begin{equation}\label{localgap}
 \min_{ia}\{t_{ia}^{\rm out}-\beta_{ia}\}
       -\max_{ia}\{t_{ia}^{\rm in}-\alpha_{ia}\}\ge\gamma ,
\end{equation}
where $\alpha_{ia}=\beta_{ia}=c$ on each group. One may also
keep an entire crossing space as one summand, using the extreme
real parts of $\spec M_i(0)$ as $\alpha_i,\beta_i$.

There exist $R>0$ and $L,b_0$ such that, under the wave
separation in hypothesis (2) of Theorem~\ref{ball} for these
$L,b_0$, the
following holds for all sufficiently small parameters of the
family. Equation~\eqref{pde} has locally invariant $C^1$ graphs
through zero on $P B_R$ and a slightly larger ball, with
\eqref{stage}, \eqref{tworates} and \eqref{track} as in
Proposition~\ref{res:track}. Here $\nu=\beta/2$ and the shift
$\lambda=\Lambda+O(1)$ is constant along trajectories. The
relative exponent is $\beta$ and the absolute normal rate is at
least $\Lambda-C$. The radii, prefactors, thresholds and allowed
initial tracking error for each $r<R$ are uniform along the family
after fixing $\gamma,\beta,\eta$. They may depend on these
choices, in particular on the strict loss $\gamma-\beta$.
\end{cor}

\subsection{Compression and the conjugate pair}
We prove Theorem~\ref{ball} and Corollary~\ref{localmean} by
reducing their variational equations to the framework of
Section~\ref{sec:construction}. For any multiplication matrix
$a(x)$, a band compression retaining only Fourier differences of
length $|q|>b$ satisfies
\begin{equation}\label{sap}
 \nm{\text{compression}}\le C\sum_{|q|>b}|\widehat a(q)|
                 \le C(1+b)^{-3/2}\no a3 .
\end{equation}
This follows from Young's inequality and Cauchy--Schwarz, because
the $H^4$ band weights are uniformly comparable by
Lemma~\ref{res:exterior} and the coordinate maps are uniformly
bounded. Moreover, wave vectors belonging to distinct crossing
groups on the band are separated by distance at least
$c\sqrt\Lambda$. Consequently, under hypothesis~(2) of
Theorem~\ref{ball}, only equal-wave terms need to be retained up
to an error bounded by \eqref{sap}.

We allow two additional error terms in \eqref{banderr}. First,
an error of norm $e(t)$ with uniformly small integral along every
trajectory segment adds at most $CM_w\int_0^T e(t)\di t$ to the
convolution bound in Lemma~\ref{res:mixed} for either weight
$w_\pm$. Thus \eqref{mixed}--\eqref{liftedmixed} still hold
if this integral is small enough. The same absorption works
in the presence of the extra inhomogeneous source in the proof
of Proposition~\ref{joint}.

Second, at equal wave vectors, a multiplication operator
compressed to a conjugate pair produces two off-diagonal blocks
coupling the two conjugate eigenvalues. Suppose that the band
derivative differs from $C^0(z)$ by an error of norm at most
$\delta+e(t)$ plus a matrix $O(t)$ of norm at most $C$ supported
exclusively on those off-diagonal blocks, satisfying along every
trajectory
\begin{equation}\label{Otime}
 \nm{\dot O(t)}\le \delta'\Lambda+C_* ,
\end{equation}
where $\delta'>0$ may be chosen arbitrarily small before fixing
$C_*$ and $L$. In eigenvalue coordinates, write
$A_b=\A_\eps|_{X_b}$, which is diagonal with entries $a_p$, and
define $U$ by setting $U_{pq}=-O_{pq}/(a_p-a_q)$ on those
off-diagonal blocks and zero elsewhere. Since
$|a_p-a_q|=2\omega_i(\eps j)/\eps\ge c\Lambda$ (including at
level zero, where $\omega_i'(0)>0$), we obtain
\[
 [A_b,U]=-O,\qquad \nm U\le C/\Lambda,\qquad
 \nm{\dot U}\le C\delta'+C C_*/\Lambda .
\]
These bounds hold in operator norm because the blocks have fixed
size and the wave decomposition is orthogonal. Conjugation
symmetry gives a real change of variables on real fields.
Write $B_0=C^0-A_b$. Substituting $b=(I+U)\widetilde b$,
we have
\[
 (A_b+B_0+O)(I+U)-(I+U)(A_b+B_0)-\dot U
   =[B_0,U]+OU-\dot U .
\]
Since $B_0$ is bounded and $\nm{(I+U)^{-1}-I}\le C/\Lambda$,
the resulting coefficient error, including the original
remainder, is at most $C(\delta+e(t)+\delta'+(1+C_*)/\Lambda)$
in norm. The exterior forcing changes by a bounded factor.
In the endpoint terms of Lemma~\ref{res:mixed} and on returning
to $Q_- Z$ the error is at most $CM_w/\Lambda$. Thus
\eqref{mixed}--\eqref{mixed2} hold with the prescribed accuracies,
as do their consequences in Propositions~\ref{build}
and~\ref{res:track}.

\subsection{Extension for a large ball}
On each band wave $k$, let $\mathcal B(v)$ act as $M_i(v)$ in
the $L_i(\eps j)$ coordinates and as its complex conjugate on the
other member of a conjugate pair, and extend $\mathcal B(v)$ by
zero on the exterior summands. We set $B_*=\mathcal B(0)$ in
\eqref{aux}. On $X_b$, let $R_+$ be the projection onto the
retained sum in Construction~\ref{select} along the omitted sum,
and set $R_-=I_{X_b}-R_+$. Both projections are independent
of the trajectory and uniformly bounded. We construct a cutoff
$\bar z$ so that
\begin{equation}\label{prep}
 \mathcal H(z)=F(x,\bar z)-B_*\bar z
\end{equation}
is bounded with bounded derivative. The low slow component of
$\bar z$, which determines the spatial mean, is cut off
separately so that its time derivative stays bounded even along
large auxiliary orbits.

Fix $R<R_1<R_2<R_{\mathrm{out}}$. On waves with $j\le J_0$ for a
large fixed $J_0$, let $z_s$ and $z_f$ be the components selected
by $P_s(\eps j)$ and $I-P_s(\eps j)$ in \eqref{slow}. Let $\ell$
be a smooth radial cutoff of $Vz_s$ that equals $Vz_s$ on the
ball of radius $R_2$, vanishes outside the ball of radius
$R_{\mathrm{out}}$, and satisfies $\nm\ell\le R_{\mathrm{out}}$.
For the low-frequency part of $\bar z$, we take
\[
 L_s(\eps j)\widehat\ell(k)\quad\text{in the slow cluster},
 \qquad c_1(z_f)\quad\text{in the fast cluster},
\]
with $c_1$ given by the cutoff formula in the proof of
Theorem~\ref{A}(2). Its fixed radius allows a tracking
neighborhood independent of the desired exponent. The multiplier
in the slow cluster acts wave by wave. For large $\Lambda$
these low waves are disjoint from the band.
Setting $z_b=I_bz$ and $z_o=z-z_s-z_f-z_b$, we take as
the remaining part of $\bar z$
\[
 \chi_b z_b+c_Z(z_o),\qquad
 \chi_b=\chi_0\big(\zeta\log(\nm{z_b}/Z)\big),
\]
where $\chi_0$ is smooth, takes values in $[0,1]$, equals $1$ on
$(-\infty,0]$ and $0$ on $[1,\infty)$. Set $\chi_b=1$ at
$z_b=0$. Here $Z$ is a large fixed radius and $0<\zeta<1$.
On $X_b$ the band cutoff has derivative $\chi_b I+O(\zeta)$
and satisfies $\nm{\chi_b z_b}\le Ze^{1/\zeta}$.

For fixed $Z$ and $\zeta$, the map $z\mapsto\bar z$ is smooth
with value and derivative bounds independent of $J_0$ and $L$ for
all sufficiently large $\Lambda$, so \eqref{aux} holds for
\eqref{prep}. Moreover, \eqref{slow} on low modes together with
the loss of one derivative on $j>J_0$ gives
\begin{equation}\label{closeness}
 \no{\bar z-K\ell}3\le
 C\left(\eps J_0 R_{\mathrm{out}}+\nm{c_1(z_f)}+J_0^{-1/2}Z e^{1/\zeta}\right).
\end{equation}
First choose $Z$ large enough to include the band and remaining
high parts of $Jp$ for $p\in P B_{R_2}$ with room to spare.
Only $R_2$ and the lift and projection bounds enter this choice.
We then take $\zeta$ small, $J_0$ large and
finally $\eps$ small. The first and third terms in
\eqref{closeness} become arbitrarily small while $\no{\bar z}3$
remains bounded independently of the desired accuracy. In
particular, the $H^2$ product bound and the uniform $H^4$ bound
on $\D\bar z$ yield
\begin{equation}\label{lowprep}
 \sup_z\nm{\D\mathcal H(z)}_{H^4\to H^2}\le C,
\end{equation}
uniformly in these choices.

To control the middle term $\nm{c_1(z_f)}$ in \eqref{closeness},
consider any trajectory segment of \eqref{aux} starting at $t=0$,
and let $t_*$ be the first time (if any) at which
$\nm{z_f}\le2$. Before $t_*$, the cutoff $c_1(z_f)$ vanishes. For
$t\ge t_*$, we have
\begin{equation}\label{fastcut}
 \nm{c_1(z_f(t))}\le C e^{-c(t-t_*)/\eps}+C C_*\eps .
\end{equation}
Indeed, for small $\eps J_0$, spectral separation from zero and
triangularization bound the linear evolution on the low fast
cluster by $Ce^{-ct/\eps}$. The term $B_*z$ has no component
there and the remaining source $\mathcal H$ is bounded by
$C_*$. Consequently, the integral of the exponential
term over the entire segment is at most $C\eps$, independently of
the segment length.

On the identity and transition regions of the cutoff defining
$\ell$ we have $\nm{Vz_s}\le R_{\mathrm{out}}$. The equation for
$Vz_s$ has generator $-j S(\eps j)$ on these low waves and a
bounded source. Thus $\dot\ell$ is bounded by a constant depending
on $J_0,C_*$. Also $\nm{\A_\eps|_{X_b}}\le C\Lambda$ by the
crossing frames. On the transition region of $\chi_b$,
$\nm{z_b}\ge Z$ and $|\dot\chi_b|\le C\zeta\nm{\dot z_b}/\nm{z_b}$.
Using \eqref{aux} and enlarging the additive constant gives
\begin{equation}\label{chitime}
 |\dot\chi_b|\le C\zeta\Lambda+C_* ,
\end{equation}
where the coefficient $C$ of $\zeta\Lambda$ is fixed before
$\zeta$ is chosen, while $C_*$ may depend on $\zeta$.

\begin{proof}[Proof of Theorem~\ref{ball}]
With $\mathcal H$ defined by \eqref{prep}, the band derivative is
\[
 A_b+(1-\chi_b)B_*|_{X_b}+
               \chi_b I_b\D_z F(x,\bar z)|_{X_b}+O(\zeta),
\]
because $\D\bar z$ restricted to $X_b$ differentiates only the
band cutoff. The first inequality in \eqref{sap} (applied to the
full Fourier sum) together with \eqref{closeness} bounds the
compressed multiplier independently of $\zeta$. Replacing
$\bar z$ by $K\ell$ introduces an error of norm at most
$C\no{\bar z-K\ell}3$ by the same bound and smooth substitution.
By \eqref{fastcut}, this is the sum of an arbitrarily small
uniform error and one with integral $O(\eps)$. The terms between
different waves contribute at most $C(1+b_0)^{-3/2}$ by
\eqref{sap}. On each wave the diagonal blocks of the compressed
multiplier at $K\ell$ differ from $M_i(\ell)$ and, for a pair,
its conjugate by $o(1)$ for fixed $L$, by continuity of the
frames. The off-diagonal blocks within a pair, including the
factor $\chi_b$, satisfy \eqref{Otime} by \eqref{chitime} and
the estimate on $\dot\ell$. We take the reference operator
\[
 C^0(z)=A_b+(1-\chi_b)B_*|_{X_b}+\chi_b\mathcal B(\ell)|_{X_b}.
\]

At each state $z$ compute the minimum omitted rate $a_{\rm out}$
and maximum retained rate $a_{\rm in}$ inside the brackets of
\eqref{margin} using $(1-\chi_b)M_i(0)+\chi_b M_i(\ell)$.
Set $\lambda(z)=(a_{\rm out}+a_{\rm in})/2$ before taking any
infimum over states. For one omitted and one retained unit
direction, subtract from each principal rate the real part of
the corresponding Rayleigh quotient. With $\ell$ fixed, the
difference of these corrected rates is affine in $\chi_b$
and at least $\gamma$ at both endpoints by \eqref{margin}.
Taking the extrema over directions gives
$a_{\rm out}-a_{\rm in}\ge\gamma$.

Take $L$ large enough to contain all decision endpoints, using
\eqref{boundedoffset} and \eqref{three}. By monotonicity of
$b_i$ in its crossing neighborhood, the bounds extend to all
retained and omitted modes in the band, respectively. The
scalar imaginary terms in a conjugate pair have zero Hermitian
part in each chosen inner product. Thus in the direct sum
inner product the shifted generator has Hermitian part at
least $\gamma I/2$ on the retained sum and at most
$-\gamma I/2$ on the omitted sum. Differentiating squared
norms and returning to the physical norm gives \eqref{reference}
with $d=\gamma/2$.

We make the choices of Lemma~\ref{res:mixed} with $\nu=\beta/2$,
taking $b_0$ large and then $\Lambda$ sufficiently large for
the fixed cutoffs and $L$. For $p\in PB_{R_1}$ the low part of
$Jp$ lies in the slow cluster and $VJp=p$. The high cutoff
arguments lie strictly inside the identity regions by the
choice of $Z$. Once $C_*$ is fixed we can make the value
error in \eqref{stage} small by increasing $\Lambda$. Thus all
cutoffs are the identity in a uniform $\X$ neighborhood of the
graph over $P B_{R_1}$, where \eqref{aux} and \eqref{pde} agree
together with their derivatives.

The prefactor in \eqref{reference} and the bound on
$|\lambda-\Lambda|$ use only the fixed frames, metrics, offset
bound, radii and equation. Lemma~\ref{res:mixed} has uniform
prefactors after absorption. With $\min(1,\eta)$ in
\eqref{stage}, the slope bound and the margin in the identity
regions are uniform as well. Propositions~\ref{build}
and~\ref{res:track} now give the asserted uniformity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{localmean}]
Set $B_*=\mathcal B(0)$ and $C^0=A_b+B_*|_{X_b}$, and take the
constant shift $\lambda$ to be half the sum of the minimum and
maximum in \eqref{localgap}. By \eqref{boundedoffset} and
\eqref{three}, $|\lambda-\Lambda|$ is uniformly bounded. Once
$L$ contains all decision endpoints, monotonicity of $b_i$ gives
a spectral margin of at least $\gamma/2$ on each side. Fix any
$d$ with $\beta/2<d<\gamma/2$. In both time directions of
\eqref{reference}, the evolution norms at time distance $t\ge0$
are bounded above by
\[
 C(1+t^{l+m-1})e^{-\gamma t/2}
 \le C_d e^{-dt},\qquad
 C_d=C\sup_{s\ge0}(1+s^{l+m-1})e^{-(\gamma/2-d)s}<\infty .
\]
Only the fixed Jordan blocks of $M_i(0)$ contribute polynomial
factors. The imaginary parts of the principal generator give
scalar rotations, and the frames and coordinate maps are
uniformly bounded. We include $C_d$ in $C_0$ before selecting
the error tolerances in Lemma~\ref{res:mixed} for $\nu=\beta/2$.

Now take $R_{\mathrm{out}}\le1$ small. Replacing the mixed
reference operator in the proof of Theorem~\ref{ball} by the
fixed operator $C^0$ adds one error term,
\[
 \nm{\chi_b(\mathcal B(\ell)-\mathcal B(0))}\le C R_{\mathrm{out}} ,
\]
which follows from smoothness in \eqref{mean} and requires no
invariance of the summands for $\ell\ne0$. For
$R=R_{\mathrm{out}}/3$ and $R_1,R_2$ fixed intermediate
fractions of $R_{\mathrm{out}}$, the rescaled radial cutoff of
$Vz_s$ has uniformly bounded first derivative. On band inputs
only the band cutoff is differentiated. We first shrink
$R_{\mathrm{out}}$ to meet the prescribed tolerance and then
make the remaining choices as in Theorem~\ref{ball}.
Propositions~\ref{build} and~\ref{res:track} give the estimates
with the fixed strict loss $\gamma-\beta$.
\end{proof}
\subsection{Simultaneous separation and existence at every regular level}
For each crossing, the band contains only a bounded number of
integer energies. To separate the corresponding wave vectors
simultaneously across all crossings, we adapt the congruence
method of \cite[Lemma 3.1]{LuScalar} and
\cite[\S3.2]{LuClusters}. The energy centers here need not be
multiples of a single common vector.

\begin{lem}\label{crt}
Let $U$ be an integer matrix with $p$ rows, none zero, and
$\mathbf m\in\Z^p$. Given $B_0,b>0$ and a positive integer $M_0$,
one can impose a residue class $z=z_0\bmod M$, with
$z_0=0\bmod M_0$ and $M$ independent of $\mathbf m$, so that in each set
\begin{equation}\label{sep}
 \{k\in\Z^3:\ \big||k|^2-m_i-(Uz)_i\big|\le B_0\}
\end{equation}
distinct vectors have distance $>b$.
\end{lem}
\begin{proof}
For each row index $i$, each nonzero vector $a\in\Z^3$ with
$0<|a|\le b$, and all integer offsets $h,h'\in[-B_0,B_0]$, a
pair of vectors $k,k+a$ in the set \eqref{sep} would satisfy
\[
 D_a=|a|^2,\quad k\cdot a=w=(h'-h-D_a)/2,\quad
 |a\times k|^2=D_a(m_i+U_i z+h)-w^2 .
\]
Only integral values of $w$ need to be considered. For each such
tuple $(i,a,h,h')$, we select a distinct odd prime $q$ not
dividing $M_0D_a$ or a fixed nonzero entry of the row $U_i$, such
that $-D_a$ is a quadratic nonresidue modulo $q$. To see that
we can avoid any finite set of primes, take a positive integer
$u\equiv-1\bmod 8D_a$ congruent to $1$ modulo each excluded
prime not dividing $8D_a$.
Recall that for an integer $c$ and positive odd $u$, the Jacobi
symbol $(c/u)$ is the product of the Legendre symbols $(c/q)$
over the prime factors $q$ of $u$, counted with multiplicity.
Quadratic reciprocity yields $(2/u)=1$ and $(p'/u)=1$ for every
odd prime $p'$ dividing $D_a$, and since $u\equiv3\bmod4$, we
obtain $(-D_a/u)=-1$. Hence at least one prime factor $q$ of $u$
satisfies $(-D_a/q)=-1$. We then impose the linear congruence
\[
 D_a(m_i+U_i z+h)-w^2\equiv q\bmod q^2,
\]
which is solvable because $q\nmid D_a$ and $q$ does not divide the
chosen entry of $U_i$. On the orthogonal complement $a^\perp$
over $\mathbb F_q$, adjoining $a$ to a basis shows that the dot
product has determinant $D_a$ up to nonzero squares.
Diagonalizing this binary quadratic form and using $(-D_a/q)=-1$
shows that its only isotropic vector is zero. Thus the relation
$|a\times k|^2\equiv0\bmod q$ would imply $a\times k\equiv0\bmod q$,
contradicting the imposed congruence modulo $q^2$. Applying the
Chinese remainder theorem yields the desired residue class modulo
$M$, where $M$ equals $M_0$ times the product of the selected
prime squares. The primes are chosen independently of $\mathbf m$.
\end{proof}

\hd{\hypertarget{waiting}{Bounded waiting time for the residue classes}}
It remains to reach a prescribed residue class by adjusting the
rate. For $v\in\R^p$, let $V_v$ denote the orthogonal complement
of all integer linear relations satisfied by $v$, i.e., the
smallest real subspace with a rational basis containing $v$. Let
$U$ be a matrix whose integer columns form a $\Z$-basis of
$V_v\cap\Z^p$. These columns span $V_v$ over $\R$ by rational
elimination. Write $v=U\omega$. The coordinates of $\omega$
are rationally independent since otherwise $v$ would lie in a
smaller rational space. On the torus modulo $M$, the flow
$t\mapsto t\omega\bmod M$ enters every ball of a given positive
radius within a uniformly bounded time. Indeed the average
of each nonconstant character over an interval of length $T$
tends to zero uniformly in the starting point, by integration.
A smooth nonnegative bump with positive integral has an
absolutely convergent Fourier series. Its time averages therefore
converge to its positive mean uniformly over all translates.
For each prescribed class $z_0\bmod M$ and tolerance $\sigma>0$,
choose the support in a ball about $z_0$ so small that
$|Uu|_\infty<\sigma$ for all displacements $u$ in this ball.
In every sufficiently long interval we then find $t$ and
$z\equiv z_0\bmod M$ with $|tv-Uz|_\infty<\sigma$.

\begin{main}\label{exists}
At a regular level $\theta$, let $h(\eps)\to\infty$,
$\eps h(\eps)\to\theta$. For every sufficiently small $\eps$,
there are projections satisfying \eqref{core} and
$\lambda_{\rank P}=h(\eps)+O(1)$ with locally invariant $C^1$
graphs through zero on some fixed ball, uniformly bounded slopes
and a positive uniform relative exponent, if and only if
\eqref{angle} holds. For necessity one may even use any sequence
with $\eps\lambda_{\rank P}\to\theta$ and growing rank.
\end{main}

\begin{proof}
Necessity follows from Theorem~\ref{necessaryfast} at a positive
level and holds automatically at level zero. For sufficiency, we
set $v_i=1/d_i$ and take $U$ for $V_v$, with one row per
crossing. Since $v_i\ne0$, no row vanishes. Given $L,b_0$,
apply Lemma~\ref{crt} with $M_0=1$ to the integer centers
$\mathbf m=(\lfloor r_i(\eps h)/\eps\rfloor)_i$ and
$B_0=CL+4+\max_i|1/d_i|$, using the constant in \eqref{annuli}.
By the \hyperlink{waiting}{bounded waiting time} there are
$0\le t\le C(L,b_0)$ and an allowed $z$ with $|tv-Uz|_\infty<1$.
For every reference $\Lambda=h+t+s$, $0\le s\le1$, uniformly on
these bounded ranges,
\[
 r_i(\eps\Lambda)/\eps=r_i(\eps h)/\eps+(t+s)/d_i+o(1).
\]
Thus the separated sets in \eqref{sep} cover the bands for
the entire interval of references.

We now adopt the real-part subdivisions of
Corollary~\ref{localmean}. Because the slopes $d_i$ are nonzero,
only a bounded number of corrected levels $b_i(\eps j)/\eps-c$
from the crossing neighborhoods fall inside $[h+t,h+t+1]$. A
subinterval of fixed positive length therefore avoids all of
them. Take its midpoint as $\Lambda$ and retain precisely the
groups with corrected rate below $\Lambda$ near each crossing.
By \eqref{three} and the nonzero slopes the decision endpoints
satisfy \eqref{boundedoffset} with a fixed bound. The gap in
\eqref{localgap} has a fixed positive lower bound. Both bounds
are independent of $L,b_0,t$, so the separation parameters
can be chosen in the order required by Corollary~\ref{localmean}.
The dimension lies between the counts at $\Lambda\pm C$.
By Lemma~\ref{res:exterior} at these two references,
$\lambda_{\rank P}=h(\eps)+O(1)$.
\end{proof}

For all $l,m\ge1$, Theorem~\ref{exists} covers open sets of
systems with nonzero cross diffusion. For instance, take any
fixed symmetric positive definite $D$ with nonzero cross
block and simple spectrum of the slow block $D_{vv}$.
Set $A=I$ and $H=0$. The
resulting pencil is symmetric and satisfies
$B(\rho)\ge\rho\min\spec D$, and the distinct slow slopes yield
regularity and \eqref{angle} at all sufficiently small positive
levels by \eqref{slow}. Fix such a level sufficiently close
to zero. The slopes and simple crossings persist near $(A,H,D)$.
Stability persists near zero by \eqref{slow}, at infinity by
the symmetric part and in between by compactness. The inverse
bound persists by compactness and the one-sided argument after
\eqref{angle}. This allows $H\ne0$ and arbitrary smooth
order-one kinetics vanishing at zero.

%% file: collision.tex
\section{A sharp obstruction with a parabolic limit}\label{sec:collision}
We now distinguish failure of normal domination from failure
of the graph itself. At a resonance in a system with fixed
cross diffusion, an arbitrarily small nonzero transfer from
one slow variable changes the length of a Jordan chain. If the
observation retains a conserved mean and more than half of the
pure slow directions supplying this transfer on the resonant
shell, no locally invariant Lipschitz graph on the unit chart
can meet a fixed neighborhood of zero. Below resonance we
construct graphs on the same chart and determine the sharp
limiting common cutoff.

\subsection{The collision and the nonlinear family}
Take one fast variable $u$ and three slow variables $v=(y,\xi,w)$,
set $h=17/8$, $\alpha(w)=12\sin^2(\pi w)$, $\gamma_0=1/2$, and
fix arbitrary $\kappa,\eta_0\ne0$. Writing
$a(w)=\eps^{-1}+\alpha(w)$, we consider the system
\begin{equation}\label{example}
 \begin{aligned}
 u_t&=\Delta u+\tfrac12\Delta y-a(w)(u-hy)-\gamma_0 u+\kappa\xi,\\
 y_t&=\tfrac12\Delta u+\Delta y-\gamma_0 y+\eta_0\xi^2,\\
 \xi_t&=3\Delta\xi-\gamma_0\xi+\eta_0 y^2,\\
 w_t&=\Delta w .
 \end{aligned}
\end{equation}
The eigenvalues of $D$ are $1/2,3/2,3,1$, and the reduced
diffusion is $S=\diag(33/16,3,1)$. Thus the limiting system has
a parabolic principal part together with bidirectional quadratic
coupling between $y$ and $\xi$. At the constant equilibria
$(0,0,0,s)$, the linearization couples these components only
through the map $\xi\mapsto(\kappa\xi,0)$. We call $\xi$ the
sender and $(u,y)$ the receiver. The receiver block of
$B(\rho)$ and its eigenvalues are
\begin{equation}\label{receiver}
 B_2(\rho)=
 \begin{pmatrix}1+\rho&\rho/2-h\\ \rho/2&\rho\end{pmatrix},
 \qquad
 b_\pm(\rho)=\rho+\tfrac12\pm\tfrac12\sqrt{(1-4\rho)(1-\rho/4)} .
\end{equation}
Its determinant is $\rho(33/16+3\rho/4)$ and its trace is
positive, so \eqref{stable} holds. At
\begin{equation}\label{point}
 \rho_*=\tfrac14,\qquad \theta_*=\tfrac34,
\end{equation}
both scaled eigenvalues of $B_2(\rho)$ collide with $3\rho_*$,
and the resulting double eigenvalue of $B_2(\rho_*)$ has a
nonzero nilpotent part.

On $0<\rho<\rho_*$ the square root in \eqref{receiver} has
negative second derivative. Hence $b=b_-$ is strictly convex
with $b'(0)=33/16$. By the tangent at zero and the chord to
$(\rho_*,\theta_*)$ we have $\rho<b(\rho)<3\rho$. Also
$b_+'=2-b'<0$ and $b_+>\theta_*$. For $\rho>\rho_*$
both real parts exceed $\theta_*$, since for $\rho\ge4$
the square root is less than $\rho$.

Figure~\ref{fig:collision} shows the collision of the scaled
receiver and sender rates at $\rho_*$. For the linearization
at mean $s$ the receiver decay matrix is
$a(s)B_2(j/a(s))+\gamma_0 I$. The right panel shows the
chain in \eqref{chain} when $a(s)=4j$, even if $\eps j\ne1/4$.

\input{dispersion}

For a projection $P$ retaining all constant slow fields, let
$J_{\rm all}(P)$ denote the largest represented energy through
which \emph{all} slow fields are retained. Then
\[
 \rank P\ge3\,\#\{k\in\Z^3:|k|^2\le J_{\rm all}(P)\},
\]
with no a priori upper bound on $\rank P$ in terms of
$J_{\rm all}(P)$. We bound the common cutoff by testing the $\xi$
coefficients on a single shell. The obstruction on that shell
requires only the constant $w$ direction among the means.
We use all three constant fields for the conclusion about
$J_{\rm all}$. Under normal domination we can also bound the
total rank, even for projections that mix energies.

\begin{main}\label{collision}
Consider \eqref{example}. In parts (1) and (2) the chart
is $P B_1$ in the physical $H^4$ norm.
\begin{enumerate}
\item For each fixed $0<\theta<\theta_*$ and all sufficiently
small $\eps$ there are locally invariant $C^1$ graphs through
zero on this chart with a positive uniform relative exponent.
Their projections are ordinary componentwise cuts at energies
\begin{equation}\label{examplecuts}
 n_y=b^{-1}(\theta)/\eps+O(1),\qquad
 n_\xi=\theta/(3\eps)+O(1),\qquad n_w=\theta/\eps+O(1),
\end{equation}
where the inverse is taken below $\rho_*$. The slopes can be
bounded independently of $\theta$, allowing the required smallness
of $\eps$ to depend on $\theta$.
\item For every sufficiently small $\eps$, let $j$ be the first
represented energy at or above $1/(4\eps)$. Let $\Xi_j$ be the
space of pure $\xi$ waves at energy $j$, of real dimension $p_j$.
If $P$ retains the constant $w$ direction and
$\dim(\ran P\cap\Xi_j)>p_j/2$, there is no locally invariant
Lipschitz graph on $P B_1$ meeting the ball
$\nm z<r_*$, for some $r_*>0$ independent of $\eps$ and $P$.
In particular there is none through zero. No common Lipschitz
or value bound is required.
Consequently the sharp upper limit of $\eps J_{\rm all}(P)$
for Lipschitz graphs through zero on $P B_1$ with all constant
slow fields retained is $1/4$.
\item For uniformly normally dominated $C^1$ germs through zero
of uniformly bounded slope the upper limit of the scaled rank
$\eps^{3/2}\rank P$ is at most
\begin{equation}\label{rankbarrier}
 \NN(\theta_*)=\frac{4\pi}{3}\big[2(1/4)^{3/2}+(3/4)^{3/2}\big].
\end{equation}
This is the supremum over families, and no such family can
have a subsequence tending to this value.
\end{enumerate}
\end{main}

\subsection{Selecting the three cuts}
For any fixed $0<\theta<\theta_*$, the three crossing radii
$\theta/3<r=b^{-1}(\theta)<\theta$ are distinct. On the lower
receiver eigenline the second row of $B_2(\rho)$ gives
$u=2(b(\rho)-\rho)y/\rho$ for $0<\rho\le\rho_*$. The slope extends
continuously from $h$ at $\rho=0$ to $4$ at $\rho_*$. Hence
\eqref{angle} holds with a common inverse bound throughout
$(0,\theta_*)$.

\begin{proof}[Proof of Theorem~\ref{collision}(1)]
The three scalar spatial means defined by \eqref{mean} are
\begin{equation}\label{examplemeans}
 M_y(v)=-\gamma_0+(r b'(r)-b(r))\av{\alpha(w)},\qquad
 M_\xi(v)=-\gamma_0,\qquad M_w(v)=0 .
\end{equation}
For the first identity, differentiate the physical principal
rate $a b(j/a)$ in the relaxation coefficient $a$. At $j/a=r$
the derivative is $b(r)-rb'(r)$. Differentiating the simple
eigenvalue equation and applying the left coordinate map in
\eqref{frames} gives its negative as the coefficient of
$\alpha(w)$ in the generator. Both the linear transfer and the
quadratic cross reactions have zero diagonal compression.
The relaxation derivative in $w$ vanishes on the critical branch.

Set $d=b'(r)$ and $W=12(rd-b(r))\ge0$. Even after accounting for
the full variation of $M_y$, a gap of $3$ at $n_y$ leaves a
limiting interval of positive length
\begin{equation}\label{slack}
 3d-W=(3-12r)d+12b(r)>0 .
\end{equation}
We now arrange the other two cuts together with wave separation
inside this margin. Starting from $h_0=\theta/\eps$, choose
integer centers $m_y,m_\xi,m_w$ satisfying
\[
 |m_y-r/\eps|\le128,\quad m_y\equiv110\bmod128,\qquad
 |m_\xi-\theta/(3\eps)|<1,\quad |m_w-\theta/\eps|<1 .
\]
Apply Lemma~\ref{crt} with $M_0=128$ and the rational space of
$v_*=(1/d,1/3,1)$ as in the proof of Theorem~\ref{exists}. By the
\hyperlink{waiting}{bounded waiting time}, there exist
$0\le t\le C$ (with $C$ depending on the required separation) and
an admissible increment $Uz$ satisfying $|tv_*-Uz|_\infty<1$.
Then $n_y=m_y+(Uz)_y\equiv110\bmod128$. The next two
integers are excluded by \eqref{three} (the second is $16$
times an integer congruent to $7$ modulo $8$), so
$e(n_y)=n_y+3$. By Taylor expansion at $r$, the interval
\[
 \left(\frac{b(\eps n_y)}{\eps}+\gamma_0,\
       \frac{b(\eps(n_y+3))}{\eps}+\gamma_0-W\right)
\]
has length tending to \eqref{slack}. Since
$n_y-r/\eps=t/d+O(1)$, its endpoints differ from $h_0+t$ by
a bounded amount independent of the waiting time bound once
$\eps$ is small enough. As in Theorem~\ref{exists}, we can
prescribe all widths in \eqref{sep} before waiting. Only a
bounded number of levels $3j+\gamma_0$ and $j$ lie in the
interval. We take the midpoint of a longest remaining open
subinterval as $\Lambda$ and cut $\xi$ and $w$ at the
corresponding levels. This gives a strictly positive uniform
margin in \eqref{margin} on any fixed ball. The offsets in
\eqref{boundedoffset} and the lower margin used to choose
$L,b_0$ depend only on the fixed level and the data.

Applying Theorem~\ref{ball} with, for instance, $R=1$,
$R_{\mathrm{out}}=2$, and slope error at most $1$ completes the
proof of \eqref{examplecuts}. Because the slope $u/y$ is
uniformly bounded up to $\rho_*$, taking $\eps$ sufficiently
small for each fixed $\theta$ yields slopes bounded independently
of $\theta$.
\end{proof}

\subsection{A consequence of Lipschitz invariance}
A Lipschitz graph need not be differentiable at equilibrium. The
next lemma extends the bounded-slope limit of
\cite[\S4.2]{LuScalar} and \cite[\S5.3]{LuClusters} to oscillatory
modes, requiring only a finite-dimensional output of the
linearized flow. For a real matrix $L$, we write
$L=L_r+L_i+L_n$ for its commuting real semisimple, imaginary
semisimple and nilpotent parts. On the complex generalized
eigenspace of an eigenvalue $\mu$, these act as $(\Re\mu)I$,
$\mathrm i(\Im\mu)I$, and $L-\mu I$, respectively.

\begin{lem}\label{nilpotent}
Suppose a locally invariant Lipschitz graph passes through an
equilibrium $e$ of the flow $\Phi_\eps(t)$ of \eqref{pde}.
Let $Q$ be an orthogonal projection onto a finite wave space
containing all variables on the Fourier support of $P$. Suppose
a real matrix $L$ on $\ran Q$ satisfies
\[
 Q\,\D\Phi_\eps(t)(e)=e^{tL}Q\quad\text{on }\X,\qquad t\ge0 .
\]
Then there is a linear subspace of $\ran Q$ projecting
isomorphically by $\pi$ onto $\ran P$ and invariant under
both $L_r$ and $L_n$.
\end{lem}
\begin{proof}
Translate the equilibrium $e$ to zero. By the finite-dimensional
Rademacher theorem \cite[\S3.1]{EG}, the Lipschitz map $Q\Gamma$
is differentiable almost everywhere on its finite-dimensional
domain. The derivatives are bounded and $\pi Q=\pi$.
Hence along a sequence of differentiability points approaching
zero the derivatives converge to a linear map $J_0$ with
$\pi J_0=I$. For any fixed $t\ge0$, graph points sufficiently
close to zero remain on the graph through time $t$ by continuous
dependence and local invariance. If $Z$ is the difference of their
images then $\nm{QZ}\le C\nm{\pi Z}$ with the Lipschitz constant
of this graph. Moreover, by continuity of the flow
derivative at zero and the Lipschitz bound on the full graph, the
$Q$-component of $\Phi_\eps(t)\Gamma(p+h)-\Phi_\eps(t)\Gamma(p)$
equals
\[
 e^{tL}\big(Q\Gamma(p+h)-Q\Gamma(p)\big)+o(\nm h)
 \quad\text{as }p,h\to0 .
\]
Taking directional limits at the selected points and then
passing to zero gives $\nm{e^{tL}J_0h}\le C\nm{\pi e^{tL}J_0h}$
for all $h$ and $t\ge0$. Thus all planes $e^{tL}\ran J_0$
project isomorphically onto $\ran P$ with inverse uniformly
bounded in $t$.

Let $p_0=\rank P$, and represent $\ran J_0$ by a nonzero
decomposable $p_0$-vector. The induced generators on the
exterior power act by summing over factors. The induced real
semisimple part is diagonalizable with real eigenvalues,
and the induced nilpotent part is nilpotent by the
multinomial formula. Under the flow generated by $L_r+L_n$, we
retain the largest real exponent having a nonzero component, and
within that eigenspace the highest power of $t$. Dividing by this
exponential and power produces a nonzero limit vector that is an
eigenvector of the induced real part and lies in the kernel of
the induced nilpotent part. The powers $e^{nL_i}$ lie in a
compact group since $L_i$ is semisimple with imaginary
spectrum. Taking pairs of integers arbitrarily far apart whose
images approach the same limit gives $t_j\to\infty$ with
$e^{t_jL_i}\to I$. Thus the same rescaled limit occurs along
$t_j$ for the full motion. By compactness of orthonormal frames
after normalization, this exterior vector represents a plane
inheriting the inverse bound. Its exterior line is invariant
under both separate induced flows. Each therefore preserves
the plane, which consists of the vectors whose wedge with
the limiting vector is zero. Differentiating gives invariance
under $L_r$ and $L_n$.
\end{proof}
\subsection{Why the graph fails at the resonant shell}
At each constant equilibrium $e_s=(0,0,0,s)$, the linearization
of \eqref{example} decouples wave by wave. Adjusting the
conserved mean $s$ produces an exact collision for every
sufficiently small $\eps$, without varying any kinetic function.

\begin{proof}[Proof of Theorem~\ref{collision}(2)]
Assume that $P$ retains the constant $w$ direction. We first
show that a locally invariant Lipschitz graph on $PB_1$ meeting
a sufficiently small neighborhood of zero contains every
$e_s$ with $|s|\le1/2$.

On the slice $\av w=s$ each $e_s$ is locally attracting
uniformly in $\eps$ and $|s|\le1/2$. Indeed,
the linearization consists of the heat equation on mean-zero $w$,
decay rates $3j+\gamma_0$ on the sender $\xi$, and the receiver
block $-a(s)B_2(j/a(s))-\gamma_0I$ forced by $(\kappa\xi,0)$.
The receiver semigroup alone is bounded uniformly by
$Ce^{-\gamma_0t}$. To bound $e^{-\sigma B_2(\rho)}$ uniformly
over $\sigma,\rho\ge0$, we use the separated eigenvalues near
zero, triangularization with strict stability on compact
intervals away from zero and the symmetric part at infinity.
The forcing from $\xi$ therefore contributes at most
$C|\kappa|te^{-\gamma_0t}$. Since the singular term with factor
$\eps^{-1}$ is purely linear, the nonlinear remainder is
$O(\nm{z-e_s}^2)$ in $H^4$ uniformly. Writing $Ce^{-ct}$ for the
resulting linear decay bound, the integral equation gives
\[
 \sup_{0\le r\le t}e^{cr/2}\nm{z(r)-e_s}
 \le C\nm{z(0)-e_s}
     +C'\Big(\sup_{0\le r\le t}e^{cr/2}\nm{z(r)-e_s}\Big)^2
\]
while the solution remains small. For sufficiently small
initial distance, continuity bounds the left side by
$2C\nm{z(0)-e_s}$ for all $t\ge0$ and proves the asserted
stability and attraction.

Suppose the graph contains a point $z$ with $\nm z<r_*$, and set
$s=\av w$ at $z$. Then $|s|<r_*$ and $\nm{z-e_s}<2r_*$. For a
sufficiently small fixed $r_*>0$, the trajectory starting at $z$
stays in the chart and converges to $e_s$, so local
invariance and continuity imply $\Gamma(\pi e_s)=e_s$. The set of
values $s\in[-1/2,1/2]$ with $\Gamma(\pi e_s)=e_s$ is nonempty
and closed. To see that it is open, fix such an $s$. For
nearby $s'$ the graph point $\Gamma(\pi e_{s'})$ belongs to
the slice of mean $s'$ because $P$ retains the constant $w$
direction. By continuity it is close to $e_{s'}$. By stability
its trajectory stays in the chart and converges to $e_{s'}$.
Thus $\Gamma(\pi e_{s'})=e_{s'}$ by invariance and continuity.
This proves the assertion on the entire segment.

By \eqref{three}, we have $0\le4j-\eps^{-1}\le12$, so we may
choose $s\in[0,1/2]$ such that $a(s)=4j$. At energy $j$, the
$(u,y,\xi)$ block of the linearization at $e_s$ has the single
eigenvalue $-3j-\gamma_0$, with nilpotent part
\begin{equation}\label{chain}
 N=\begin{pmatrix}N_2&\kappa e_1\\0&0\end{pmatrix},\qquad
 N_2=-4j\big(B_2(1/4)-(3/4)I\big),\quad
 N_2^2=0,\quad N_2 e_1\ne0 .
\end{equation}
By the strict inequalities following \eqref{point}, no other wave
energy carries this real part in $(u,y,\xi)$, and since
$\gamma_0=1/2$, no $w$ rate equals $3j+\gamma_0$.

Apply Lemma~\ref{nilpotent} on a finite wave space containing
the support of $P$ and the entire shell $j$, and call the
resulting plane $G$. The spectral projection $Q_j$ of $L_r$
for $-3j-\gamma_0$ extracts precisely the $(u,y,\xi)$
components on this shell. Since it is a polynomial in $L_r$,
$G_j=Q_jG\subset G$. Let $r_j$ denote the dimension of
the $\xi$ image of $G_j$. Then
\[
 r_j\ge\dim(\ran P\cap\Xi_j).
\]
Indeed, if $f\in\ran P\cap\Xi_j$ is orthogonal to this image,
then for every $g\in G$,
\[
 (f,\pi g)=(f,Vg)=(f,VQ_jg)=0.
\]
Here we used orthogonality of $P$ and the support and component
of $f$. Since $\pi G=\ran P$, we have $f=0$, which proves
the dimension inequality even if $P$ mixes different waves.

Select $r_j$ vectors in $G_j$ whose $\xi$-components are linearly
independent. For any $(u,y,\xi)$, formula \eqref{chain} yields
$N^2(u,y,\xi)=(\kappa N_2e_1\xi,0)$, so the images of these
$r_j$ vectors under $N^2$ are linearly independent and lie in the
receiver block. Applying $N^2$ and then $N$ to any linear
relation shows that all $3r_j$ vectors obtained by applying
$I,N,N^2$ to the chosen $r_j$ vectors are linearly independent.
Since $L_n$ commutes with $Q_j$ and preserves $G$, all these
vectors lie in $G_j$. Injectivity of $\pi$ on $G_j$ implies
injectivity of $V$ there. Therefore
\[
 3r_j\le\dim G_j=\dim VG_j\le p_j+r_j,
\]
which contradicts $r_j>p_j/2$.

In particular, for projections retaining all constant slow
fields this rules out $J_{\rm all}(P)\ge j$, so
$\limsup\eps J_{\rm all}(P)\le1/4$. Conversely, since $b(r)<3r$
on $(0,\rho_*)$, equation \eqref{examplecuts} gives
$\eps J_{\rm all}(P)\to\theta/3$. Choosing fixed levels
$\theta\uparrow\theta_*$ with successively smaller thresholds on
$\eps$ yields a family defined for every small $\eps$ with
$\eps J_{\rm all}(P)\to1/4$ and uniformly bounded slopes,
although the domination constants in \eqref{dom} are not uniform
along this diagonal family.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{collision}(3)]
At any limiting level $\theta>\theta_*$, both receiver
directions lie in $E^<$ at strict radii near $\rho_*$,
contrary to \eqref{strictangle}. At $\theta=\theta_*$ take
strict radii decreasing to $\rho_*$ from above. The receiver
plane is contained in $E^>$ and orthogonal to $E^<$. Its
quotient norm is therefore the original norm. Passing to the
limit at each fixed $s\ge0$ in \eqref{strictbounds} would give
$\nm{\exp[-s(B_2(\rho_*)-\theta_*I)]}\le C$ for all $s\ge0$,
contrary to the nonzero nilpotent part in \eqref{chain}.
By Theorem~\ref{necessaryfast} and Proposition~\ref{countprop}
this excludes every subsequential scaled rank limit at or above
\eqref{rankbarrier}. The two radii $1/4$ in that count
come from the receiver and sender, and $3/4$ from $w$.
Part~(1) gives scaled rank limits tending to this supremum
as $\theta\uparrow\theta_*$.
\end{proof}

The threshold $1/2$ cannot be lowered using the resonant linear
block alone. Pair the real sine and cosine modes on the shell.
For each such pair $f,g$ the span of $v=e_\xi f+e_1 g$, $Nv$
and $N^2v$ is invariant under the linearization, where $e_\xi$
is the sender unit vector. The $\xi$ component of $v$ is $f$,
while the $y$ components of $Nv,N^2v$ are nonzero multiples of
$g,f$, respectively. This gives a graph over both $y$ directions
and one of the two $\xi$ directions on each pair.

\subsection{Tracking in the two-component system}
The receiver alone admits invariant graphs even through the
collision. Take $a=\eps^{-1}$ and $\gamma_0=0$ in the linear
receiver. For $\rho=\eps j>0$ set
\[
 u_k=2(\zeta_k-\rho)y_k/\rho ,
\]
where $\zeta_k=b_-(\rho)$ for real roots. For nonreal roots we
choose one root at $k$ and its complex conjugate at $-k$ (for
example, according to the sign of the first nonzero coordinate of
$k$). At $k=0$, we set $u_0=hy_0$. By \eqref{receiver}, these
relations define eigenlines, and the multipliers are uniformly
bounded over $\rho\ge0$ by continuity at zero, boundedness on
compact intervals, and linear growth of $\zeta_k$ as
$\rho\to\infty$. They therefore define a real invariant graph even
over the entire slow field. One can also retain slow
waves through any cutoff $n$ and set both fields to zero on the
omitted waves.

Whenever $\eps n\ge\rho_*$, these finite-rank graphs exhibit
uniform tracking at rate $c/\eps$ for some $c>0$. Indeed, on
$\rho<\rho_*/2$, project the initial state spectrally onto the
chosen line. The complementary component is bounded by a constant
times the vertical error and decays at a fixed positive scaled
rate by separation of the roots. On $\rho\ge\rho_*/2$ we use
the given slow coefficient on retained waves and zero on omitted
waves. The initial difference is bounded by the same graph
error. The full semigroup there decays uniformly in scaled time
by \eqref{stable}, triangularization and the large-radius bound.
Summing squares proves tracking and hence also the
linear quotient estimate. At a retained wave with nonreal roots
the tangent uses one eigenline and the quotient carries the other.
Their decay rates coincide, so \eqref{dom} fails for every
$\beta>0$ by spectral radii. It is the additional coupling from $\xi$ in
\eqref{example} that produces the longer Jordan chain in
\eqref{chain}.

%% file: dispersion.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[study]
\begin{scope}[shift={(8,0)}]
 \node[head] at (34,56) {Scaled decay rates};
 \fill[ink!5] (52.5,0) rectangle (69.3,49.5);
 \draw[axis] (0,0)--(73,0) node[right] {$\rho$};
 \draw[axis] (0,0)--(0,50);
 \foreach \x/\lab in {0/0,21/{0.1},42/{0.2},52.5/{1/4},63/{0.3}}{
    \draw[tick] (\x,0)--++(0,-1.05) node[below] {$\lab$};}
 \foreach \y/\lab in {11.25/{1/4},22.5/{1/2},33.75/{3/4},45/1}{
    \draw[tick] (0,\y)--++(-1,0) node[left] {$\lab$};}
 \draw[guide] (0,33.75)--(52.5,33.75)--(52.5,0);
 \draw[sea,stroke] plot coordinates {\receiverSlow};
 \draw[fire,stroke,dashed] plot coordinates {\receiverFast};
 \draw[plum,stroke,dash pattern=on .15pt off 2.2pt] (0,0)--(69.3,44.55);
 \draw[ink,stroke,dash pattern=on 4pt off 1.3pt on 1pt off 1.3pt]
              (52.5,33.75)--(69.3,37.35);
 \node[fire] at (23,47.7) {$b_+$};
 \node[sea] at (30,10) {$b_-$};
 \node[plum] at (30,23) {$3\rho$};
 \node[ink] at (61,27.3) {$\operatorname{Re} b_\pm$};
 \draw[thinlead] (61,30.3)--(64,36.2);
 \fill[ink] (52.5,33.75) circle (1.17);
 \node[align=center,font=\footnotesize] at (61,8) {Complex\\pair};
\end{scope}
\begin{scope}[shift={(113,0)}]
 \node[head] at (0,56) {One resonant wave};
 \node[anchor=east] at (-1.5,46.7) {$e_\xi$};
 \node[anchor=west] at (2.3,46.7) {sender};
 \draw[map] (-4,43)--(-4,36.4) node[midway,left] {$N$};
 \node[anchor=east,fire] at (-1.5,32.3) {$\kappa e_1$};
 \node[anchor=west] at (2.3,32.3) {fast axis};
 \draw[map] (-4,28.6)--(-4,22) node[midway,left] {$N$};
 \node[anchor=east,sea] at (-1.5,17.9) {$\kappa N_2 e_1$};
 \node[anchor=west] at (2.3,17.9) {eigenline};
 \draw[tick] (-26,11.7)--(24,11.7);
 \node[align=center] at (-1,4.2) {Three independent directions\\for two slow coefficients};
\end{scope}
\end{tikzpicture}
\caption{Scaled principal rates at the collision $(1/4,3/4)$
(left) and the nilpotent chain \eqref{chain} at $j/a(s)=1/4$
(right).}\label{fig:collision}
\end{figure}

%% file: arithmetic.tex
\section{Optimal relative exponents and curvature}\label{sec:arithmetic}
Theorem~\ref{exists} guarantees a positive relative exponent
whenever the physical projection condition holds at a regular
level. To determine the optimal exponent, we must also track
which positions of the crossing shells can occur simultaneously.
Even when the slow speeds at $\rho=0$ are rationally related, the
inverse dispersion curves need not satisfy the same relations.

\subsection{The arithmetic data}
Fix a regular level $\theta$ satisfying \eqref{angle}. We
optimize over families defined for \emph{every} sufficiently
small $\eps$. At $\theta>0$, we require
$\eps\lambda_{\rank P}\to\theta$. At $\theta=0$, we prescribe a
continuous function $h(\eps)\to\infty$ with $\eps h(\eps)\to0$
and require $\lambda_{\rank P}/h(\eps)\to1$. A reference rate
$\Lambda$ is said to lie on the same scale if it satisfies the
corresponding limit.

A \emph{whole cut} uses Construction~\ref{select} with a single
summand per crossing at a reference $\Lambda$ on this scale. The
energy centers are $x_i^\eps(\Lambda)=r_i(\eps\Lambda)/\eps$,
and we initially permit unbounded offsets satisfying
$n_i/x_i^\eps(\Lambda)\to1$ so that the switches remain inside
the chosen crossing neighborhoods. By Proposition~\ref{countprop}
and squeezing between the counts at $(1\pm o(1))\Lambda$, the
rank of such a cut lies on the required scale. In the
\emph{unrestricted} problem, we allow all projections $P$ of
Section~\ref{sec:test} on the same rank scale.

We record the two problems using lists of entries indexed by $a$.
Each entry carries an inverse curve $r_a$ (for the real-part
branch $b_a$), the slope $d_a$ of $b_a$, and two real numbers
$\alpha_a,\beta_a$.
\begin{itemize}
\item For whole cuts, we include one entry per crossing, taking
$\alpha_a,\beta_a$ to be the minimum and maximum real parts of
$\spec M_i(0)$.
\item For unrestricted projections, we include one copy of the
crossing for each distinct $c\in\Re\spec M_i(0)$ and set
$\alpha_a=\beta_a=c$.
\end{itemize}
Thus $r=(r_a)_a$ may have repetitions in the second problem.
The entries of $x^\eps(\Lambda)=r(\eps\Lambda)/\eps$ locate
the energy switches, with the retained side reversed when
$d_a<0$. We seek approximations to these positions modulo
integer translations preserving the required gaps. Set
$v=(1/d_a)_a$. By the \emph{rational span} of a set of real
vectors we mean the smallest real subspace with a rational
basis containing the set, equivalently the orthogonal
complement of their common integer relations.

\begin{defn}\label{position}
Define the affine space $\tau+\mathcal V$ of joint positions
in the following cases.
\begin{enumerate}
\item At $\theta>0$ suppose that any integer combination of
the $r_a$ constant on a neighborhood of $\theta$ is identically
zero there. Take $\tau=0$ and $\mathcal V$ the rational span
of the vectors $r(t)$ for $t$ near $\theta$.
\item At $\theta=0$ write $r(t)=\sum_{k\ge1}v_k t^k$, with
$v_1=v$. Put $s_k=\eps^{k-1}h(\eps)^k$.
If $s_q\to\infty$ and $s_{q+1}\to\kappa<\infty$, take
$\mathcal V$ the rational span of $v_1,\ldots,v_q$ and
$\tau=\kappa v_{q+1}$. If $s_k\to\infty$ for every $k$, use
the rational span of all $v_k$ and $\tau=0$.
For linear $r(t)=tv$ use $\mathcal V=V_v$, $\tau=0$
for every indicated $h$.
\end{enumerate}
\end{defn}

In every case $v\in\mathcal V$, either by differentiation or by
definition. The condition in part~(1) holds automatically if all
inverse curves continue analytically down to $t=0$ with value
zero. At a positive level $\mathcal V$ uses identities on an
interval. The rational span of the single derivative vector
$v$ may be smaller.

For integers $n_a\in\SSS$ with $n_a\ge1$, take the ordered pair
$(n_a^{\rm in},n_a^{\rm out})$ from Construction~\ref{select},
namely $(n_a,e(n_a))$ if $d_a>0$ and $(e(n_a),n_a)$ if $d_a<0$.
For $x\in\tau+\mathcal V$, define
\begin{equation}\label{program}
 \begin{aligned}
 G(\mathbf n,x)
   &=\min_a\{d_a(n_a^{\rm out}-x_a)-\beta_a\}
      -\max_a\{d_a(n_a^{\rm in}-x_a)-\alpha_a\},\\
 G_*&=\sup_{\mathbf n,x} G(\mathbf n,x).
 \end{aligned}
\end{equation}
Translating $x$ by a multiple of $v$ leaves $G(\mathbf n,x)$
invariant. Write $G_{\rm w}$ and $G_{\rm s}$ for the suprema in
the whole-cut and unrestricted problems, respectively. Since each
entry yields the upper bound $3|d_a|-(\beta_a-\alpha_a)$, both
suprema are finite.

\begin{main}\label{optimal}
On the scales of Definition~\ref{position}, consider locally
invariant $C^1$ graphs through zero with uniformly bounded slopes
on some fixed ball. The radius and uniform constants may depend
on the desired relative exponent.
\begin{enumerate}
\item For whole cuts, positive uniform normal domination is
possible exactly when $G_{\rm w}>0$. Its supremal relative
exponent is then $G_{\rm w}$.
\item For unrestricted projections the supremal exponent is
$G_{\rm s}>0$. Construction~\ref{select} with the real-part
groups of Corollary~\ref{localmean} realizes every smaller
positive exponent.
\end{enumerate}
For both upper bounds it suffices to assume graph germs with the
bounds at zero. When $M(x)$ is constant, the upper bounds apply
on arbitrary sequences on these scales. Given the rational
space and exact real comparisons, both suprema are computable by
finitely many linear programs with finite congruence tests.
For an algebraic pencil and algebraic level, the rational spaces
and the condition on constant combinations can themselves be
determined from finitely many derivatives.
\end{main}

We realize the lower bounds by simultaneous approximation in
Section~8.2, prove the upper bounds by testing individual waves
in Section~8.3 and give the finite evaluation in Section~8.4.

\subsection{Realizing a joint position}
We first connect the trial position $x$ in \eqref{program} to the
energy centers $x^\eps(\Lambda)$. For every reference rate
$\Lambda$ on the scale of Definition~\ref{position},
\begin{equation}\label{realposition}
 \dist(x^\eps(\Lambda),\tau+\mathcal V)=o(1).
\end{equation}
At positive levels the distance is zero. At $\theta=0$ with
finite $q$, Taylor expansion suffices since
$\eps^{q+1}\Lambda^{q+2}\to0$ and $\eps^q\Lambda^{q+1}\to\kappa$.
In the infinite case use the convergent series. For linear
curves the distance is again zero. We now prove a converse
modulo integer increments.

\begin{lem}\label{dense}
Let $U$ have columns a lattice basis for
$\mathcal V\cap\Z^p$, where $p$ is the list length.
Given $x\in\tau+\mathcal V$ and any class $z_0\bmod M$ in
the column coordinates, for all sufficiently small $\eps$ one can
choose rates $\Lambda$ on the indicated scale and
$z=z_0\bmod M$ such that
\begin{equation}\label{realize}
 x^\eps(\Lambda)=x+Uz+o(1).
\end{equation}
\end{lem}

\begin{proof}
Write $x=\tau+Uy$, and let $W$ be a rational left inverse of $U$.
At $\theta>0$, we vary $t=\eps\Lambda$ over a fixed small
interval about $\theta$ and show that $Wr(t)/\eps$ becomes
equidistributed modulo $M$ as $\eps\to0$. For every nonzero
integer row $p'$, the real-analytic function $p'Wr(t)$ is
nonconstant. Indeed, if constant it would vanish by
Definition~\ref{position}(1) after clearing denominators.
Then $p'W$ would annihilate $\mathcal V$, contrary to
$p'WU=p'\ne0$. On a compact interval inside the analytic
domain, remove arbitrarily short neighborhoods of the finitely
many stationary points. Integration by parts on the remaining
intervals shows that the average of the character with phase
$2\pi p'Wr(t)/(M\eps)$ tends to zero.
Applying the smooth-bump Fourier series argument from the proof
of \hyperlink{waiting}{bounded waiting time} shows that
$Wr(t)/\eps$ enters every fixed neighborhood of $y+z_0$ modulo
$M$.

At $\theta=0$, we set $\Lambda=th(\eps)$ on a small fixed
interval about $t=1$. For finite $q$, consider the curve in
$\mathcal V$ given by
\[
 f_\eps(t)=\sum_{k=1}^q s_k t^k v_k .
\]
For each nonzero integer row $p'$ there is a first $k\le q$
with $p'Wv_k\ne0$, again by the rational span property. Since
$s_k\to\infty$ and $s_{k+1}/s_k=\eps h\to0$, the
rescaled phase $s_k^{-1}p'Wf_\eps(t)$ converges in $C^2$ on the
interval to a nonzero multiple of $t^k$, whose derivative is
bounded away from zero near $t=1$. Integration by parts therefore
yields the same equidistribution for $Wf_\eps(t)$. Meanwhile,
$x^\eps(th)-f_\eps(t)=\kappa t^{q+1}v_{q+1}+o(1)$ uniformly on
the interval, so choosing the interval sufficiently short places
this difference within any prescribed tolerance of
$\tau=\kappa v_{q+1}$. For infinite $q$, we use the full curve
$x^\eps(th)$ in place of $f_\eps$, where analyticity supplies the
same $C^2$ convergence after the first nonzero coefficient for
each character. For linear curves only $s_1$ is needed.
In each case we shrink the intervals and target balls in
successive steps, passing to the next step below a sufficiently
small threshold of $\eps$. Returning to the original coordinates
by $U$ gives \eqref{realize} for every sufficiently small $\eps$.
\end{proof}

\hd{Lower bounds in Theorem~\ref{optimal}}
Take $G(\mathbf n,x)>\gamma>\beta>0$ and translate $x$ along
$v$ to center the open gap at zero. By \eqref{three} this
bounds the offsets $n_a-x_a$ in terms of the slopes and
corrections. Choose a power of two $M_0$ so that the residues
of the integers from each $n_a$ to $e(n_a)$, inclusive,
determine their membership in $\SSS$. This is possible by
\eqref{three}, since each integer is positive.

Apply Lemma~\ref{crt} with $\mathbf m=\mathbf n$ and the
matrix $U$ of Lemma~\ref{dense}. No row vanishes since
$v\in\mathcal V$. Take the widths in \eqref{sep} large enough
for Corollary~\ref{localmean}, allowing for the bounded offsets.
Use the resulting class in \eqref{realize} and set
$\mathbf n'=\mathbf n+Uz$. All entries of $\mathbf n'$ are
eventually positive since $x_a^\eps(\Lambda)\to\infty$.
The increments are multiples of $M_0$, preserving the successor
gaps, and \eqref{sep} gives the required separation. For bounded
offsets the mean value theorem gives, uniformly over the list,
\begin{equation}\label{taylor}
 b_a(\eps j)/\eps-\Lambda
       =d_a\big(j-x_a^\eps(\Lambda)\big)+o(1).
\end{equation}
Thus \eqref{localgap} holds with margin $\gamma$. Repeated
curves receive equal increments because their coordinate
differences annihilate $\mathcal V$. On the unrestricted list
positivity of the gap also means that the retained groups are
precisely those below a common corrected level.
Corollary~\ref{localmean} gives both lower bounds.

To see directly that $G_{\rm s}>0$, take $u=r(\theta)$ at a
positive level and $u=v_1$ at zero. In both cases
$u\in\mathcal V$ has strictly positive entries. Fix $x=\tau+Tu$
with $T$ sufficiently large. Only finitely many values
$d_a(j-x_a)-c$ for $j\in\SSS$ lie in $[0,1]$. Choose a point
of this interval missing them all. Each entry has two neighbors
of this point at positive energies, in reverse energy order if
$d_a<0$. Their cuts give $G(\mathbf n,x)>0$.

\subsection{Necessary gaps on individual waves}
Even in a band containing close pairs of waves, we can test a
necessary gap by the spatial mean. We first choose a sequence
of parameters and one wave at each represented energy in the
band so that its couplings to the other waves tend to zero.

\begin{lem}\label{goodwaves}
Let $\Lambda$ be on the indicated scale for all sufficiently
small $\eps$. For any fixed band width there is a sequence
$\eps\to0$ on which at every represented energy $j$ in
\eqref{annuli} one can choose a wave $k$ with
\begin{equation}\label{good}
 \big||k+h'|^2-j\big|\longrightarrow\infty
              \qquad(0\ne h'\in\Z^3\text{ fixed}),
\end{equation}
uniformly over these energies for each fixed $h'$.
\end{lem}
\begin{proof}
Write $j=4^a j_0$ with $4\nmid j_0$. Every energy in
\eqref{annuli} is asymptotic to one of $c_iX$, where
$X=1/\eps$ and $c_i=\rho_i$
at a positive level, or $X=h(\eps)$ and $c_i=1/d_i$ at level
zero. For any fixed $M$ and large $Y_0$, each pair $(j_0,i)$ with
$j_0\le M$ produces a geometric progression $4^a j_0/c_i$, so at
most $CM$ such numbers fall in $[Y_0/2,3Y_0]$. Excising intervals
of radius $\delta_MY_0$ about each of them leaves some point in
$[Y_0,2Y_0]$ for $\delta_M>0$ sufficiently small. For fixed
$M$ choose $Y_0$ so large that $|j/c_i-X|<\delta_M Y_0$
on the corresponding intervals of \eqref{annuli} whenever
$Y_0\le X\le2Y_0$ and $\eps$ is small. Continuity and divergence
of $X$ allow us to choose such an $\eps$ with $X$ equal to
the remaining point. Letting $M\to\infty$ gives a sequence
along which all the factors $j_0$ tend to infinity uniformly.

We now apply the equidistribution theorem for integer points on
spheres as stated in \cite[\S4, pp.~2474--2475]{RWY}.
As $j_0\to\infty$ off the residues $0,4,7\bmod8$, the equally
weighted measures on all representations by three squares,
rescaled by $j_0^{-1/2}$, converge weakly to normalized surface
measure on the unit sphere. The residue condition follows from
\eqref{three} after removal of powers of four. Take a fixed
unit vector orthogonal to no nonzero integer vector. Every open
cap about it contains a direction for all sufficiently large
such $j_0$. Using successively smaller caps and multiplying the
chosen integer vector by $2^a$ gives \eqref{good}, since
$|k+h'|^2-j=2k\cdot h'+|h'|^2$.
\end{proof}

At these waves we can test the band equation and its adjoint
using the eigenvectors of the mean in \eqref{mean}.

\begin{lem}\label{quasi}
Use the test of Definition~\ref{test} with exponent $d>0$
and shifts $\lambda$. At any bounded distance from $\Lambda$
inside its fixed band, consider waves as in \eqref{good}, or any
waves if $M$ is constant. For each real part $c$ of $\spec M_i(0)$,
let $t=b_i(\eps j)/\eps-c$ at such a wave of crossing $i$.
Then
\begin{equation}\label{forbid}
 |t-\lambda|\ge d-o(1).
\end{equation}
For whole cuts at waves where the crossing is retained one has
$t\le\lambda-d+o(1)$, and where it is omitted one has
$t\ge\lambda+d-o(1)$.
\end{lem}

\begin{proof}
We pass to the crossing frames and rescale each Fourier
coefficient by its $H^4$ weight. The direct sum norm in these
coordinates is uniformly equivalent to the band norm.
For any bounded set of nonzero Fourier differences $h'$,
the shifted wave eventually leaves the band by \eqref{good}
and \eqref{annuli}. Other crossing groups are separated by
order $\sqrt\Lambda$ in wave number. The tail is small by
\eqref{sap}, also for the adjoint. Thus the row and column
coupling $k$ to the other waves have norm $o(1)$.

Let $u_0$ be a unit eigenvector of $M_i(0)$ with eigenvalue $\mu$
and $\Re\mu=c$. Place $u_0$ at wave $k$ in this group's
coordinates. Consider the residual for $C_L+\lambda I-\zeta I$
at
\[
 \zeta=\lambda-\big(b_i(\eps j)+\mathrm i\omega_i(\eps j)\big)/\eps+\mu ,
\]
where $\omega_i=0$ on a real group. The residual in the
chosen block is $o(1)$ by convergence of the frames. In a
pair the opposite block can have a bounded nonvanishing
residual $f$. Add $-f/(2\mathrm i\omega_i(\eps j)/\eps)$
in that block. The principal scalar difference cancels $f$,
and all bounded terms acting on the correction are
$O(\Lambda^{-1})$. This gives a vector of norm $1+o(1)$ with
total residual $o(1)$. For the adjoint in the direct sum
coordinates, use the same argument at $\bar\zeta$ with an
eigenvector of $M_i(0)^*$.

If $\Re\zeta>-d+\delta$ for some fixed $\delta>0$, integrating
\eqref{exp} against $e^{-t\zeta}$ bounds the inverse of
$(C_L+\lambda I-\zeta I)|_{\ran R_-}$ in norm by $C_0/\delta$
(up to the fixed norm equivalence), so the $R_-$ component of the
approximate eigenvector tends to zero. Analogously, if
$\Re\zeta<d-\delta$, the $R_+$ component tends to zero, and the
same holds on $R_+^*$ for the adjoint. The two components of
a unit vector cannot both tend to zero. Since
$\Re\zeta=\lambda-t$, this proves \eqref{forbid}.

For whole cuts the other groups at $k$ follow their principal
decisions, by the distinct crossing radii or, at zero, by
separation of centers and $n_i/x_i^\eps(\Lambda)\to1$.
Complexification preserves the inverse bounds.

Consider first an omitted whole crossing. If
$\Re\zeta>-d+\delta$, normalizing the approximate eigenvector in
the direct-sum norm gives a unit band vector $w$ supported at $k$
with $\nm{w-R_+w}=o(1)$. At wave $k$, the space $\ran P$ equals
the slow image of the strictly lower groups, so there exists a
bounded vector $u\in X_\ell$ supported at $k$ such that
$\pi u=-\pi w$. Then $u+R_+w\in E$ has projected norm $o(1)$
while the band component tends to unit length in the direct
sum norm. By uniform norm equivalence this contradicts
\eqref{lift}.

At a retained whole crossing, let $w$ be the leading unit vector
at $k$ in the adjoint construction, expressed in the same
coordinates and regarded as a band state via the right frame.
Then $Vw\in\ran P$. Here $J$ is the inverse in \eqref{lift}.
At $k$, both $JVw$ and $w$ have slow image in the prescribed
space, so their slow components agree. By \eqref{angle}
extended to the sum of the lower groups and the crossing,
$JVw$ therefore has the band coordinates of $w$ and zero
lower coordinates at $k$. Its band part is bounded and belongs
to $\ran R_+$. The pairing of this part with the approximate
adjoint eigenvector tends to one, since the conjugate correction
is $O(\Lambda^{-1})$. If $\Re\zeta<d-\delta$, the $R_+^*$
estimate would give zero in the limit, a contradiction.
\end{proof}

\begin{proof}[Upper bounds in Theorem~\ref{optimal}]
Assume \eqref{dom} holds at zero with $\beta>0$, and fix
$0<d<\beta/2$. We apply Theorem~\ref{A}(1) with
$\Lambda=\lambda_{\rank P}$. For whole cuts the switching
energies must be at bounded distance from $x_i^\eps(\Lambda)$.
Indeed, fix one sufficiently wide band for the test. At a
wave outside the band, $E$ contains exactly the lower principal
space there. Since $P$ acts wave by wave, \eqref{lift} requires
the dimension of this space to equal the prescribed slow rank
at that wave. An unbounded discrepancy of switches would
give, by \eqref{three}, an intervening wave outside the band
arbitrarily far in rate from $\Lambda$. Both references are on
the same scale and each switch is relatively close to its energy
center. Thus only one group changes its decision there, so
the two ranks would differ.

Choosing a fixed band wide enough to contain all switching
endpoints and their successors, we apply Lemma~\ref{goodwaves}
to its energies. Lemma~\ref{quasi} yields \eqref{localgap} with
right-hand side $2d-o(1)$, because all last retained corrected
rates are at most $\lambda-d+o(1)$ and all first omitted ones are
at least $\lambda+d-o(1)$.

On the unrestricted list we bracket $\lambda$ for each entry
by adjacent corrected rates $b_a(\eps j)/\eps-c$ near the
crossing. By the bound on $|\lambda-\Lambda|$ independent of
$L$, the nonzero slopes and \eqref{three}, the bracketing
energies are within bounded distance of the true centers. Thus
we can fix the width before selecting these energies.
Lemmas~\ref{goodwaves} and~\ref{quasi} again give a gap of at
least $2d-o(1)$ on a subsequence.

In either problem, applying \eqref{taylor} and
\eqref{realposition} gives $G_*\ge2d$, and letting $d\uparrow\beta/2$
yields the desired upper bound. When $M$ is constant, the same
argument works on arbitrary sequences without invoking
Lemma~\ref{goodwaves}.
\end{proof}

\subsection{Finite evaluation}
Although \eqref{program} involves arbitrarily large integers,
we can reduce the optimization to finitely many cases. We
extend the calculation of \cite[Proposition 3.4]{LuClusters}
to translated rational spaces and slopes of either sign.

\hd{\hypertarget{finiteprogram}{Optimization for a given rational space}}
Fix any trial value $g_0$ of $G$ (for instance, at $n_a=1$ for
all $a$ and $x=\tau$). For $G(\mathbf n,x)\ge g_0$, translate
$x$ along $v$ so that the midpoint of the two extrema in
\eqref{program} is zero. Then
\[
 d_a(n_a^{\rm in}-x_a)-\alpha_a\le-g_0/2,\qquad
 d_a(n_a^{\rm out}-x_a)-\beta_a\ge g_0/2 .
\]
Because the two energies differ by at most $3$, each offset
satisfies $|n_a-x_a|\le C$. Choose an integer matrix $H_0$ of full
row rank with $\ker H_0=\mathcal V$. Since $H_0x=H_0\tau$, the
bound on $|n_a-x_a|$ leaves only finitely many possibilities for
the integer vector $H_0\mathbf n$. Integer row and column
reduction discards insoluble systems and parametrizes the
solutions of each remaining system as $\mathbf n=\mathbf n^0+Uz$
with $z$ integral. We also branch over the finitely many gap
vectors $\delta_a=e(n_a)-n_a\in\{1,2,3\}$.

To decide which systems and gap vectors occur with positive
energies, observe that each affine form $f(z)=a+uz$ representing
a tested endpoint or intervening integer has a prescribed
membership status under \eqref{three}. We process the binary
columns of $z$ starting from the least significant bit. A carry
initialized at $q=a$ outputs the parity of $q+u\eta$ on input
column $\eta$ and updates to $\lfloor(q+u\eta)/2\rfloor$. By
induction, the first $k$ emitted bits give $f(z)\bmod 2^k$
even with negative coefficients, and the carry stays bounded
in absolute value by $|a|+\sum|u_j|+2$. Each form records
the parity of the initial zero count, then the first three
bits starting with the first one. A positive integer is absent
from $\SSS$ exactly when the count is even and these bits are
all ones. Reachability in this finite set of states decides
whether some finite word settles all the tests as prescribed.
Every positive pattern produces such a word. Conversely, an
accepting word of length $k$
specifies a residue class $z\equiv z_0\bmod2^k$ realizing the
required statuses once all forms are positive. Because
$\mathcal V$ contains a strictly positive vector ($r(\theta)$ at
a positive level or $v_1$ at level zero), rational approximation
in the integer basis and scaling yield a vector $Uz'$ with all
coordinates strictly positive. Adding a sufficiently large
positive multiple of $2^kUz'$ to $\mathbf n$ ensures that all
energies are positive while preserving the residue class.

Finally, for fixed gap vectors, $G(\mathbf n,x)$ depends only on
$\mathbf n-x$, which ranges over the entire affine space
$\mathbf n^0-\tau+\mathcal V$ as $x$ varies over
$\tau+\mathcal V$. For each accepted system and gap vector, we
solve a single linear program maximizing a scalar variable
bounded above by each omitted expression minus each retained
expression in \eqref{program}. The largest optimum over the
finite list equals $G_*$. This establishes the finite
optimization assertion of Theorem~\ref{optimal} for a given
rational space. In particular, when $\mathcal V$ is the entire
coordinate space on a list without repetitions, choosing gaps of
$3$ and aligning midpoints gives
$G_*=\min_a(3|d_a|-\beta_a+\alpha_a)$.

\hd{\hypertarget{finitejets}{Determination by finitely many derivatives}}
To determine the rational spaces and test for constant
combinations, we bound the order of vanishing of any linear
combination of the inverse curves and a constant. Let $p$ be the
list length and set $N=(l+m)^2$. As in the proof of
Proposition~\ref{countprop}, every inverse curve $r_a(t)$ is a
root of
\[
 D_0(X,t)=\det(B(X)\otimes I+I\otimes B(X)-2tI).
\]
This polynomial in $X$ has degree $N$ and a nonzero constant
leading coefficient. Since the coefficient matrix of $X$ in the
pencil is invertible, all complex roots satisfy $X=O(1+|t|)$. For
fixed constants $c_a$ and $b$, the product
\[
 \prod_{\zeta_1,\ldots,\zeta_p}
 \left(Y+b-\sum_a c_a\zeta_a\right),
\]
taken over the $N^p$ ordered tuples formed by choosing one of
the $N$ roots with multiplicity in each slot, has polynomial
coefficients in $t$ by symmetry. Their degrees are at most
$N^p$ by the growth bound. The analytic germ
$f(t)=\sum_a c_a r_a(t)-b$ is a root of this polynomial. If
$f$ is not identically zero, dividing out the highest power of
$Y$ leaves a polynomial that still vanishes at $Y=f(t)$ by
continuity and whose nonzero constant term is locally divisible
by $f$. Hence the order of vanishing of $f$ is at most $N^p$.
To detect constant combinations it suffices to check derivatives of
orders $1,\ldots,N^p$, and checking the value as well detects
identically zero combinations.

When the pencil and level are algebraic, the crossing radii and the
eigenvalues at those radii are algebraic. Expanding the resolvent
in the contour integral yields Taylor coefficients of the
spectral projections as finite sums of residues of rational
functions at these algebraic eigenvalues. On each crossing group,
dividing the trace of the pencil times its joint projection by
the real multiplicity gives the real part of the branch.
At level zero, first use \eqref{slow} and do this computation
on $S(\rho)$, then multiply by $\rho$. Series inversion at
nonzero slope now gives algebraic Taylor coefficients of the
inverse curves. Expanding these in a basis of the number field
they generate reduces rational relations to elimination over
$\Q$. For a finite Taylor list at zero, terms beyond order
$N^p$ cannot shrink the space of relations further. The
kinetic means and any limiting shift in \eqref{program}
remain separate inputs.

\subsection{A transition at the square-root scale}\label{sec:curveexample}
Curvature already alters the optimal exponent in the subcritical
regime $\eps\Lambda\to0$. Take $z=(u,y,\xi)$ with $u$ fast, and
set
\begin{equation}\label{curved}
 A=1,\qquad H=0,\qquad
 D=\begin{pmatrix}1&1/2&0\\1/2&1&0\\0&0&2\end{pmatrix},
 \qquad F=(y\xi,\xi^2,y^2)^{\mathsf T}.
\end{equation}
The pencil is symmetric, \eqref{stable} holds, and $M=0$. The
first scaled slow eigenvalue and the two inverse curves satisfy
\[
 b_1(\rho)=\rho+\tfrac12(1-\sqrt{1+\rho^2}),\qquad
 r_1(t)=t+t^2/4+O(t^3),\qquad r_2(t)=t/2 .
\]
On scales where $\eps h^2\to\kappa\in[0,4]$,
Definition~\ref{position} gives $x=(s+\kappa/4,s/2)$ with $s$
free, so we align gaps between the two lists $j-\kappa/4$ and
$2j$. The two optima coincide and equal
\begin{equation}\label{curvevalue}
 G_{\rm s}=G_{\rm w}=2+\kappa/4\qquad(0\le\kappa\le4).
\end{equation}
Indeed, at $\kappa=0$ every positive even integer appears in the
union. If a positive even integer is missing from $\SSS$, then
its half has odd $2$-adic valuation and hence belongs to $\SSS$
by \eqref{three}. Thus the common gap is at most $2$, and
shifting the first list by $-\kappa/4$ increases any common gap
by at most $\kappa/4$. Equality is attained by taking $[110,113]$
on the unshifted first list and $[108,112]$ on the second (since
$e(54)=56$), as illustrated in Figure~\ref{fig:curves}. When
$\eps h^2\to\infty$ in the regimes of Definition~\ref{position},
the first two Taylor vectors span $\R^2$ and the common optimum
equals $3$.

\input{positions}

%% file: positions.tex
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[study]
\foreach \shiftX/\kap/\low/\high/\len in {0/0/20/50/2,77/4/10/40/3}{
 \begin{scope}[shift={(\shiftX,0)}]
  \node[head] at (25,38.5) {$\kappa=\kap$};
  \fill[sea!10] (\low,5) rectangle (40,31.7);
  \foreach \x/\lab in {0/108,10/109,20/110,30/111,40/112,50/113}{
    \draw[guide] (\x,0)--(\x,31);
    \node[below] at (\x,-.4) {$\lab$};}
  \draw[axis] (-2,0)--(56,0);
  \draw[sea,stroke] (\low,28.5)--(\high,28.5);
  \draw[fire,stroke,dashed] (0,18)--(40,18);
  \foreach \x in {\low,\high}
   \draw[sea,fill=white,line width=.8pt] (\x,28.5) circle (1.12);
  \foreach \x in {0,40}
   \draw[fire,fill=white,line width=.8pt] (\x-1,17) rectangle (\x+1,19);
  \draw[ink,line width=.8pt,<->] (\low,8)--(40,8)
    node[midway,fill=sea!10] {$\len$};
  \node[sea,anchor=east] at (-1.4,28.5) {$y$};
  \node[fire,anchor=east] at (-1.4,18) {$\xi$};
 \end{scope}
}
\end{tikzpicture}
\caption{The common gap in \eqref{curvevalue} has length $2$ at
$\kappa=0$ and $3$ at $\kappa=4$. Circles mark $j-\kappa/4$
for $y$, squares $2j$ for $\xi$.}
\label{fig:curves}
\end{figure}

%% file: limits.tex
\section{The singular limit and the size of the fast defect}\label{sec:limits}
At a positive regular level, the dimension formula counts
waves with $\eps|k|^2$ of order one. On these waves the
reduced diffusion can give a poor approximation on the fast
time scale, even for initial data on the critical branch.
We isolate the linear initial layer and bound the nonlinear
remainder together with its first variation. For the invariant
graphs we then reconstruct the fast field from the actual slow
field and estimate the error of critical approximation.

\subsection{The initial layer for general data}
Let $U_\eps(t)$ denote the Fourier multiplier operator from
\eqref{linear}, let $E_0(t)=e^{tS\Delta}$, and denote the
semiflows of \eqref{pde} and \eqref{limit} by $\Phi_\eps(t)$ and
$\Phi_0(t)$, respectively. We consider $C^1$ data maps on
an open subset of a normed parameter space. Write $|f|_{1,s}$
for the supremum, over the inputs under consideration, of
the sum of the $H^s$ norm of $f$ and the operator norm of
$\D f$ into $H^s$. Even on a nonopen set of inputs we take
the full ambient derivatives. For field inputs we use $H^4$,
also on projected subspaces.

\begin{lem}\label{semigroup}
For some $C,c>0$, all $j\ge0$, $t\ge0$ and small positive
$\eps$,
\begin{align}
 \nm{U_\eps(t,j)}+\nm{e^{-tjS}}&\le C e^{-cjt},\label{decay}\\
 U_\eps(t,j)-K e^{-tjS}V&=D_s(t,j)+D_f(t,j),\label{decomp}\\
 \nm{D_s(t,j)}&\le C\min(1,\eps j)e^{-cjt},&
 \nm{D_f(t,j)}&\le C e^{-c(t/\eps+jt)}.\label{Dsf}
\end{align}
One can also require $\nm{V D_f(t,j)}\le
C\min(1,\eps j)e^{-c(t/\eps+jt)}$.
\end{lem}
\begin{proof}
For $\rho=\eps j$ small, we use the slow-cluster decomposition
\eqref{slow}, whose slow part is
\[
 L_s(\rho)e^{-tj S(\rho)}V P_s(\rho).
\]
The outer factors differ from $K$ and $V$, respectively, by
$O(\rho)$. By \eqref{stable} and continuity, the spectra of
$S(\rho)$ and of the complementary fast block of $B(\rho)$
stay in a common half-plane $\Re b\ge c_0>0$. Triangularization
gives uniform exponential bounds with any fixed loss in $c_0$.
For the difference of the two slow exponentials Duhamel's
formula gives $C\rho jt e^{-2cjt}\le C'\rho e^{-cjt}$.
We take $D_f=U_\eps(t,j)(I-P_s(\rho))$. Since $\rho$ is
small, $t/\eps+jt=(1+\rho)t/\eps$, and the last bound follows
from $V(I-P_s(\rho))=O(\rho)$. On compact intervals of radii
away from zero, \eqref{stable} and triangularization give
\eqref{decay}. For large radii we use the symmetric part of
$B(\rho)$. In both of these regimes we assign the entire
difference $U_\eps(t,j)-Ke^{-tjS}V$ to $D_s(t,j)$.
\end{proof}

\begin{prop}\label{flow}
Let $z_0,v_0$ be $C^1$ maps of common initial parameters with
$|z_0|_{1,4}+|v_0|_{1,4}\le M_0$. Suppose
$\nm{\Phi_0(t)v_0}\le M_0$ on $[0,T]$, $T<\infty$.
Put $\delta=\eps+|Vz_0-v_0|_{1,2}$. For sufficiently small
$\delta$ the full solutions exist through $T$. With
\begin{equation}\label{layer}
 L(t)=U_\eps(t)z_0-K E_0(t)v_0
\end{equation}
the following estimates hold uniformly on $[0,T]$.
\begin{align}
 |\Phi_\eps(t)z_0-K\Phi_0(t)v_0-L(t)|_{1,4}&\le C_T\delta,\label{remainder}\\
 |V\Phi_\eps(t)z_0-\Phi_0(t)v_0|_{1,2}&\le C_T\delta,\label{slowbound}\\
 |\Phi_\eps(t)z_0-K\Phi_0(t)v_0|_{1,2}
 &\le C_T(\delta+e^{-ct/\eps}).\label{freebound}
\end{align}
In particular, if $v_0=Vz_0$ and $\D v_0=V\D z_0$ on the
specified inputs, with derivatives in the ambient parameter
space, then
\begin{equation}\label{stronggeneral}
 |\Phi_\eps(t)z_0-K\Phi_0(t)v_0|_{1,4}
       \le C_T\frac{\eps}{\eps+t}
\end{equation}
without any condition on $Yz_0$ or spectral selection.
\end{prop}

\begin{proof}
Write $z(t)=\Phi_\eps(t)z_0$ and $z^0(t)=K\Phi_0(t)v_0$.
On an initial interval with a provisional uniform $H^4$ bound on $z$,
the integral equations, \eqref{decay}, and Gronwall's inequality
yield uniform $H^4$ bounds on the first variations of both $z$
and $z^0$. Moreover, applying the one-derivative heat smoothing
estimate to $\Phi_0(t)v_0$ and its variational equation (with
bounded $H^4$ sources) together with the product and substitution
bounds of Section~\ref{sec:test} gives
\begin{equation}\label{smooth5}
 |F(x,z^0(t))|_{1,4}\le C_T,\qquad
 |F(x,z^0(t))|_{1,5}\le C_T(1+t^{-1/2})\quad(t>0).
\end{equation}

Set $R(t)=z(t)-z^0(t)-L(t)$ and
$A(t)=\int_0^1\D_zF(x,z^0(t)+s(z(t)-z^0(t)))\di s$. Subtracting
the Duhamel formulas gives
\begin{equation}\label{duhamel}
 \begin{split}
 R(t)={}&\int_0^t (U_\eps(t-s)-K E_0(t-s)V)F(x,z^0(s))\di s\\
       &+\int_0^t U_\eps(t-s) A(s)(L(s)+R(s))\di s .
 \end{split}
\end{equation}
In $|\cdot|_{1,4}$ the first integral is $O_T(\eps)$.
Indeed, $D_f$ in \eqref{Dsf} has $H^4$ operator norm with
integral $O(\eps)$, while $\nm{D_s(t-s)}_{H^5\to H^4}\le
C\eps(t-s)^{-1/2}$. We apply \eqref{smooth5} and use
$\int_0^t(t-s)^{-1/2}s^{-1/2}\di s=\pi$.

For the second integral we use $L=L_f+L_s'$ with
the following splitting from \eqref{decomp}.
\[
 L_f=D_f z_0,\qquad L_s'=D_s z_0+K E_0(Vz_0-v_0).
\]
By \eqref{Dsf} and heat smoothing,
\[
 |L_f(s)|_{1,4}\le C e^{-cs/\eps},\qquad
 |L_s'(s)|_{1,3}\le C_T\delta(1+s^{-1/2}),
\]
using $D_s:H^4\to H^3$ and $E_0:H^2\to H^3$ for $s>0$.
Since
$|A|_{1,4}\le C_T$ under the provisional bound, the multiplication
bounds and \eqref{decay} allow us to integrate $L_f$ directly and
$L_s'$ against the $H^3\to H^4$ smoothing kernel
$C_T(1+(t-s)^{-1/2})$. Together with their first variations, these
terms are bounded by $C_T\delta$, and Gronwall's inequality
applied to \eqref{duhamel} yields \eqref{remainder}.

Choose the provisional bound to exceed a uniform bound on
$\nm{z^0(t)}+\nm{L(t)}$ by $2$. By \eqref{remainder}, for
small $\delta$ we then stay strictly below it. Continuation
gives existence on $[0,T]$. By \eqref{Dsf} we have
$|L_s'|_{1,2}\le C\delta$ and $|VL_f|_{1,2}\le C\eps$,
which give \eqref{slowbound} and \eqref{freebound}.
When both the slow data and their differentials match,
$\delta=\eps$ and the $K E_0$ term in $L_s'$ vanishes
together with its differential. Now
\[
 \sup_{j\ge0}\min(1,\eps j)e^{-cjt}+e^{-ct/\eps}
       \le \frac{C\eps}{\eps+t} .
\]
By \eqref{Dsf} this bounds the layer up to a constant. On
$[0,T]$ we can absorb the $O_T(\eps)$ remainder as well,
giving \eqref{stronggeneral}.
\end{proof}

Notice that even when $z_0=Kv_0$, the initial layer \eqref{layer}
need not vanish on the fast time scale. On a single wave with
$\rho=\eps j>0$ fixed and $t=\eps\tau$, its Fourier multiplier
is $e^{-\tau B(\rho)}K-Ke^{-\tau\rho S}$, whose derivative at
$\tau=0$ equals $-\rho(DK-KS)$ and is nonzero whenever $YDK\ne0$.
Along $j\to\infty$ with $\eps=\rho/j$, suitable unit $H^4$
inputs on those waves therefore give a layer bounded away
from zero in $H^4$ at fixed small positive $\tau$.

\subsection{A reconstruction from the actual slow field}
For the graphs constructed in Theorems~\ref{A}(2) and~\ref{ball}
and Corollary~\ref{localmean}, we can approximate the fast
variable in the full graph norm even near the highest retained
waves, taking as input the actual slow field $V\Gamma(p)$
(including omitted slow coefficients). Frequency-dependent
responses of this kind appear for scalar diffusion in
\cite[\S9]{LuScalar} and for separate diffusion blocks in
\cite[Proposition 13.2]{LuClusters}, where the approximation
achieves an arbitrarily prescribed tolerance. For constant affine
relaxation, we obtain an $O(\eps)$ error using a single matrix
for all spectral groups at a given wave.

At $\theta>0$ we need \eqref{angle}. For the graphs of
Theorem~\ref{A}(2) it follows from Theorem~\ref{necessaryfast}.
For the \hyperlink{oneband}{one-band sufficient condition} with
a general reference $\Lambda$, Proposition~\ref{countprop} and
strict increase of $\NN$ give the same limit
$\eps\lambda_n\to\theta$, so the same argument applies.
At zero \eqref{angle} is automatic. By the persistence following
Definition~\ref{visible} and by \eqref{slow}, for sufficiently
small fixed $\delta_0>0$ the level $q=\theta+2\delta_0$ is
regular and satisfies \eqref{angle}. Let $P_q^v(\rho)$ be
the orthogonal projection onto $VE_q(\rho)$ in the Euclidean
slow space. Define a matrix $L_q(\rho)$ and a Fourier
multiplier $\mathcal L_{\eps,q}$ by
\begin{equation}\label{liftingprofile}
 \begin{split}
 L_q(\rho)&=(V|_{E_q(\rho)})^{-1}P_q^v(\rho)
                      +K(I-P_q^v(\rho)),\\
 \widehat{\mathcal L_{\eps,q}v}(k)&=L_q(\eps|k|^2)\widehat v(k),
 \end{split}
\end{equation}
with the first term understood to be zero when $E_q(\rho)$ is
trivial. Then $VL_q=I$, $L_qVw=w$ for all $w\in E_q(\rho)$, and
\begin{equation}\label{liftfrequency}
 \nm{L_q(\rho)-K}\le C\min(1,\rho).
\end{equation}
Indeed, for small $\rho$ the subspace $E_q(\rho)$ consists
precisely of the slow cluster, so $L_q=L_s$ by \eqref{slow}.
For larger $\rho$ we apply \eqref{angle}. The matrix $L_q$ need not be
continuous away from zero.

\begin{prop}\label{profile}
On $P B_R$ the constructed graphs satisfy
\begin{equation}\label{response}
 |\Gamma-\mathcal L_{\eps,q}V\Gamma|_{1,4}
       +|Y\Gamma|_{1,2}\le C\eps.
\end{equation}
For a sufficiently large fixed $C_1$ the part of $\Gamma$
on $j>C_1\Lambda$ has $|\cdot|_{1,4}$ norm at most $C/\Lambda$.
These estimates do not require \eqref{core}.
\end{prop}
\begin{proof}
Let $I^q$ denote the principal spectral projection onto scaled
real parts strictly greater than $q$. It is uniformly bounded and
satisfies
\[
 \nm{U_\eps(t) I^q}\le C e^{-(\theta+\delta_0)t/\eps},
 \qquad I^q B_*=0 .
\]
The first bound follows from the crossing frames at $q$ together
with the compact and large-radius estimates of
Lemma~\ref{res:exterior}. For the second, the range of $B_*$
lies in the band of scaled half-width $\eps L$ about
$\eps\Lambda$, eventually strictly below $q$.

Along the complete backward histories of \eqref{aux} ending at
$\Gamma(p)$ at $t=0$, variations induced by unit terminal
increments satisfy $\nm{Z(-t)}\le Ce^{(\Lambda+C)t}$ for all
$t\ge0$ by \eqref{back}. Integrating along a line segment of
terminal inputs from zero shows that the history values
themselves obey the same growth bound with an extra factor $R$.
We may therefore integrate both the equation and its variational
equation on $\ran I^q$ from $-\infty$ to $0$. Since
$\mathcal H(0)=0$ and $\D\mathcal H$ is bounded in \eqref{aux},
their combined norm at $t=0$ on this range is bounded by
\[
 C\int_0^\infty e^{-[(\theta+\delta_0)/\eps-\Lambda-C]t}\di t
 \le C'\eps .
\]
Since $I-\mathcal L_{\eps,q}V$ vanishes on $\ker I^q$, this
proves the first estimate in \eqref{response}. The second follows
from \eqref{liftfrequency}, $YK=0$, and the uniform $H^4$ graph
bounds. For the high-frequency tail, we replace $I^q$ by the
projection onto waves with $j>C_1\Lambda$, choosing $C_1$ large
enough that these waves lie outside the band and $cC_1>2$ in
\eqref{decay}. The same integral with $cC_1\Lambda$ in place
of $(\theta+\delta_0)/\eps$ gives $O(1/\Lambda)$.
\end{proof}

\subsection{Critical approximation and a matching lower bound}
Replacing $L_q$ by $K$ and replacing the actual slow input by its
projection $Pv$ incur distinct errors. For $0\le\sigma\le2$, set
\begin{equation}\label{projectiontail}
 a_P(\sigma)=\nm{I-P}_{H^4\to H^{4-\sigma}}
    =\sup_{0\ne v\in\ker P}\frac{\no v{4-\sigma}}{\nm v},
 \qquad \delta_P=\eps+a_P(2).
\end{equation}
The equality holds by orthogonality in $H^4$, and $a_P(\sigma)$
is determined by $\ker P$ on the finite Fourier support of $P$
together with the smallest energy outside that support. For the
projections arising in our constructions,
\begin{equation}\label{tailrate}
 a_P(\sigma)\ge c\Lambda^{-\sigma/2},\qquad
 a_P(\sigma)\asymp\Lambda^{-\sigma/2}
       \quad\text{under \eqref{core}} .
\end{equation}
Indeed, $\rank P=O(\Lambda^{3/2})$ by Proposition~\ref{countprop},
so for a sufficiently large constant $C$ the slow space on
$j\le C\Lambda$ has larger dimension and therefore intersects
$\ker P$ nontrivially. Under \eqref{core}, every element of
$\ker P$ is supported on $j>c\Lambda$.

Let $\Phi_P(t)$ denote the semiflow of \eqref{base} on the
physical chart. We give sufficient conditions for the comparison
of flows to hold up to a fixed time. For the lower bounds in
part~(3) we use \eqref{core} and $YDK\ne0$, independently of
any spectral selection.

\begin{main}\label{limits}
In parts (1) and (2) take a graph constructed by
Theorem~\ref{A}(2), Theorem~\ref{ball} or
Corollary~\ref{localmean}, on a ball slightly larger than
$P B_R$. Part (3) is independent of these constructions.
\begin{enumerate}
\item On $P B_R$, for $0\le\sigma\le2$,
\begin{equation}\label{defect}
 |Y\Gamma|_{1,4-\sigma}
 \le C\min(1,\eps\Lambda)\Lambda^{-\sigma/2}.
\end{equation}
On $B_R$ one has the two-sided estimate
\begin{equation}\label{grapherror}
 a_P(\sigma)\le|\Gamma P-K|_{1,4-\sigma}\le C a_P(\sigma).
\end{equation}
For the graphs of Theorem~\ref{ball} one also has on $P B_R$
\begin{equation}\label{matched}
 |p\mapsto\Gamma(p)-Kp|_{1,4-\sigma}
 \le C\big(\min(1,\eps\Lambda)+\eta\big)\Lambda^{-\sigma/2}.
\end{equation}
For graphs obtained in Theorem~\ref{ball}, the constants in
parts (1) and (2) of Theorem~\ref{limits} can be fixed
independently of $\gamma,\beta,\eta$ for $0<\eta\le1$,
after adjusting the parameter thresholds. For
Corollary~\ref{localmean} we keep the strict loss fixed.
\item Fix $T<\infty$. For $v_0\in B_R$ suppose the reduced
solutions stay bounded in $H^4$ by a common constant on $[0,T]$.
With $z_0=\Gamma(Pv_0)$ use \eqref{layer}. If, for some $r<R$,
\begin{equation}\label{interior}
 \sup_{0\le t\le T}\nm{P\Phi_0(t)v_0+PV L(t)}\le r ,
\end{equation}
the graph solutions exist through $T$ in the chart for
sufficiently small $\delta_P$. With $Z(t)=\Gamma\Phi_P(t)P v_0-K\Phi_0(t)v_0$,
\begin{align}
 |Z(t)-L(t)|_{1,4}&\le C_T\delta_P,\label{comp}\\
 |Z(t)|_{1,4-\sigma}&\le C_T\delta_P^{\sigma/2},
                       \quad 0\le\sigma\le2,\label{weakflow}\\
 |Z(t)|_{1,4}&\le C_T\left(\delta_P+
              \frac{a_P(2)}{a_P(2)+t}+\frac{\eps}{\eps+t}\right).
              \label{strongflow}
\end{align}
Under \eqref{core} we have $\delta_P\asymp\eps+\Lambda^{-1}$
and the first fraction in \eqref{strongflow} can be replaced
by $e^{-c\Lambda t}$.
\item Suppose only that $YDK\ne0$ and \eqref{core} holds in
the setting of \eqref{pde}--\eqref{stable}. For all sufficiently
large $\Lambda$ and all $\eps>0$, every continuous locally
invariant graph on $P B_R$ satisfies, for $0\le\sigma\le2$,
\begin{equation}\label{sharpinput}
 \sup_{p\in P B_R}\no{\Gamma(p)-Kp}{4-\sigma}
 \ge c\min(1,\eps\Lambda)\Lambda^{-\sigma/2}.
\end{equation}
If also $\sup\nm{\Gamma}\le M_1$, then
\begin{equation}\label{sharp}
 \sup_{p\in P B_R}\no{Y\Gamma(p)}{4-\sigma}
 \ge c_{M_1}\min(1,\eps\Lambda)\Lambda^{-\sigma/2}.
\end{equation}
For $C^1$ graphs through zero the corresponding lower bounds
divided by $R$ hold for the suprema of the derivative norms.
\end{enumerate}
\end{main}
\begin{proof}
\pt{1}
By Proposition~\ref{profile}, the fast defect satisfies
$|Y\Gamma|_{1,2}\le C\eps$. To estimate the $H^4$ norm,
consider a past interval of physical length $t_0=c_3/\Lambda$.
We first show that it lies in the larger chart. For $c_3\le1$
the auxiliary histories $z(s;p)$ ending at $\Gamma(p)$ and
their terminal variations are uniformly bounded there by
\eqref{back} and integration from zero. Since $V\mathcal R=0$,
the slow velocity restricted to $j\le C_1\Lambda$ is bounded
by $C(1+\Lambda)$ in \eqref{aux}. On higher waves the value
is $O(1/\Lambda)$ throughout this interval by the tail argument
of Proposition~\ref{profile}, applied at each end time using
boundedness of the auxiliary source. Thus the coordinate
displacement is at most $C(c_3+\Lambda^{-1})$, even when $P$
mixes frequencies. For small fixed $c_3>0$ the entire segment
therefore solves \eqref{pde} in the larger chart.

Apply Proposition~\ref{flow} to the data maps
$p\mapsto z(-t_0;p)$ and $p\mapsto Vz(-t_0;p)$.
The values and differentials match in the slow row, and the
reduced solutions stay uniformly bounded on this short
interval by local existence on bounded sets. Since $YK=0$,
\eqref{stronggeneral} gives
\[
 |Y\Gamma|_{1,4}\le C\eps/(\eps+t_0)
              \le C'\min(1,\eps\Lambda).
\]
Interpolating with the $H^2$ bound yields \eqref{defect} when
$\eps\Lambda\le1$. When $\eps\Lambda>1$, use also
$\eps\le C/\Lambda$ in the $H^2$ bound.

For the uniformity in Theorem~\ref{ball}, integrate on
$\ran I^q$ as in Proposition~\ref{profile}, using
\eqref{lowprep}, $\mathcal H(0)=0$ and the uniform constants in
\eqref{back}. This gives $|I^q\Gamma|_{1,2}\le C\eps$
independently of the margins, which suffices by
\eqref{liftfrequency}. Moreover, \eqref{core} gives
$\nm{PVD\Delta}_{H^4\to H^4}\le C\Lambda$ in the physical
graph equation \eqref{base}. The uniform slope bound for
$\eta\le1$ and the larger radius allow a common $c_3$ by
continuation in this equation. The estimates of
Proposition~\ref{flow} then use only the physical bounds.

The slow difference $V\Gamma(Pv)-v$ and its derivative lie
in $\ker P$ and are bounded in $H^4$. Hence their
$H^{4-\sigma}$ norms are bounded by $Ca_P(\sigma)$. Since
\[
 \Gamma(Pv)-Kv=K(V\Gamma(Pv)-v)+(Y\Gamma(Pv),0),
\]
\eqref{tailrate} and \eqref{defect} give the upper bound
in \eqref{grapherror}. On increments in $\ker P$ the
derivative of $\Gamma P-K$ equals $-K$, and
$\no{Kv}{4-\sigma}\ge\no v{4-\sigma}$. This gives the lower
bound by \eqref{projectiontail}. For \eqref{matched} use
$VJp=p$ and \eqref{stage} to obtain
$|p\mapsto V\Gamma(p)-p|_{1,4}\le(1+R)\eta$. This difference
lies in $\ker P$, so we can apply \eqref{tailrate} under
\eqref{core} and add the error in \eqref{defect}. The same
argument applies to Corollary~\ref{localmean} with its own
constants for a fixed strict loss.

\pt{2}
For the input maps $v_0\mapsto\Gamma(Pv_0)$ and
$v_0\mapsto v_0$, \eqref{grapherror} at $\sigma=2$ gives
$\delta\le C\delta_P$. Thus for small $\delta_P$ the full
solution exists through $T$ by Proposition~\ref{flow}. Its
coordinates differ from those in \eqref{interior} by
$O_T(\delta_P)$ by \eqref{remainder}. The fixed margin $R-r$
ensures that local invariance applies throughout $[0,T]$,
also in an open neighborhood of each input for fixed parameters.
This identifies the derivatives and proves \eqref{comp}.

To estimate $D_f(t)z_0$ write $z_0=(z_0-Kv_0)+Kv_0$. By
\eqref{grapherror} the first summand is $O(\delta_P)$ in
$|\cdot|_{1,2}$. On the support of $D_f$ the factor
$(I-P_s(\rho))K=O(\rho)$ gives an $O(\eps)$ contribution
from the second in that norm. Together with \eqref{Dsf}
and \eqref{comp} this gives $|Z(t)|_{1,2}\le C_T\delta_P$.

In $H^4$ the terms $D_s(t)z_0$ and $D_f(t)z_0$ are bounded
as in \eqref{stronggeneral}. For the mismatch $Vz_0-v_0\in
\ker P$, the uniform bound and heat smoothing give
\[
 |E_0(t)(Vz_0-v_0)|_{1,4}\le C_T\min(1,a_P(2)/t)
             \le 2C_T\frac{a_P(2)}{a_P(2)+t}\quad(t>0),
\]
with the uniform bound at $t=0$. Under \eqref{core} this
term is supported on $j>c\Lambda$, so \eqref{decay} gives
$Ce^{-c\Lambda t}$ in its place. This proves \eqref{strongflow}.
Interpolation with the $H^2$ bound gives \eqref{weakflow}.

\pt{3}
Write $P_{\le}$ for Fourier truncation onto energies $j\le C\Lambda$
(with $C$ as in \eqref{core}) on all components. We first show
that in proving either \eqref{sharpinput} or \eqref{sharp}, we
may assume a uniform bound
\begin{equation}\label{bootlow}
 \sup_{p\in P B_R}
 \big(\nm{P_{\le}\Gamma(p)}+\nm{P_{\le} F(x,\Gamma(p))}\big)
 \le M_2 .
\end{equation}
Under the hypothesis of \eqref{sharp}, this holds directly. For
\eqref{sharpinput}, it suffices to consider graphs for which the
left-hand side of \eqref{sharpinput} is at most
$\Lambda^{-\sigma/2}$. Then $\Gamma(p)$ is bounded in
$H^{4-\sigma}$, Lipschitz substitution gives
$\no{F(x,\Gamma(p))-F(x,Kp)}{4-\sigma}\le C\Lambda^{-\sigma/2}$,
and truncating from $H^{4-\sigma}$ to $H^4$ introduces at most a
factor $C'\Lambda^{\sigma/2}$. Since $Kp$ and $F(x,Kp)$ are
uniformly bounded in $H^4$, \eqref{bootlow} follows.

Pick a real unit vector $a$ with $YDKa\ne0$, and choose a real
cosine wave of energy $j\sim c_4'\Lambda$, normalized in $H^4$,
with $c_4'>0$ small enough that all slow components on this wave
are retained (for instance by rounding along a coordinate axis).
Consider the trajectory starting at the graph point over $r_0a$
times this wave, with $0<r_0<R/2$, and set
\[
 \tau=\frac{\eps}{1+\eps\Lambda},\qquad
 \rho'=\tau j\asymp\min(1,\eps\Lambda).
\]
In rescaled time $s=t/\tau$, the projected velocity is bounded by
$C_{M_2}\tau(1+\Lambda)\le 2C_{M_2}$ by \eqref{bootlow} and
\eqref{pde}, so the coordinates remain in $PB_{3R/4}$ for
$0\le s\le s_0$ with $s_0>0$ fixed and sufficiently small. For
each fixed parameter, continuity of $\Gamma$ on the compact
closed subball yields a finite $H^4$ bound, allowing continuation
with local invariance up to $s_0$ by continuity.

Writing $v_j$ for the slow coefficient and $q_j$ for the
$Y$-coefficient in this normalized wave, and setting
$J_fu=(u,0)$, we obtain
\[
 \begin{split}
 v_j(s)&=r_0a+O_{M_2}((\rho'+\tau)s),\\
 q'_j(s)&=-(\tau/\eps)A q_j(s)-\rho' YDK v_j(s)
                 -\rho' YD J_f q_j(s)+O_{M_2}(\tau),
 \end{split}
\]
where the remainder bound depends only on \eqref{bootlow}.
Choosing $s_0>0$ small enough that the integral of $YDKv_j$ over
$[0,s_0]$ has norm at least $s_0r_0|YDKa|/2$, integrating the
second equation yields
\[
 \tfrac12 s_0 r_0 |YDK a|\,\rho'
 \le (2+s_0\nm A+s_0\rho'\nm{YD J_f})\sup_{[0,s_0]}|q_j|
                      +C_{M_2}s_0\tau .
\]
Because $\tau/\rho'=1/j\to0$ and $\rho'$ is bounded, multiplying
by $(1+j)^{-\sigma/2}$ gives a lower bound of order
$\min(1,\eps\Lambda)\Lambda^{-\sigma/2}$ for
$\sup_{p\in PB_R}\no{Y\Gamma(p)}{4-\sigma}$ under
\eqref{bootlow}. This proves \eqref{sharp} and, since
$Y\Gamma(p)=Y(\Gamma(p)-Kp)$, also proves \eqref{sharpinput}. For
$C^1$ graphs through zero, integrating the derivative along radii
yields the corresponding derivative lower bounds.
\end{proof}

To see that uniform domination does not by itself force critical
approximation, take the ordinary cut of
Section~\ref{sec:ordinary} and replace its constant direction $e$
by $\cos(\varphi)e+\sin(\varphi)f$, where $0<\varphi<\pi/2$ is
fixed and $f$ is a real unit slow wave at energy $j\ge10N$. For
each fixed band, $VE$ eventually has no component along $f$, so
projecting onto the new range increases the inverse bound in
\eqref{lift} by at most $1/\cos\varphi$, leaving \eqref{exp}
unchanged. Nevertheless, testing the orthogonal combination gives
$a_P(2)\ge\sin\varphi$, so by \eqref{grapherror} the map
$\Gamma P$ fails to converge to $K$ even in $|\cdot|_{1,2}$.

For each fixed $T$, condition \eqref{interior} holds on some
fixed ball about zero by the uniform slope and semigroup
bounds and continuous dependence of the reduced solution
at zero. A small initial ball can matter for nonnormal
evolutions. To check \eqref{interior} it suffices to use
$JPv_0$ in place of $\Gamma(Pv_0)$ in \eqref{layer} and
allow a fixed positive margin to $R$. Indeed, by \eqref{stage}
and \eqref{decay} this changes the tested values by
$O(1/\Lambda)$. For the $C^1$ estimate \eqref{comp} we use
the layer with the actual initial data.

At $t=0$, omitting unit-norm waves already precludes uniform
top-norm approximation on the entire input ball $B_R$. For
retained inputs, \eqref{sharpinput} measures the discrepancy from
$Kp$, whereas under the additional uniform value bound,
\eqref{sharp} measures $u-Hv$ at the \emph{actual} slow field
$v=V\Gamma(p)$. When $YDK=0$, diffusion preserves the critical
plane and both lower bounds can fail. For instance, if $F=0$
with separate identity diffusion blocks and a common Fourier
cutoff, $\Gamma(p)=Kp$ is invariant.

\subsection{Graphs that cross the chart without containing zero}\label{sec:passing}
The contact with a fixed neighborhood of zero in
Theorem~\ref{collision}(2) matters even for graphs close to
$K$ in $H^2$ together with their first derivatives. We use a
large fast coefficient on a single wave to move the slow
coordinates across the chart. In the block notation of
\eqref{pde}, the required coupling is $VDJ_f=D_{vu}\ne0$,
where $J_fu=(u,0)$. The hypothesis of
Theorem~\ref{limits}(3) concerns
\[
 YDK=D_{uv}+D_{uu}H-HD_{vv}-HD_{vu}H .
\]
The two nonvanishing conditions coincide for $H=0$ by symmetry
of $D$, but can differ for $H\ne0$.

\begin{prop}\label{unanchored}
Suppose the cross block of $D$ is nonzero. Take any $P$
satisfying \eqref{core} with $\eps\Lambda$ bounded above and
bounded away from zero. For every fixed $R>0$ and all small
$\eps$ there are locally forward invariant $C^1$ graphs
on $P B_R$ for \eqref{pde} satisfying
\[
 |\Gamma|_{1,4}\le C\quad(P B_R),\qquad
 |\Gamma P-K|_{1,2}\le C\eps\quad(B_R).
\]
Every solution on such a graph exits the chart within time
$C\eps$. In particular the graph omits zero.
\end{prop}
\begin{proof}
Choose a unit vector $e\in\R^l$ such that $VDJ_fe=ba$ with $b>0$
and $|a|=1$. Pick a real cosine wave
$\varphi$ of unit $H^4$ norm with $\eps j\to r>0$, taking $r$
small enough that all slow components on this wave are retained,
and put $f=a\varphi$ and $g=J_fe\varphi$. For
$x\in\ran P\cap f^\perp$ with $\nm x\le2R$, define
\[
 z(x,\tau)=\Phi_\eps(\eps\tau/M)z_i,\qquad
 z_i=K(x+2R f)+M g,\qquad 0\le\tau\le T_*:=4R/(rb),
\]
for a sufficiently large fixed $M>0$. We claim that uniformly in
$(x,\tau)$ and in the dimension of $\ran P$,
\begin{equation}\label{transit}
 \pi z(x,\tau)=x+(2R-r b\tau)f+
 O(M^{-1})+o_{\eps\to0}(1)
 \quad\text{in } C^1(H^4).
\end{equation}

On the initial Fourier support $\eps\A_\eps$ is uniformly
bounded by \eqref{core}. Thus over scaled time $\tau/M$ the
linear evolution equals $I+(\tau/M)\eps\A_\eps+O(M^{-2})$
in $C^1$ with respect to $\tau$. Since
$\pi\eps\A_\eps g=-\eps jbf$, this gives \eqref{transit}
for the linear part. For fixed $M$ the integral equation in
$\sigma=t/\eps=\tau/M$ has source $\eps F$. By \eqref{decay}
and local bounds on $F,\D_zF$, for all small $\eps$ the
solutions stay uniformly bounded for $0\le\sigma\le T_*/M$,
and the nonlinear error and its $x$-derivative are
$O_M(\eps)$. For the $\tau$-derivative, the semiflow identity
and differentiability at $t=0$ for trigonometric-polynomial data give
\[
 \partial_\tau z=
 \D\Phi_\eps(\eps\tau/M)(z_i)
       (\eps\A_\eps z_i+\eps F(\cdot,z_i))/M ,
\]
with $z_i$ in the generator domain. The variational integral
equation gives
$\nm{\D\Phi_\eps(t)(z_i)-U_\eps(t)}\le C_M\eps$ in
operator norm on this interval. Thus the same error bound holds
for $\partial_\tau z$.

The affine leading part of \eqref{transit} has an inverse with
uniformly bounded derivative and maps the boundary of the
cylinder outside $PB_{3R/2}$. For each target in $PB_R$,
subtracting the error in \eqref{transit} and applying this
affine inverse yields a contraction of the closed cylinder into
its interior once $M$ is chosen sufficiently large and then $\eps$
sufficiently small. Its unique fixed point defines a $C^1$
inverse on $PB_R$ with uniformly bounded derivative, and
composing $z$ with this inverse produces the desired graph
$\Gamma$. Since $\tau$ increases along each trajectory at fixed
$x$, uniqueness of the inverse throughout the chart and the fact
that the endpoint at $\tau=T_*$ lies outside $PB_R$ establish
both local forward invariance and the $O(\eps)$ exit time.

Finally, $\eps\A_\eps K=\eps DK\Delta$ maps $H^4$ to $H^2$
with norm $O(\eps)$. Integrating the linear evolution in
scaled time gives an $O_M(\eps)$ change of $K(x+2Rf)$ in
$H^2$, including $x$- and $\tau$-derivatives. Since
$\eps j\to r>0$ and $g$ has unit $H^4$ norm, the linear
evolution of $Mg$ and its $\tau$-derivative have $H^2$ norm
$O_M(1/j)=O_M(\eps)$. The $H^4$ bounds on the linear and
nonlinear parts and their derivatives give $|\Gamma|_{1,4}\le
C_M$ by composition with the inverse. In $H^2$ we obtain
$Yz=O_M(\eps)$ in $C^1$, also after this composition. As in
Theorem~\ref{limits}(1), the omitted slow part on $B_R$
contributes $O(1/\Lambda)=O(\eps)$ by \eqref{core}.
\end{proof}

In \eqref{example}, take all slow waves through $Q/\eps$
for any fixed $Q>1/4$. The resulting graphs miss the ball
in Theorem~\ref{collision}(2) for small $\eps$ and give no
reduction inside the chart over a fixed positive time interval.

%% file: endpoint.tex
\section{Coincident decay rates and the largest attainable rank}\label{sec:endpoint}
By Theorem~\ref{necessaryfast} the limiting level cannot
exceed the smallest real part of $\spec A$. In the example
of Theorem~\ref{collision} the upper bound is strictly
smaller. We now prove a converse to \eqref{strictangle}
that allows equality at the first fast rate and simultaneous
crossings at positive radii, possibly with opposite slopes.

\subsection{A condition at the cutting line}
We require well-conditioned eigenbases only for the clusters
meeting the line $\Re b=\theta$, locally near their crossings.
Defective eigenvalues elsewhere in the spectrum are allowed.

\begin{defn}\label{transverse}
A level $\theta>0$ is \emph{transverse} if at every equality
radius $\rho_*\ge0$ the following conditions hold. Continue
the cluster of all eigenvalues on $\Re b=\theta$ by a spectral
projection near $\rho_*$. This cluster has a complex eigenbasis
with uniformly bounded condition number, including at $\rho_*$,
and for its eigenvalues
\begin{equation}\label{linearorder}
 |\Re b(\rho)-\theta|\ge c|\rho-\rho_*|
\end{equation}
for some $c>0$ locally.
\end{defn}

For algebraic data the conditions in Definition~\ref{transverse}
reduce to real polynomial tests. There are finitely many equality
radii by the proof of Proposition~\ref{countprop}. At each one
choose disjoint small disks around the eigenvalues on the line,
excluding the rest of the spectrum. We ask for a neighborhood
of $\rho_*$, one-sided at zero, and uniform positive constants
for \eqref{linearorder} and for the least singular value of a
basis of unit eigenvectors with eigenvalues in those disks.
The size of the basis is the total algebraic multiplicity of the
cluster at $\rho_*$.

In fact the crossing cluster admits a local analytic eigenbasis.
In an analytic frame we split the cluster by contours into
blocks each having one distinct eigenvalue at $\rho_*$. From
such a block $C(\rho)$ subtract its normalized trace times the
identity. If the difference vanishes identically the block is
scalar. Otherwise divide out the first nonzero power of
$\rho-\rho_*$. The resulting analytic matrix is traceless
and nonzero at $\rho_*$. Away from the center these operations
preserve the eigenvectors. On the block we can use the
corresponding subset of columns of the original normalized
basis, with uniformly bounded changes of coordinates to the
analytic frame. A subsequence as $\rho\to\rho_*$ therefore
gives an eigenbasis at the center for the traceless matrix.
It has at least two distinct eigenvalues there. Splitting
again by contours reduces the block sizes, so induction gives
the asserted analytic basis. In these coordinates
\eqref{linearorder} means that each real part has nonzero
derivative at $\rho_*$.

Set $a_0=\min\Re\spec A$. For free choice of coordinates we
use \eqref{strictangle} only at strict radii. If one branch
enters and another leaves at the same radius, we need not
test the two branches together at equality.

\begin{main}\label{attained}
Let $\theta>0$ be transverse.
\begin{enumerate}
\item Theorem~\ref{A} and Corollary~\ref{absolute} hold with
this condition in place of regularity in \eqref{scale}.
\item There are projections satisfying \eqref{core} for every
sufficiently small $\eps$, with
\begin{equation}\label{attains}
 \eps\lambda_{\rank P}\to\theta,\qquad
 \eps^{3/2}\rank P\to\NN(\theta),
\end{equation}
admitting locally invariant $C^1$ graphs through zero on some
fixed ball with bounded slopes and uniform positive domination,
if and only if \eqref{strictangle} holds uniformly at all
strict radii.

In this case the graphs can be chosen with \eqref{stage},
\eqref{tworates} and \eqref{track} for a fixed $\nu>0$ and
a shift $\lambda=\Lambda=\lambda_{\rank P}+O(1)$ constant
along trajectories. On a slightly smaller chart we have
\eqref{defect}--\eqref{matched} and, under the hypotheses of
Theorem~\ref{limits}(2) including \eqref{interior},
\eqref{comp}--\eqref{strongflow} with the improvement under
\eqref{core}. Theorem~\ref{limits}(3) applies if $YDK\ne0$.

If at each positive equality radius there is just one distinct
real-part function in the crossing cluster locally, one can take
$\Lambda=\theta/\eps+O(1)$ and
$\rank P=\eps^{-3/2}\NN(\theta)+O(\eps^{-1})$.
If $V$ is injective also on the spaces including all equalities
at positive radii, one has \eqref{response} with the lift
specified in the proof.
\end{enumerate}
\end{main}

\begin{proof}
\pt{1}
The projections and bounds \eqref{exterior} of
Lemma~\ref{res:exterior} remain valid, including at $L=0$.
We use the uniformly bounded eigenbases on the crossing
clusters and the same separation estimates elsewhere. The least
real part starts at $0$ and tends to $\infty$, so at least
one crossing occurs at a positive radius. Near it, let $r$
be a local inverse of a crossing real part. By \eqref{three},
within distance three of $r(\eps\Lambda)/\eps$ there are
represented energies strictly on either side. Thus the nearest
principal rates strictly on either side of $\Lambda$ are at
bounded distance from it. These are the only conclusions of
Lemma~\ref{res:exterior} used in Sections~\ref{sec:necessity}
and~\ref{sec:construction}. Neither proof for prescribed
coordinates requires separation in wave number.

For the rank estimate in part~(2), note also that $\NN$ is
locally Lipschitz at $\theta$. By \eqref{linearorder}, changing
the level by $\delta$ changes the integrand in \eqref{count}
only within $O(|\delta|)$ of the finitely many crossings.

\pt{2}
Necessity follows from Theorem~\ref{necessaryfast}. Assume now
that \eqref{strictangle} holds uniformly at all strict radii. At
any equality radius, continuity of the spectral projection onto
the subspace strictly below $\theta$ (continued locally with the
equalities excluded) extends \eqref{strictangle} to that subspace.
In particular, the dimension argument near $\rho=0$ in
Theorem~\ref{necessaryfast} yields $\theta\le a_0$. We construct
cuts approaching $\theta$ from below and estimate the low fast
modes separately.

\stp{1}{Separation of low fast modes}
If $\theta=a_0$, every fast branch meeting $\Re b=\theta$ at
$\rho=0$ has positive derivative of its real part, since a
negative derivative would place more than $m$ directions strictly
below $\theta$ at small positive radii. Fix a small $\rho_0>0$
for \eqref{slow}. On waves with $\eps j\le\rho_0$, let $P_c$ and
$P_f$ project onto the continued slow cluster and its complement,
respectively, extended by zero elsewhere. We can choose $\rho_0$
so small that for some $\mu>0$, on these waves and for all $s\ge0$,
\begin{equation}\label{lowfast}
 \nm{U_\eps(-s,j)P_c}\le C e^{\theta s/(8\eps)},\qquad
 \nm{U_\eps(s,j)P_f}\le C e^{-(\theta/\eps+\mu j)s}.
\end{equation}
The first bound uses $\rho\nm{S(\rho)}\le\theta/8$, and the
second combines the analytic eigenbasis on the crossing cluster
with uniform separation and triangularization on the remaining
fast modes. When $\theta<a_0$, the latter argument covers all
fast modes.

\stp{2}{Choice of the band}
Choose $t\in[\theta/2,\theta)$ sufficiently close to $\theta$.
By Step~1 and compactness, all crossings at level $t$ arise from
the positive crossings at $\theta$. At each such crossing we
group the branches whose real parts agree locally. Denote
the real parts by $b_i$ and their local inverses by $r_i$.
Because two distinct analytic inverses cannot have zeros
of their difference accumulating at $\theta$, the radii of
distinct groups remain distinct for $t$ sufficiently close to
$\theta$ from below. The number of groups, the frame bounds, and
the positive lower and upper bounds on the absolute slopes are
all uniform in $t$.

For fixed $L,b_0$ and a sufficiently large fixed $g_0$, we impose
\begin{equation}\label{room}
 \theta/\eps-\Lambda\ge g_0>L+1.
\end{equation}
Applying Lemma~\ref{crt} and the
\hyperlink{waiting}{bounded waiting time} at $h=t/\eps$ with
velocities $r_i'(t)$ as in the proof of Theorem~\ref{exists}, we
obtain an interval of band references $\Lambda=h+T+s$ with
$0\le s\le1$ and $0\le T\le C_t(L,b_0)$ on which distinct band
waves within each group have distance strictly greater than $b_0$.
For fixed $t$, waves belonging to distinct groups are separated
by at least $c_t\sqrt\Lambda$ for all small $\eps$, and
\eqref{room} holds eventually. By Step~1 and the large-radius
estimate, every band wave satisfies $j\asymp\Lambda$ with bounds
independent of $t$. When each positive crossing at $\theta$ has
only a single distinct real-part function locally, we may set
$t=\theta$ directly and take $\Lambda=\theta/\eps-T+s$ with
velocities $-r_i'(\theta)$ and a bounded wait beginning at
$T=g_0+2$. By \eqref{lowfast} and \eqref{room}, no waves with
$\eps j\le\rho_0$ enter the band.

\stp{3}{A uniform splitting for the mean}
Set $B_*=I_b\av M I_b$ and $C^0=(\A_\eps+B_*)|_{X_b}$. At every
candidate wave in group $i$, the band retains either the entire
group or none of it. In the analytic eigenbasis, the block of
$C^0+\Lambda I$ takes the form
\begin{equation}\label{schurmean}
 (\Lambda-b_i(\eps j)/\eps)I+\mathrm i D_j+M_j ,
\end{equation}
where $D_j$ is real diagonal (possibly large) and $\nm{M_j}\le C$.
Both $D_j$ and $M_j$ are independent of $s$ whenever that wave lies
in the band. Taking the Hermitian part shows that every
eigenvalue has real part within $C$ of the scalar shift. By the
uniform lower slope bound, only boundedly many distinct energies
$j$ per group can produce an eigenvalue $\zeta$ with
$|\Re\zeta|\le1$ for some $s\in[0,1]$. Count these eigenvalues
once per energy and group, with a total bound $N_*$.
Choose $0<d<1/(4N_*+4)$. Each real part varies with slope one
in $s$ whenever present, so excluding intervals of length $4d$
leaves a choice of $s$ with $|\Re\zeta|\ge2d$ for all eigenvalues.
We can fix $d$ independently of $t,L,b_0,g_0$.

To bound the spectral projections, we put \eqref{schurmean} into
unitary Schur form
$\left(\begin{smallmatrix}D_+&E'\\0&D_-\end{smallmatrix}\right)$
with the positive real parts first.
Subtracting the scalar shift and taking the Hermitian part shows
that every strictly upper entry is bounded in modulus by
$2\nm{M_j}$. Thus $\nm{e^{\mp rD_\pm}}$ is bounded by a fixed
polynomial in $r$ times $e^{-2dr}$ for all $r\ge0$. The
off-diagonal block is eliminated by the uniformly bounded shear
whose upper block is
\[
 X=-\int_0^\infty e^{-rD_+}E'e^{rD_-}\di r,\qquad
 D_+X-XD_-=-E'.
\]
Absorbing the polynomial with the loss from $2d$ to $d$ and
returning to real spaces by conjugation symmetry gives
\eqref{reference} with $\lambda=\Lambda$, exponent $d$ and
uniform constants.

Let $R_+$ be the projection onto the positive spectral subspace
along the negative one, $E=X_\ell\oplus\ran R_+$ and $P$ the
orthogonal projection onto $VE$. By \eqref{room}, the
principal spaces generating $X_\ell\oplus X_b$ at every wave
lie strictly below $\theta$ in scaled rate. Thus
\eqref{strictangle}, extended to the strictly lower space
at equality radii, gives \eqref{lift} uniformly.
Step~1 and the large-radius bound give \eqref{core}. The
dimension lies between the counts at $\Lambda\pm L$, with
strict lower and inclusive upper cutoffs. The neighboring
rate estimate in part~(1) therefore gives
$\lambda_{\rank P}=\Lambda+O_L(1)$ uniformly.

\stp{4}{The physical equation}
We apply the cutoff $c_\alpha$ from the proof of
Theorem~\ref{A}(2) separately to the outputs of
\[
 P_c,\quad P_f,\quad I_b,\quad P_o=I-P_c-P_f-I_b .
\]
We sum the four results to form $\bar z$ in \eqref{prep}.
A band increment differentiates only the band cutoff, whose
derivative remains in $X_b$. Thus the error in \eqref{banderr}
is bounded by
\[
 C\left(\alpha+\nm{I_b M|_{X_b}-B_*|_{X_b}}\right)
 \le C'(\alpha+(1+b_0)^{-3/2}),
\]
by \eqref{sap}, since the equal-wave terms agree exactly.
The constants are uniform in $t$ because the band weights
are comparable and the crossing bases uniformly bounded.

Take $\nu=d/2$ and fix the slope tolerance $\eta>0$.
For Lemma~\ref{res:mixed} we choose $\alpha$ small and $b_0,L$
large independently of $t$. The bound $C_*$ in \eqref{aux}
is uniform. We can fix $g_0$ sufficiently large after these
choices, also for Step~5. All cutoffs are the identity on a
common neighborhood of zero. Propositions~\ref{build}
and~\ref{res:track} give graphs on a fixed physical ball.
For the fixed splitting bounds, strict loss and tolerance, the
constants in \eqref{stage}, \eqref{tworates} and \eqref{track}
are uniform along this family, with a fixed interior margin
for tracking.

Take successive levels $t\uparrow\theta$, switching to each
new level below a sufficiently small parameter threshold so
that all estimates apply and $|\eps\Lambda-t|\to0$. The waits
and thresholds may depend on the level. By
Proposition~\ref{countprop} we obtain \eqref{attains} even
if the waits grow. When $t=\theta$ can be used directly,
the bounded wait and the Lipschitz bound from part~(1) give
the sharper rank error via \eqref{weyl}.

\stp{5}{The response of the low fast modes}
A low fast mode may have rate only a bounded distance above
$\Lambda$. We show that $|P_f\Gamma|_{1,4}\le C\eps$.
Along a complete auxiliary graph history let $Z$ be a variation
induced by a unit terminal increment. By \eqref{back},
$W(s)=e^{-\Lambda s}Z(-s)$ is uniformly bounded for $s\ge0$.
Since $\Lambda-\theta/(8\eps)\ge\Lambda/2$ eventually,
integration of the $P_c$ component backward from zero using
\eqref{lowfast} and the bounded weighted source gives
\begin{equation}\label{slowsmall}
 \nm{P_c W(s)}\le C(e^{-\Lambda s/2}+\Lambda^{-1}).
\end{equation}
Set $U=\sup_{s\ge0}\nm{P_fW(s)}$. In the integral for $P_fW(s)$
over earlier times $-s-r$ ($r\ge0$), the kernel at each wave is
bounded by $Ce^{-(g_0+\mu j)r}$ and the boundary term at
$-\infty$ vanishes. Together, the $P_c$ and $P_f$ inputs to the
bounded derivative of $\mathcal H$ contribute at most
\[
 C\int_0^\infty e^{-g_0 r}
        \left(e^{-\Lambda(s+r)/2}+\Lambda^{-1}+U\right)\di r
 \le C'/\Lambda+C'U/g_0 .
\]

On inputs $(P_o+I_b)W(s+r)$ the derivative of $\bar z$ has
support on $\eps j>\rho_0$ because the cutoffs are separate.
Thus its $L^2$ norm is at most $C\eps^2$ by the $H^4$ bound.
Multiplication by $\D_zF(x,\bar z)$ is bounded
in $L^2$, and $P_fB_*=0$. Returning to $H^4$ on $\eps j\le\rho_0$
by maximizing $(1+j)^2e^{-\mu jr}$ and splitting the integral at
$r=\eps$ yields a contribution bounded by
\[
 C\eps^2\int_0^\infty e^{-g_0 r}
      \min(\eps^{-2},1+r^{-2})\di r\le C'\eps .
\]
Since $\Lambda^{-1}=O(\eps)$, we have $U\le C\eps+CU/g_0$,
with $C$ independent of $g_0$. We take $g_0$ large enough to
absorb the last term. Evaluation at $s=0$ gives the derivative
estimate and integration from zero gives the value estimate.

On $P_c$ use \eqref{slow}, and on $\eps j>\rho_0$ lose two
derivatives, to obtain $|Y\Gamma|_{1,2}\le C\eps$. Since
$\eps\Lambda\to\theta>0$, interpolation with the uniform $H^4$
bound gives \eqref{defect}. The proof of Theorem~\ref{limits}(1)
now gives \eqref{grapherror} and also \eqref{matched}, since
$VJp=p$, \eqref{stage} and \eqref{core} hold. Under all the
hypotheses in Theorem~\ref{limits}(2), including
\eqref{interior}, the same comparison gives the flow estimates.

Finally, assume the additional injectivity of $V$ at positive
equality radii, and use \eqref{liftingprofile} with the full slow
cluster on $\rho\le\rho_0$ and the spectral subspace for real
parts at most $q=\theta+2\delta_0$ elsewhere (for sufficiently
small $\delta_0>0$). On $\rho\ge\rho_0$, compactness and the
bounded crossing bases keep both the inverse bound and the upper
spectral projection bound uniform, since every limiting subspace
as $\delta_0\downarrow0$ is contained in the subspace at $\theta$
with equality included. Thus the integral in the proof of
Proposition~\ref{profile} gives an $O(\eps)$ error on these
high waves. On low waves $I-L_sV$ vanishes on $\ran P_c$,
so the bound on $P_f\Gamma$ completes \eqref{response}.
\end{proof}

\subsection{A common inner product}
We can attain the first fast rate $a_0$ when the two terms of
the pencil are self-adjoint in a common inner product. Suppose
that a real symmetric matrix $G>0$ satisfies
\begin{equation}\label{metric}
 GD=D^{\mathsf T}G,\qquad G\mathcal R=\mathcal R^{\mathsf T}G.
\end{equation}
This class includes $H=0$ with symmetric positive definite $A$
and arbitrary $D=D^{\mathsf T}>0$. It also contains examples
with both a nonzero cross block and $H\ne0$. Indeed, take
$G=D$, $A=I$ and $H=-D_{uu}^{-1}D_{uv}$ for such a diffusion
matrix. Then $\ker\mathcal R$ is $G$-orthogonal to the
fast coordinate space $\ker V$, and $-\mathcal R$ is the
$G$-orthogonal projection onto $\ker V$.

\begin{cor}\label{attainedmetric}
Assume \eqref{metric} with the data of \eqref{pde}.
Condition \eqref{stable} holds automatically.
Every $0<\theta\le a_0$ is attainable as in
Theorem~\ref{attained}(2), including \eqref{response}.
The maximum limiting scaled rank for uniform domination
and bounded slopes through zero is $\NN(a_0)$, where
\begin{equation}\label{maxrank}
 \NN(t)=\frac{4\pi}{3}
 \sum_{\xi\in\spec[D^{-1/2}(tI+\mathcal R)D^{-1/2}]}
                     (\max(\xi,0))^{3/2}
\end{equation}
counts multiplicities.
\end{cor}
\begin{proof}
In the $G$-inner product, $-\mathcal R$ is self-adjoint and
nonnegative with kernel $\ran K$, and $KV$ is the $G$-orthogonal
projection onto $\ran K$. The compression of $D$ to this kernel
satisfies $KVDK=KS$, so $S$ is positive self-adjoint for the
inner product induced by $K$. Also $B(\rho)$ is positive definite
in the $G$ inner product for every $\rho>0$, proving
\eqref{stable}. Since $G$ commutes with $D$, congruence by
$D^{-1/2}$ in this metric takes $B(\rho)-tI$ to
$\rho I-D^{-1/2}(tI+\mathcal R)D^{-1/2}$. Its negative index
therefore counts eigenvalues in \eqref{maxrank} strictly
greater than $\rho$. Integration in \eqref{count} proves the formula.

By the Rayleigh principle, every ordered eigenvalue of $B(\rho)$
is strictly increasing with difference quotients bounded between
$\mu=\min\spec D$ and $\max\spec D$, so every positive level is
transverse, using $G$-orthonormal eigenbases. Near zero
all spaces of rates strictly below $a_0$ lie in the continued
slow cluster, as does the space including equality for small
positive $\rho$. For $\rho\ge\rho_0>0$ and any $w$ in the
spectral space of rates at most $a_0$,
\[
 a_0|(I-KV)w|_G^2+\mu\rho |w|_G^2
 \le (B(\rho)w,w)_G\le a_0 |w|_G^2 ,
\]
so $a_0|KVw|_G^2\ge\mu\rho_0|w|_G^2$. This gives a uniform
lower bound on $|Vw|/|w|$ for $w\ne0$. Theorem~\ref{attained}(2)
therefore applies for every $0<\theta\le a_0$, including the
additional conclusion at positive equality radii.
Theorem~\ref{necessaryfast} and strict increase of $\NN$ exclude
a larger limiting rank.
\end{proof}

\subsection{Transition to an unattainable boundary}
Even with two fields the supremum of limiting ranks can
cease to be attained while stability persists. Take
$l=m=1$, $A=1$, $H=h>1$, $D_{uu}=D_{vv}=1$, and $D_{uv}=1/2$.
Any matrix $G$ satisfying \eqref{metric} would have equal
diagonal entries and $G_{12}=-hG_{11}$, contradicting positivity
since $h>1$. Here $S=1+h/2$ and
\begin{equation}\label{transition}
 b_\pm(\rho)=\rho+\tfrac12\pm\tfrac12\sqrt{1-2h\rho+\rho^2},
 \qquad r=h-\sqrt{h^2-1},\qquad b_c=r+\tfrac12 .
\end{equation}
For every $F$ in \eqref{pde}, the supremum of limiting scaled
ranks under uniform domination and bounded slopes through zero is
\begin{equation}\label{transitionrank}
 \frac{4\pi}{3}
 \begin{cases}
 ((4-2h)/3)^{3/2},&1<h<5/4,\\
 r^{3/2},&h\ge5/4,
 \end{cases}
\end{equation}
and this supremum is attained precisely when $1<h<5/4$.

On $[0,r)$ the lower branch $b_-$ is strictly increasing
and convex, and $b_+$ is concave with endpoint values $1$ and
$b_c$. On $(r,1/r)$ the common real part is $\rho+1/2$.
For $\rho\ge1/r$ the square root is smaller than $\rho$,
so $b_->1$. This proves \eqref{stable}. Every level
$0<\theta<\min(1,b_c)$ is regular with a single crossing.
At positive radii no eigenvector has zero slow component,
by the slow row. At zero the retained direction is $\ran K$.
Hence Theorem~\ref{exists} applies to these levels.

When $1<h<5/4$, we have $r>1/2$ and $b_c>1$. At $\theta=1$,
the sole positive crossing lies on the lower branch at
$\rho_*=(4-2h)/3$, since $\det(B(\rho)-I)=\rho(-1+h/2+3\rho/4)$.
The fast slope at $\rho=0$ is $1-h/2>0$. Thus
Theorem~\ref{attained} gives attainment at $\theta=1$ and
Theorem~\ref{necessaryfast} rules out any higher level.

When $h\ge5/4$, we have $r\le1/2$ and $b_c\le1$. At
$\theta=b_c$ both real parts are strictly above the level
just to the right of $r$. Bound \eqref{strictbounds} would
pass to the limit at $r$ for each scaled time, contradicting
the nontrivial Jordan block there, since $B(r)-b_cI$ has
nonzero lower-left entry. Every level strictly above $b_c$
includes both directions near $r$, violating \eqref{strictangle}.
In both cases integration of the single retained branch in
\eqref{count} yields \eqref{transitionrank}.

%% file: orders.tex
\section{Subcritical ranks and the first defective coefficient}\label{sec:orders}
In the subcritical regime $\eps\Lambda\to0$, several branches
may share the same leading speed and split only at higher orders.
We give a sharp criterion for attainable rank growth throughout
this regime without assuming regularity at zero. We now use $p$
for a Taylor order. A nontrivial Jordan block at that order
limits the rank if its contribution to the generator grows
without bound.

\subsection{Successive splitting of the slow matrix}
We work with the analytic slow matrix $C(\rho)=\rho S(\rho)$
from \eqref{slow} over $\C$, grouping complex conjugate blocks
together when returning to real fields.

\begin{con}\label{orders}
Start with $C$ and apply the following rule to each analytic
block $C_a(\rho)$ obtained so far. If it is a scalar matrix
as a germ, keep it. Otherwise write
\[
 C_a(\rho)=\mu_a(\rho)I+\rho^{p_a} T_a(\rho),\qquad
 \mu_a=\frac{\operatorname{tr} C_a}{\dim C_a},\qquad
 T_a(0)\ne0
\]
with $T_a$ analytic. If $T_a(0)$ is defective, record $p_a$
and stop on this block. Here defective means not diagonalizable
over $\C$. Otherwise split $T_a(\rho)$ by the distinct eigenvalues
at zero, in analytic frames, and continue on the resulting blocks
of $C_a$. Put $p$ equal to the least recorded order, or $\infty$
if none was recorded.
\end{con}

A nonzero traceless diagonalizable matrix has at least two
distinct eigenvalues. Each split thus reduces the block sizes,
so the procedure terminates. Every child is scalar through
the splitting order. An analytic change of basis
preserves the order of a nonzero traceless remainder and
conjugates its leading coefficient by the basis change at
$\rho=0$, so the child projections transform by similarity. This
establishes independence of all choices, including under the
coordinate changes of Section~\ref{sec:test}. Note that $p=1$ if
and only if $S$ is defective.

For algebraic data we may use algebraic Taylor coefficients
by the \hyperlink{finitejets}{contour expansion} of
Section~\ref{sec:arithmetic}. Before searching for the first
nonscalar coefficient we can test whether $C_a$ is scalar as
a germ. Indeed, we can make all choices with semialgebraic
graphs locally at zero. Each spectral projection acts as the
identity on the generalized eigenspaces inside the chosen disks
and as zero on the rest. For analytic frames we project fixed
algebraic bases and use a nonsingular minor for restriction.
Subtraction, division away from zero and continuous extension
to zero all admit real polynomial descriptions with quantifiers.
Thus we may test the scalar identity on a small interval by
real quantifier elimination.

When $p<\infty$, we perform the splits only at orders strictly
less than $p$, obtaining blocks of the form
\begin{equation}\label{ordered}
 C_a(\rho)=f_a(\rho)I+\rho^p Z_a(\rho),
\end{equation}
where each $f_a$ is a polynomial of degree $<p$ with $f_a(0)=0$,
each $Z_a$ is an analytic remainder, and at least one $Z_a(0)$ is
defective. For $p=1$, we have simply $f_a=0$ and $Z_a=S(\rho)$.
For $p=\infty$, we retain the final scalar analytic functions
$f_a$ with no remainder. When $p>1$, we write $b_a=\Re f_a$ and
$d_a=b_a'(0)>0$.

To formulate the finite test at a reference $h\to\infty$ with
$\eps h\to0$, we set $s_p(h)=0$ if $p=\infty$, and otherwise
\begin{equation}\label{porder}
 s_p(h)=\eps^{p-1}h^p .
\end{equation}
When $s_p(h)=O(1)$, fix a sufficiently large $J_0$.
On $j\le J_0h$ replace each slow block $-C_a(\eps j)/\eps$
of $\A_\eps$ by $-f_a(\eps j)I/\eps$. Leave the other
blocks and all higher waves unchanged. Denote the resulting
operator by $\A^r$. We have the exact splitting
\begin{equation}\label{exactsplit}
 G_\eps=\A_\eps-\A^r,\qquad
 z_t=\A^r z+G_\eps z+F(x,z),
\end{equation}
where $\nm{G_\eps}\le C_{J_0}s_p(h)$ by the bounded frames.
Indeed, for finite $p$ the replaced blocks contribute
$-\eps^{p-1}j^p Z_a(\eps j)$ to $G_\eps$.

In both prescribed-rank assertions (1) and (2) below we take
$n\to\infty$, $\Lambda=\lambda_n$ and $\eps\Lambda\to0$.
For the test in (2) first use $h=\Lambda$ in \eqref{exactsplit}.
Then order the decay rates of $\A^r$ and form the projections
$I_\ell,I_b,I_h$ from this operator at its $n$th ordered rate
$\lambda_n^r$. Merely recentering the original band would
leave its underlying operator unchanged. In
Definition~\ref{test} we use $\A^r$ and $M+G_\eps$ in
place of $\A_\eps$ and $M$, so the band matrix is
\[
 C_L^r=\A^r|_{X_b}+I_b(M+G_\eps)|_{X_b}.
\]

\begin{main}\label{subcritical}
Assume \eqref{stable}.
\begin{enumerate}
\item Let $n\to\infty$, $\eps\Lambda\to0$, $\Lambda=\lambda_n$.
Uniform domination at zero with bounded slopes of locally
invariant $C^1$ graph germs through zero requires
$s_p(\Lambda)=O(1)$, even for $\beta=0$ in \eqref{dom}.
\item If $s_p(\Lambda)=O(1)$, then $\lambda_n^r=\Lambda+O(1)$.
Theorem~\ref{A} and Corollary~\ref{absolute} hold with band
reference $\lambda_n^r$ and the preceding replacements in
Definition~\ref{test}. The spectral shift $\lambda$ in the test
is chosen subject to $|\lambda-\lambda_n^r|\le C_0$, with the
same width quantifiers as in that definition.
\item For every prescribed $h\to\infty$ with $\eps h\to0$,
there are projections satisfying \eqref{core} with
$\lambda_{\rank P}=h+O(1)$ admitting locally invariant $C^1$
graphs through zero on some fixed ball with uniformly bounded
slopes and positive uniform domination if and only if
$s_p(h)=O(1)$. One can take a shift $\lambda=h+O(1)$ constant
along trajectories in \eqref{tworates} and \eqref{track},
with fixed $\nu>0$.
\end{enumerate}
On a slightly smaller chart the graphs constructed in parts (2)
and (3) satisfy \eqref{defect}--\eqref{grapherror} and, under
the hypotheses of Theorem~\ref{limits}(2) including
\eqref{interior}, \eqref{comp}--\eqref{strongflow}. Part (3)
also gives \eqref{matched} and the improvement in
\eqref{strongflow} under \eqref{core}. The lower bounds in
Theorem~\ref{limits}(3) apply under their own hypotheses.
\end{main}

For growing subcritical ranks the original ordered rate gives
\begin{equation}\label{subcount}
 n\sim\frac{4\pi}{3}\Lambda^{3/2}
            \sum_{\xi\in\spec S}(\Re\xi)^{-3/2},
\end{equation}
with algebraic multiplicities even for defective $S$.
By \eqref{decay} only waves with $j\le C\Lambda$ contribute
and only the slow cluster enters the count there. For $j>0$
its physical rates divided by $j$ are the real parts of
$\spec S(\eps j)$ and converge uniformly as multisets to
those of $S$. Squeezing between the counts at speeds
$\Re\xi\pm\delta$ and letting $\delta\downarrow0$ gives
\eqref{subcount} as in Proposition~\ref{countprop}. For
$p>1$, including infinity, $C_a(\rho)=f_a'(0)\rho I+O(\rho^2)$.
The resulting $O(\eps\Lambda^2)$ uncertainty in the energy
cutoffs gives error $O(\Lambda+\eps\Lambda^{5/2})$ in the count.

\subsection{Necessity on the time scale of a defective term}
When $1<p<\infty$, the obstruction arises inside a rate window
much narrower than $\Lambda$, where the full shifted evolution
can grow rapidly even on the time scale of interest. We bypass
that growth by combining the adjoint evolution on the annihilator
of the tangent with the inverse evolution on the tangent.

\begin{proof}[Proof of Theorem~\ref{subcritical}(1)]
Suppose along a subsequence that $p<\infty$ and
$s=s_p(\Lambda)\to\infty$. Let $G$ be the tangent space at zero,
and consider the centered evolution at physical time $\tau/s$,
\[
 U(\tau)=e^{(\A_\eps+\Lambda I+M)\tau/s},\qquad
 a_\eps(\tau)=\nm{(U(\tau)|_G)^{-1}},\qquad
 b_\eps(\tau)=\nm{U(\tau)^*|_{G^\perp}} .
\]
Condition \eqref{dom} bounds the product $a_\eps(\tau)b_\eps(\tau)$
uniformly. We first obtain separate bounds growing at most
polynomially in $\tau$ in the limit along this subsequence.
We then test them on two waves approaching the same Jordan
block from opposite sides.

\stp{1}{Three parts of the centered spectrum}
Because $s\le\Lambda$, \eqref{decay} allows us to choose $J_0$
large enough that modes with $j>J_0\Lambda$ decay exponentially
after centering. On $j\le J_0\Lambda$, the same holds for the
fast cluster by its uniform scaled separation from zero. On the
slow blocks, the negative of the centered principal generator in
$\tau$-time is
\begin{equation}\label{window}
 (q_{aj}+\mathrm i\omega_{aj})I+(j/\Lambda)^p Z_a(\eps j),
 \qquad q_{aj}+\mathrm i\omega_{aj}
       =\frac{f_a(\eps j)/\eps-\Lambda}{s}.
\end{equation}
The matrix remainder $(j/\Lambda)^p Z_a(\eps j)$ has norm
bounded by a fixed $D_0$. Take $Q>D_0+2$. Put the blocks with
$q_{aj}<-Q$ in the lower part and those with $|q_{aj}|\le Q$
in the middle part. The upper part consists of all remaining
blocks, including the previously separated fast and high modes.
These are invariant sums of whole blocks with uniformly bounded
projections by the choice of frames. The free lower evolution
backwards and upper evolution forwards have norm at most
$Ce^{-c\tau}$ at time distance $\tau$.

On the middle part both evolutions are bounded by $Ce^{C\tau}$
since the scalar imaginary terms generate isometries in the
frames. On a spectral subspace of this part the bound improves
to a uniform polynomial times the spectral exponential in the
chosen direction. Indeed, within each block remove the scalar
imaginary term and triangularize the bounded restriction to
the invariant subspace. The block sizes are bounded and no
projection estimate inside a block is needed. These bounds
hold also for the dual splitting.

Fix a defective eigenvalue $\xi$ of one block $Z_a(0)$ and put
$\kappa=\Re\xi$. For each fixed $0<\delta<1/2$, we choose two
waves for which \eqref{window} minus $\mathrm i\omega_{aj}I$
converges to
\begin{equation}\label{witness}
 C^\pm=
 \begin{cases}
 ((1\pm\delta)/\kappa)S-I,&p=1,\\
 d_a^{-p}(Z_a(0)-\kappa I)\pm\delta I,&p>1 .
 \end{cases}
\end{equation}
When $p=1$, we have $\kappa>0$ and require
$j/\Lambda\to(1\pm\delta)/\kappa$. When $p>1$, since
$s=o(\Lambda)$, we solve
$b_a(\eps j)/\eps=\Lambda+s(-d_a^{-p}\kappa\pm\delta)$ for real
$j$ near $\Lambda/d_a$. By \eqref{three} rounding to a
represented energy changes $j$ by $O(1)$, hence changes
$j/\Lambda$ by $O(1/\Lambda)$ and the centered scalar by
$O(1/s)$. We choose $J_0$ large enough at the outset to
include these waves for all such $\delta$. An eigenvalue
approaches each of the lines $\Re b=\pm\delta$, so both
blocks lie in the middle part. The positive sign gives
$\limsup(\lambda_{n+1}-\Lambda)/s\le\delta$ even if the
$n$th rate is repeated. Thus $(\lambda_{n+1}-\Lambda)/s\to0$.

\stp{2}{Separate polynomial bounds}
For either $U$ or its adjoint on $[0,\tau]$, we prescribe the
lower component at time $\tau$ and the upper component at time
$0$. On the middle component we may use either initial or
terminal data. Integrating in these directions as in
\eqref{short}, we can absorb $C_\tau\nm M/s$ times the
supremum for bounded $\tau$. Hence the supremum is bounded
by $C_\tau$ times the sum of the data norms. On each part
the error from free evolution in the prescribed direction
is $O_\tau(1/s)$ times this sum.

We choose a unit initial vector in $G$ whose terminal lower
component vanishes and whose initial middle component lies in the
spectral subspace of principal rates $\ge\Lambda$. These linear
constraints have total codimension at most the number of rates
strictly below $\Lambda$, hence strictly less than $n$, so such
a vector exists. The free middle evolution on this subspace
grows at most polynomially by Step~1. Including the upper
evolution and the error, the full terminal norm is at most
$P_0(\tau)+o(1)$ for a fixed polynomial $P_0$ with positive
coefficients. Thus $\liminf a_\eps(\tau)\ge1/P_0(\tau)$.

For the adjoint choose a unit initial vector in $G^\perp$
with zero upper component and with middle component in the
adjoint spectral space of rates at most $\lambda_{n+1}$.
Indeed, the whole adjoint principal subspace through that
rate has dimension at least $n+1$ and no upper component,
since $(\lambda_{n+1}-\Lambda)/s\to0$ and the upper rates
are separated by at least $cs$ from $\Lambda$.

If the terminal norm is at most one, the mixed estimate with
terminal data on both lower and middle parts bounds the
supremum by $C_\tau$. The initial lower component is bounded
by $C$ times the terminal norm plus $o(1)$. By forward
integration the free image of the initial middle component
differs from the terminal middle component by $o(1)$. The
free inverse on the chosen middle spectral space has norm at
most $P_0(\tau)e^{(\lambda_{n+1}-\Lambda)\tau/s}$ after
increasing $P_0$. Thus the initial middle norm is bounded by
a polynomial times the terminal norm plus $o(1)$. Since
the initial norm is one, we obtain a reciprocal polynomial
lower bound on $\liminf b_\eps(\tau)$. Terminal norms
larger than one already satisfy this bound. Using
\eqref{dom} we obtain for some fixed polynomial $P_1$ and
every $\tau\ge0$
\begin{equation}\label{polynomial}
 P_1(\tau)^{-1}\le\liminf\min(a_\eps(\tau),b_\eps(\tau))
 \le\limsup\max(a_\eps(\tau),b_\eps(\tau))\le P_1(\tau).
\end{equation}
Before passing to the limit we also have uniform bounds on
each compact time interval for all sufficiently small $\eps$.

\stp{3}{Testing individual blocks}
At either chosen wave, let $L$ embed the block into complexified
$\X$ (with the wave normalized in $H^4$) and let $W$ extract its
coordinates. These maps are uniformly bounded, satisfy $WL=I$,
and intertwine the free evolution with the block evolution.
Setting $C=C^\pm$ and $\omega=\omega_{aj}$ for the chosen wave,
we apply $W$ to the backward tangent equation and $L^*$ to the
forward adjoint equation. Because the forcing by $M/s$ or $M^*/s$
contributes $O_\tau(1/s)$ by the compact-interval bounds of
Step~2, convergence \eqref{witness} yields, for all unit
$g\in G$ and $f\in G^\perp$ at fixed $\tau$,
\begin{align}
 W(U(\tau)|_G)^{-1}g
    &=e^{\mathrm i\omega\tau} e^{\tau C} Wg+o(1),\label{inversewave}\\
 L^*U(\tau)^* f
    &=e^{\mathrm i\omega\tau} e^{-\tau C^*} L^* f+o(1).\label{dualwave}
\end{align}

On the minus wave, pick a unit generalized eigenvector $v$ for
$\xi$ belonging to a nontrivial Jordan chain, so that
$(Z_a(0)-\xi I)v\ne0$. Pairing \eqref{dualwave} with
$e^{\tau C^-}v$, taking the supremum over unit $f\in G^\perp$,
and applying \eqref{polynomial} gives
\[
 \limsup\dist(Lv,G)
       \le C_1 P_1(\tau)|e^{\tau C^-}v| .
\]
The right side tends to zero as $\tau\to\infty$ because the
chain has real part $-\delta$ for $C^-$. Thus
$\dist(Lv,G)\to0$. On the plus wave take a unit adjoint
eigenvector $u$ for $\bar\xi$. Pairing \eqref{inversewave}
with $e^{-\tau(C^+)^*}u$ gives
$\dist(W^*u,G^\perp)\to0$ in the same way.

At fixed $\tau$ take bounded tangent vectors approaching
$Lv$ on the minus wave in \eqref{inversewave} and bounded
vectors in $G^\perp$ approaching $W^*u$ on the plus wave in
\eqref{dualwave}. By homogeneity and $WL=I$ we get
\[
 \liminf a_\eps(\tau)\ge c|e^{\tau C^-}v|,\qquad
 \liminf b_\eps(\tau)\ge c e^{-\delta\tau},
\]
with $c>0$ independent of $\delta$. We multiply these bounds
and apply \eqref{dom}. Letting $\delta\downarrow0$ at fixed
$\tau$, we conclude that the exponential of the centered
matrix in \eqref{witness} at $\delta=0$ is uniformly bounded
on $v$ for all $\tau>0$. Its Jordan polynomial is unbounded,
a contradiction.
\end{proof}

\subsection{A bounded remainder and a choice of coordinates}
If $s_p$ stays bounded we can put the whole matrix remainder
in \eqref{ordered} into the bounded perturbation and test
arbitrary projections. For existence with free coordinates
we must separate distinct lattice vectors even when two
energy centers $x,x'\asymp h$ satisfy $|x-x'|=o(\sqrt h)$.
Then $|\sqrt x-\sqrt{x'}|=o(1)$, so radial separation
alone cannot suffice.

\begin{proof}[Proof of Theorem~\ref{subcritical}(2)]
Since $n\to\infty$ gives $\Lambda\to\infty$ by \eqref{decay},
the hypothesis $s_p(\Lambda)=O(1)$ implies $p>1$. Indeed,
$s_1(\Lambda)=\Lambda$. For $J_0$ large enough, all rates
between $\Lambda/2$ and $2\Lambda$ come from slow blocks
on $j\le J_0\Lambda$. By \eqref{ordered} each of the replaced
rates differs from its original value by at most
$C_{J_0}s_p(\Lambda)$, and all other rates agree. Pairing
with multiplicity before ordering gives
$\lambda_n^r=\Lambda+O(1)$. For $\A^r$ the low slow blocks
are scalar with $b_a'$ bounded away from zero. The high
waves and fast cluster separate as in Step~1 of part~(1).
This proves \eqref{exterior} including at $L=0$ and the
neighboring rate estimate as in Lemma~\ref{res:exterior}.

The splitting and jump arguments in Section~\ref{sec:necessity}
use only these bounds, the reference $\lambda_n^r$ and the
uniform bound on the perturbation $M+G_\eps$. They give
a shift at bounded distance from $\lambda_n^r$. In the
converse we require this bound before fixing the band width,
as in Section~\ref{sec:construction}. With the separate
cutoffs in the proof of Theorem~\ref{A}(2), we take
\[
 B_*=I_b(M+G_\eps)I_b,\qquad
 \mathcal H(z)=F(x,\bar z)+(G_\eps-B_*)\bar z .
\]
On a band input, $\D\bar z$ takes values in $X_b$, where
$I_b(M+G_\eps)-B_*$ vanishes, so \eqref{banderr} holds with the
same small cutoff error. The finite Fourier multiplier
$G_\eps$ preserves the regularity estimates at fixed
parameters. Where the cutoffs act as the identity we recover
\eqref{pde} exactly by \eqref{exactsplit}.

For the comparisons in Theorem~\ref{limits}(1)--(2), we define
\eqref{liftingprofile} using the entire slow cluster up to a
small fixed $\rho_0>0$ and the zero subspace elsewhere. On the
excluded space, $\A^r$ coincides with $\A_\eps$, whose evolution
decays at least like $Ce^{-ct/\eps}$ by \eqref{decay} and fast
separation near zero. The band lies in the included space,
so the integral proving \eqref{response} applies. On
$j>C_1\Lambda$ for sufficiently large $C_1>J_0$, the tail
estimate follows as before. In the proof of
Theorem~\ref{limits}(1), the slow velocity bound on
$j\le C_1\Lambda$ changes by at most a bounded term on
bounded sets. We obtain \eqref{defect} and \eqref{grapherror},
hence \eqref{comp}--\eqref{strongflow} under the hypotheses
of Theorem~\ref{limits}(2).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{subcritical}(3)]
Necessity follows from part~(1), since
$\lambda_{\rank P}=h+O(1)$ gives the same boundedness
condition. For sufficiency we use \eqref{exactsplit} at the
given scale $h$. We take a band of width $2L$ about a
reference $\Lambda=h+T$, then shift by $\lambda=\Lambda+\sigma$,
$0\le\sigma\le1$, keeping the band fixed.

\stp{1}{Separation between groups of the same speed}
We apply the argument of Theorem~\ref{exists} with $v_a=1/d_a$
and integer centers $m_a=\lfloor b_a^{-1}(\eps h)/\eps\rfloor$,
using the local inverse at zero. Bands belonging to distinct
speeds are separated in wave number by at least $c\sqrt h$. When
two groups share the same speed ($d_a=d_{a'}$), the corresponding
rows $U_a$ and $U_{a'}$ in Lemma~\ref{crt} are identical because
the coordinate equality holds throughout $V_v$. We adjoin tests
to Lemma~\ref{crt} for pairs consisting of a wave $k$ in the
first band and $k+q$ in the second with $0<|q|\le b_0$. For
integer offsets $h_1,h_2$ in the tested intervals, such a pair
must satisfy
\[
 k\cdot q=(m_{a'}-m_a+h_2-h_1-|q|^2)/2 ,
\]
which is independent of the increment $Uz$. Writing $2w$ for the
numerator and $D_q=|q|^2$, we pick a fresh odd prime $p'$ as in
Lemma~\ref{crt} and impose
\[
 4D_q(m_a+U_a z+h_1)-(2w)^2\equiv 4p'\bmod (p')^2 ,
\]
which excludes the pair by the same anisotropic binary-form
argument. Imposing this congruence even when $w$ is half-integral
keeps the number of tests and the modulus independent of
$m_{a'}-m_a$. The \hyperlink{waiting}{bounded waiting time}
then gives $T=O_{L,b_0}(1)$ with $|Tv-Uz|_\infty<1$ for
an allowed $z$. Since
\[
 b_a^{-1}(\eps\Lambda)/\eps=b_a^{-1}(\eps h)/\eps+T/d_a+o(1),
\]
the tested intervals cover the shifted band, with the same
allowance for rounding as in Theorem~\ref{exists}. All distinct
band waves are therefore separated by more than $b_0$.
Several groups at a single wave still have to be treated jointly.

\stp{2}{Splitting the matrices on a wave}
Set $B_*=I_b(G_\eps+\av M)I_b$ and $C^0=(\A^r+B_*)|_{X_b}$. In
the frames at a single wave, the shifted block is a complex
diagonal matrix plus a perturbation of norm at most $D_1$
independent of $L$. By the resolvent of the diagonal part, every
eigenvalue lies within distance $D_1$ of some diagonal entry.
The real parts of the reference decay rates have positive
slopes in energy. Thus only boundedly many distinct energies
can produce an eigenvalue $\zeta$ with $|\Re\zeta|\le1$ for
some $\sigma\in[0,1]$. The matrices on waves of equal energy
are identical. As in Step~3 of Theorem~\ref{attained}(2),
we can choose $\sigma$ so that all real parts have modulus
at least $2d$ for some fixed $d>0$.

Because the diagonal entries on a wave can now differ in real
part by as much as $2L$, we surround them by disks of a common
radius chosen in $(2D_1+1,3D_1+2)$ so as to avoid tangencies. On
the boundary of their union, a Neumann series bounds the
resolvent of the perturbed matrix by $1$. Since the dimension is
bounded, each connected component has bounded diameter
and boundary length. Contour integration therefore bounds
both its spectral projection and, after subtracting one
center of the component, the matrix on that projection.
In an orthonormal basis on the range we have a scalar plus a
uniformly bounded matrix. The strictly upper entries in
ordered Schur form are thus bounded. Applying the shear
and strict loss from Step~3 of Theorem~\ref{attained}(2)
on each component gives \eqref{reference} uniformly in $L$.

\stp{3}{The physical graph}
Let $P$ be the orthogonal projection onto $VE$, where $E$ is the
sum of the lower reference space and the positive band subspace.
The entire sum lies inside the slow cluster on waves with
$\rho=O(\eps h)$. Thus \eqref{slow} gives \eqref{lift}, and
the positive slopes give \eqref{core}. Bracketing by the two
band endpoints, the neighboring rate bound and the bounded
change of rates as in part~(2) give $\lambda_{\rank P}=h+O(1)$.

Use the extension of part~(2) with $B_*$ from Step~2. For a
band input the derivative error at cutoff radius $\alpha$ is
at most $C(\alpha+(1+b_0)^{-3/2})$, since $G_\eps$ acts
wave by wave and \eqref{sap} applies to $M$. We fix $\nu=d/2$,
then choose $\alpha$ small and $L,b_0$ large.
Propositions~\ref{build} and~\ref{res:track} give graphs for
the original equation on a fixed ball. The comparisons
in part~(2) apply. Since $VJp=p$ and \eqref{core} holds,
the proof of Theorem~\ref{limits}(1)--(2) also gives
\eqref{matched} and the exponential improvement in
\eqref{strongflow} for these graphs.
\end{proof}

\subsection{The optimal rate at a bounded matrix correction}\label{sec:jet}
With free coordinates the same splitting gives the sharp
relative exponent on the subcritical scales of
Definition~\ref{position}, even for repeated leading speeds.
The first term of bounded size in the evolution can change
the real parts contributed by the kinetic mean, whether or
not this term is defective.

Let $h(\eps)\to\infty$ be continuous with $\eps h\to0$. Take
$q\ge1$ with $s_q(h)\to\infty$ and $s_{q+1}(h)\to\kappa<\infty$
(using \eqref{porder}), or allow $q=\infty$ when every finite
$s_k(h)$ diverges. Assume $q<p$ or $q=p=\infty$. Otherwise
$s_p(h)$ diverges, which Theorem~\ref{subcritical}(1) excludes
for growing dominated graphs of this scale through zero with
bounded slopes.

In Construction~\ref{orders}, we split through order $q$. For
finite $q$, the resulting blocks take the form
\begin{equation}\label{jet}
 C_a(\rho)=f_a(\rho)I+\rho^{q+1}Z_a(\rho)
 \quad\text{with}\quad \deg f_a\le q ,
\end{equation}
while for $q=\infty$ we keep the final analytic scalar blocks
without any remainder. Here and below, $a$ indexes the resulting
blocks, selecting a single representative from each conjugate
pair when forming the list in \eqref{program}. Distinct blocks
have distinct complex functions $f_a$ (since their first
separation occurs at an order retained in $f_a$), although their
real parts $b_a$ may coincide. Choose analytic frames $L_a(\rho)$
in the full space with coordinate maps $W_a(\rho)$ annihilating
all other blocks and the fast cluster, taking real frames on real
blocks. With $d_a=b_a'(0)$, define
\begin{equation}\label{jetmean}
 H_a=W_a(0)\av M L_a(0)-\kappa d_a^{-(q+1)} Z_a(0),
\end{equation}
omitting the second term when $q=\infty$. A change of frame
conjugates both terms by the same matrix at zero.

In \eqref{program} take one entry for each $a$ and each
distinct $c\in\Re\spec H_a$, setting $\alpha_{a,c}=\beta_{a,c}=c$.
Use $r_a=b_a^{-1}$ near zero to compute $\mathcal V$ and
$\tau$ as in Definition~\ref{position}(2). At finite $q$ the
coefficient of order $q+1$ in the inverse of the polynomial
$b_a$ enters the translation $\tau$. The matrix coefficient
of that order in the original block has already entered
\eqref{jetmean}.

\begin{main}\label{jetoptimal}
Under these assumptions the supremal uniform relative exponent
for unrestricted projections with $\lambda_{\rank P}/h\to1$
is $G_*>0$ from \eqref{program} with the data of \eqref{jetmean}.
We take locally invariant $C^1$ graphs through zero on some
fixed ball with uniformly bounded slopes, for every sufficiently
small $\eps$. The upper bound applies to germs with the
bounds at zero, also on arbitrary sequences if $M$ is constant.
Every strictly smaller positive exponent is realizable with
\eqref{core}, \eqref{stage}, \eqref{tworates} and \eqref{track}.
\end{main}

\begin{proof}
We use the reference operator \eqref{exactsplit} with \eqref{jet}
in place of \eqref{ordered}. The change on $j\le J_0h$ has
norm bounded by $C_{J_0}s_{q+1}(h)$ for finite $q$ and
vanishes for $q=\infty$. The proof of Theorem~\ref{subcritical}(2)
therefore gives the matrix test with a bounded change in
the ordered rates. For necessity the band reference is
$\Lambda=\lambda_{\rank P}^r$. For sufficiency we may choose
a reference with $\Lambda/h\to1$. In either case we require
$|\lambda-\Lambda|\le C_0$. In a fixed band at block $a$ we
have $j/h\to1/d_a$. Thus the diagonal block of
$G_\eps+\av M$ in wave coordinates tends to $H_a$, since
$\eps^q j^{q+1}\to\kappa d_a^{-(q+1)}$ for finite $q$.

We first decouple distinct blocks sharing a single wave vector,
and then prove the lower and upper bounds.

\stp{1}{Different blocks on one wave}
For any two distinct blocks $a\ne a'$ supported on the same band
wave, we have
\begin{equation}\label{diverge}
 \eps^{-1}|f_a(\eps j)-f_{a'}(\eps j)|\to\infty .
\end{equation}
Indeed the first nonzero Taylor order $k$ of $f_a-f_{a'}$
has $s_k(h)\to\infty$. This includes nonreal conjugates.
The real parts after division by $\eps$ differ by at most
$2L$, so the imaginary separation diverges. On each wave
write the mean band matrix as $D_0+B_0$, with diagonal blocks
$\zeta_a I=-f_a(\eps j)I/\eps$ in $D_0$ and $B_0$ uniformly
bounded. Let $O$ be the off-diagonal part of $B_0$. Take
$U_{aa}=0$ and $U_{aa'}=-O_{aa'}/(\zeta_a-\zeta_{a'})$
for $a\ne a'$. Thus $[D_0,U]=-O$ and $\nm U=o(1)$. We obtain
\[
 (I+U)^{-1}(D_0+B_0)(I+U)
 =D_0+B_0-O+(I+U)^{-1}\big(B_0U-U(B_0-O)\big).
\]
By the bounded frames, fixed component dimension, and wave
orthogonality, the final term has norm $o(1)$ over the entire
band, and the similarity preserves complex conjugation symmetry.

\stp{2}{Realization}
Lemma~\ref{dense} and the
\hyperlink{finiteprogram}{finite optimization for a given rational space}
of Section~\ref{sec:arithmetic} apply to this list. At finite
$q$ only the coefficients through order $q+1$ of the inverse
curves are needed for the position data. For algebraic input
these follow by inverting polynomials with algebraic coefficients.
At $q=\infty$ we use the
\hyperlink{finitejets}{determinant bound on the order of vanishing}
in that section. Since $v_1$ is strictly positive, choosing a
corrected level between neighboring rates as in the lower
bound for Theorem~\ref{optimal} gives $G_*>0$.

Fix $0<\beta<G_*$. We center a trial gap of length greater
than $\beta$ at zero and realize it with strict margin as in
the lower bound for Theorem~\ref{optimal}. We also require
separation between groups of equal leading speed as in Step~1
of Theorem~\ref{subcritical}(3). Although two entries of
$v_1$ agree in that case, the corresponding entries of a
general vector in $\mathcal V$ may differ because of higher
orders. We therefore impose the extra congruences using
increments in $V_{v_1}\subset\mathcal V$ in Lemma~\ref{crt}.
Its integer lattice lies in that of $\mathcal V$, so we may
use the resulting increment as a residue in the larger lattice
in Lemma~\ref{dense}. Further multiples of the modulus preserve
each center modulo every prime square in the test, hence
also their differences and all the congruences.

After the similarity of Step~1, \eqref{sap} shows that the
actual band matrix differs from the direct sum of the blocks
$-f_a(\eps j)I/\eps+H_a$ by at most $C(1+b_0)^{-3/2}+o(1)$. By
\eqref{taylor}, for $L$ large enough to include the endpoints
and their successors, the direct sum shifted by $\Lambda$ has
all real parts at distance at least $d_2>\beta/2$ from zero.
Fix $\beta/2<d<d_1<d_2$. The fixed Jordan forms of $H_a$ give
\eqref{exp} for the direct sum at rate $d_1$. For a prescribed
jump use the weight $e^{d|t|}$ as in \eqref{green}. Writing
$E_b$ for the matrix error, the source $E_b z$ contributes
at most
\[
 \frac{C\nm{E_b}}{d_1-d}\,|z|_d
\]
in the weighted norm. We thus have a contraction for large
$b_0$ and then small $\eps$. The decaying solutions for all
jumps give \eqref{exp} at $d$ as in Theorem~\ref{A}(1), also
after reversing the bounded change of coordinates. The
required bounds can be fixed before $L,b_0$.

For the actual test take $P$ orthogonal onto $VE$. All of $E$
lies inside the continued slow cluster on $j=O(h)$, and
all slow modes on $j\le c h$ lie in $X_\ell$ for small
fixed $c>0$. This gives \eqref{lift} and \eqref{core}.
The endpoint counts give $\lambda_{\rank P}/h\to1$ as in
Theorem~\ref{subcritical}(3). We apply the
\hyperlink{oneband}{one-band sufficient condition} with the
replacements of Theorem~\ref{subcritical}(2) and
$\lambda=\Lambda$. The shift bound thus holds with zero
offset independently of $L$.

\stp{3}{Upper bound}
For a proposed exponent $\beta>0$ use the necessary test at
$\Lambda=\lambda_{\rank P}^r$ with $0<d<\beta/2$. For each
entry $(a,c)$ we will bracket $\lambda$ by adjacent corrected
rates $b_a(\eps j)/\eps-c$. Since $|\lambda-\Lambda|\le C_0$
independently of $L$, we can fix the band wide enough to
contain all such neighbors by \eqref{three} and the slope bounds.

For nonconstant $M$ we refine the choice of waves in
Lemma~\ref{goodwaves}. Write $j=4^b j_0$ with $4\nmid j_0$.
As there, first make $j_0\to\infty$ uniformly on band
energies. Pass to a subsequence such that for every ordered
pair of centers $x_a^\eps=r_a(\eps\Lambda)/\eps$ the ratio
\[
 \frac{x_{a'}^\eps-x_a^\eps}{2\sqrt{x_a^\eps}}
\]
converges in the extended real line. Choose a limiting unit
direction $\omega$ such that $\omega\cdot h'$ avoids every finite
limit for every nonzero $h'\in\Z^3$. This excludes only
countably many sets of surface measure zero. By the cap
argument in Lemma~\ref{goodwaves} we can now choose the
waves with $k/|k|\to\omega$. If $|k|^2=x_a^\eps+O_L(1)$,
then for each fixed $h'\ne0$,
\[
 \frac{|k+h'|^2-x_{a'}^\eps}{2\sqrt{x_a^\eps}}
 =\omega\cdot h'-\frac{x_{a'}^\eps-x_a^\eps}{2\sqrt{x_a^\eps}}+o(1).
\]
Thus the shifted wave leaves every band, also when the centers
differ by order $\sqrt h$.

Consequently the column coupling $k$ to other waves has norm
$o(1)$ as in Lemma~\ref{quasi}. For constant $M$ it vanishes
and we can use arbitrary sequences. By Step~1 an eigenvector
of $H_a$ at $\mu$ gives, after the change of coordinates,
an approximate eigenvector of the shifted band matrix at
$\lambda-f_a(\eps j)/\eps+\mu$ with residual $o(1)$. Thus
\eqref{forbid} holds for each entry by the two exponential
bounds. The adjacent corrected rates bracketing $\lambda$
give a common gap at least $2d-o(1)$. Applying \eqref{taylor}
and \eqref{realposition} as in Theorem~\ref{optimal} gives
$G_*\ge2d$. Letting $d\uparrow\beta/2$ proves the upper bound.
\end{proof}

\subsection{How the admissible scales depend on the pencil}
An obstruction to all growing subcritical ranks can coexist
with attainment at every sufficiently small fixed positive
level. For instance, let $l=m=2$, write $E_{ij}$ for matrix
units and take
\[
 D=\begin{pmatrix}I&c I\\ c I&I\end{pmatrix},\qquad
 A=I-\alpha E_{21},\qquad H=h E_{12}
\]
with fixed $0<c<1$ and sufficiently small $\alpha,h>0$. Stability
\eqref{stable} persists from $\alpha=h=0$ by \eqref{slow},
compactness away from zero, and the large-radius bound. Here
$S=I+chE_{12}$ is defective, ruling out any unbounded subcritical
rank under uniform domination and bounded slopes through zero.
Yet the slow eigenvalues form a simple conjugate pair at
small positive radii. Indeed, the fast row in \eqref{slow}
gives $A(L_s)_u'(0)=HS-H-cI$. Since $H^2=0$,
\[
 S'(0)=-c^2 A^{-1},\qquad
 (\operatorname{tr} S(\rho))^2-4\det S(\rho)
       =-4c^3 h\alpha\rho+O(\rho^2).
\]
The scaled real part $\rho\operatorname{tr}S(\rho)/2$ has
derivative $1$ at zero, and $V$ is invertible on the entire
slow cluster. By stability away from zero every sufficiently
small positive level is regular with a single crossing. Thus
Theorem~\ref{exists} applies. The complex coordinate space
has dimension one, and a single inverse curve with nonzero
derivative satisfies Definition~\ref{position}(1). By
Theorem~\ref{optimal} the supremal exponent at each such
level is three times the derivative of the scaled real part
at the crossing.

\hd{Realization of every order}
We next construct systems in which the subcritical bound
also controls the rank over all possible limiting levels.
The growth laws can differ even for the same reduced heat
equation.

Fix an integer $p\ge1$, put $\ell=\max(1,p-1)$ and $b=p-\ell$,
and pick any integer $r\ge\ell$. Consider two copies of a path
with vertices $0,\ldots,r$, where vertex $0$ is slow in each copy
and all remaining vertices are fast. Let $D_0$ have diagonal
entries $1$ and adjacent off-diagonal entries $c\in(0,1/2)$,
with all other entries zero. Then $D_0\ge(1-2c)I>0$.
Writing $e_i$ for coordinate vectors, define
\begin{equation}\label{path}
 B_0(\rho)=I-e_0 e_0^{\mathsf T}+\rho D_0,\qquad
 B(\rho)=\begin{pmatrix}B_0(\rho)&e_\ell e_b^{\mathsf T}\\
                         0&B_0(\rho)\end{pmatrix}.
\end{equation}
After grouping fast and slow coordinates, this has the form
\eqref{maps} with all fast eigenvalues at $\rho=0$ equal to $1$.
For $p\ge2$ we have $H=0$ and $S=I$. For $p=1$ the coupling
is from the second slow component into the first fast component,
giving $S=I-cE_{12}$ in path order. Since $B_0(\rho)>0$ for
$\rho>0$ and $B$ is block triangular, \eqref{stable} holds for
every $p$. Figure~\ref{fig:chain} shows the unit entry from
vertex $b$ of the lower path to vertex $\ell$ of the upper
path for $r=3$. Circles mark the slow vertices. We compute the
induced off-diagonal entry $g$ and its effect on the rank.

\input{paths}

The lowest eigenvalue $a(\rho)$ of $B_0(\rho)$ is simple
at zero. For $\rho>0$ it is simple because the row recurrence
determines an eigenvector $w$ from its first entry. Normalize
$w_0=1$. Solve the fast rows near zero by the Neumann series
for the inverse of $I+\rho(D_0)_{ff}-a(\rho)I$. The source
at vertex $1$ is $-c\rho$, and the first term reaching vertex
$i$ from there uses $i-1$ off-diagonal steps. Hence
\[
 w_i=(-c\rho)^i+O(\rho^{i+1}),\qquad 1\le i\le r .
\]
For the frame $(w,0),(z,w)$ we require
$(B_0-aI)z=g w-e_\ell w_b$ with $z\perp w$. Orthogonality
of the right side to $w$ determines $g$, and the restricted
inverse is analytic near zero by simplicity. In this frame
the slow block of \eqref{path} and its off-diagonal entry are
\[
 \begin{pmatrix}a&g\\0&a\end{pmatrix},\qquad
 g=w_\ell w_b/|w|^2=(-c\rho)^p+O(\rho^{p+1}) .
\]
Thus Construction~\ref{orders} records precisely $p$.
Each heavy edge in Figure~\ref{fig:chain} contributes one power
of $\rho$ to $w_\ell w_b$.

For $\rho>0$ replacing $w_i$ by $(-1)^i|w_i|$ cannot increase
the Rayleigh quotient, so it gives the same normalized
eigenvector by simplicity. At a zero entry the recurrence
would then imply vanishing of each neighbor. Thus all entries
are nonzero and $g(\rho)\ne0$. The Rayleigh principle gives
strict increase of $a(\rho)$ from zero to infinity and
a lower bound $1+(1-2c)\rho$ on every other eigenvalue of
$B_0(\rho)$. At any level $0<\theta\le1$ we may therefore
approach $a(\rho)=\theta$ from below along strict radii.
The bound in \eqref{strictbounds} on the retained block would
pass to a nontrivial Jordan block at equality, which is
impossible. Theorem~\ref{necessaryfast} excludes larger levels.

It follows that for $p=1$ no unbounded rank is attainable under
bounded slopes and uniform domination through zero, while for
$p\ge2$ the sharp order of the largest attainable rank is
\begin{equation}\label{pathrank}
 n=O\big(\eps^{-3(p-1)/(2p)}\big).
\end{equation}
Indeed, by Theorem~\ref{necessaryfast} and the count, along
any sequence of such graphs with $n\to\infty$ the scaled
ordered rates stay bounded. Since no positive limit point
is possible, Theorem~\ref{subcritical}(1) and \eqref{subcount}
give the asserted restriction. Conversely, for $p\ge2$ and
any prescribed $\alpha>0$ take $h=C\eps^{-(p-1)/p}$ with
$(8\pi/3)C^{3/2}=\alpha$. By Theorem~\ref{subcritical}(3)
and \eqref{subcount} we obtain
$\eps^{3(p-1)/(2p)}n\to\alpha$ with uniform positive domination
and tracking for every $F$ of \eqref{pde}. The constants and
chart radius may depend on $\alpha$.

For fixed $r$ the characteristic polynomial in \eqref{path}
is independent of the coupling position. The two systems in
Figure~\ref{fig:chain} have identical $D$, $S$ and eigenvalues
at every radius.

\hd{Effect on the relative exponent}
For $p=2$, $r=1$ in \eqref{path}, let the derivative of the
slow reaction in the slow variables at zero be $-E_{21}$,
with all other entries of $M$ zero. Any smooth terms vanishing
to second order may be added. On the scales $h$ of
Theorem~\ref{jetoptimal} suppose $\eps h(\eps)^2\to\kappa$
with $0\le2c\sqrt\kappa\le1$. The supremal relative exponent
is then
\begin{equation}\label{jetrate}
 3-2c\sqrt\kappa .
\end{equation}
Indeed, $q=1$. Order the fast vertices upper path first and
then lower, as for the two slow vertices. Then $A=I+E_{12}$
and \eqref{slow} gives $S'(0)=-c^2 A^{-1}$. The single
corrected matrix in \eqref{jetmean} is
\[
 -E_{21}+\kappa c^2(I-E_{12}),
\]
with eigenvalues $\kappa c^2\pm c\sqrt\kappa$. At $\kappa=0$,
there is a single distinct real part and the maximal gap $3$ is
attained at $110$ since $e(110)=113$. For $\kappa>0$ there
are two entries with identical centers since $b(\rho)=\rho$
in \eqref{jet}. Cutting both at $110$ gives a gap of length
\eqref{jetrate}. A common gap greater than two requires a
gap of three in each list. By \eqref{three} every such gap
starts at $6\bmod8$, since two consecutive missing numbers
must have residues $7,0$. Distinct starts therefore differ
by at least eight, so their intervals cannot overlap after a
relative shift of at most one. This proves the upper bound
and hence \eqref{jetrate} by Theorem~\ref{jetoptimal}.

%% file: paths.tex
\begin{figure}[tbp]
\centering
\begin{tikzpicture}[study]
\foreach \offset/\target/\ord/\power in {0/1/2/{3/4},77/3/4/{9/8}} {
 \begin{scope}[shift={(\offset,0)}]
  \node[head] at (30,40) {Order $\ord$};
  \foreach \y/\last in {28/\target,6/1} {
    \draw[ink!60,line width=.55pt] (0,\y)--(60,\y);
    \draw[sea,line width=1.45pt] (0,\y)--(20*\last,\y);
    \draw[sea,fill=sea!8,line width=.85pt] (0,\y) circle (3.3);
    \node at (0,\y) {$0$};
    \foreach \i in {1,2,3} {
      \draw[ink,line width=.7pt,fill=white] (20*\i-3,\y-3) rectangle (20*\i+3,\y+3);
      \node at (20*\i,\y) {$\i$};}
  }
  \draw[fire,line width=1pt,->] (20,9.35)--(20*\target,24.6)
   node[midway,above left] {$1$};
  \node[anchor=north] at (30,0)
         {$g\sim c^{\ord}\rho^{\ord},\qquad n\asymp\eps^{-\power}$};
 \end{scope}
}
\end{tikzpicture}
\caption{Both panels use the same diffusion matrix $D$.
Moving the unit entry in \eqref{path} (arrow) changes
the number of heavy edges from two to four and the sharp
exponent of $\eps^{-1}$ in the rank from $3/4$ to $9/8$.}\label{fig:chain}
\end{figure}

%% file: recovery.tex
\section{Optimal slopes and the block-diagonal limit}\label{sec:recovery}
The bounds for the inverse of $V$ on strict sublevel spaces
determine an infimum of local slopes at a prescribed relative
exponent. We compute it in the physical coordinates and compare
the results with those for separate diffusion blocks.

\subsection{What is lost by projection onto the slow variables}
For a constant real matrix $Z$ with $l+m$ columns, define
\begin{equation}\label{cost}
 \mathcal C_\theta(Z)=
 \sup_{\rho\ {\rm strict}}\ \sup_{0\ne w\in E_\theta^<(\rho)}
          \frac{|Zw|}{|Vw|}\quad(\theta>0),\qquad
 \mathcal C_0(Z)=\nm{ZK},
\end{equation}
ignoring empty subspaces. We can take $Z=I$, the fast row
$(I,0)$, or $Z=Y$ for the error relative to the critical lift
of the actual slow field. The ratio tests all combinations of
retained directions at a given wave.

\begin{prop}\label{slope}
Under the hypotheses and scales of Theorem~\ref{optimal},
fix $0<\beta<G_{\rm s}$ and allow unrestricted projections.
Then
\begin{equation}\label{minimum}
 \inf\ \limsup_{\eps\to0}\ \sup_{p\in P B_R}\nm{Z\D\Gamma(p)}
       =\mathcal C_\theta(Z)
\end{equation}
over the families in that theorem with relative exponent $\beta$.
The radius may depend on the accuracy. The same conclusion holds
for whole cuts if $0<\beta<G_{\rm w}$, and on the scales
of Theorem~\ref{jetoptimal} for unrestricted projections
if $0<\beta<G_*$.

For the attainable scales of Theorem~\ref{attained}(2) or
Theorem~\ref{subcritical}(3), \eqref{minimum} also holds
over unrestricted projections if one requires some uniform
positive relative exponent, allowed to vary between families.
\end{prop}
\begin{proof}
For $\theta>0$ and a strict radius $\rho$, take a normalized
wave carrying a vector $w\in E_\theta^<(\rho)$ along
$\eps j\to\rho$. By \eqref{distance} there are tangent
vectors $g$ at zero approaching these waves. Since
$g=\D\Gamma(0)PVg$ and $P$ is orthogonal,
\[
 \nm{Zg}\le \nm{Z\D\Gamma(0)}\nm{Vg}.
\]
Passing to the limit gives the lower bound. At $\theta=0$ each
constant mode $Kv$ eventually belongs to $X_\ell$ for every
fixed $L$. By \eqref{closeplanes} its distance to the tangent
is at most $C\nm{Kv}/L$ with $C$ independent of $L$. Taking
$\eps\to0$ and then $L\to\infty$ gives the lower bound $\nm{ZK}$.
For Theorems~\ref{subcritical} and~\ref{jetoptimal} use
\eqref{closeplanes} for the bounded replacements
\eqref{exactsplit} and \eqref{jet}, which do not change the
constant Fourier modes.

For the upper bound in Theorem~\ref{optimal} use its
constructions, with $VJ=I$ on $\ran P$. At a positive level
no retained radii escape to infinity. A limit of unit
retained component vectors at a strict radius belongs to
$E_\theta^<$ there by spectral continuity. At a crossing
it belongs to the sum including the full crossing group, a
one-sided limit of strict subspaces by regularity. At level
zero all retained directions approach $\ran K$ by \eqref{slow}.
Compactness, \eqref{angle} and wave orthogonality thus give
$\limsup\nm{ZJ}\le\mathcal C_\theta(Z)$. By \eqref{stage}
the extra cost is at most $\nm Z\eta$ for arbitrarily small
$\eta>0$.

For Theorem~\ref{attained}(2), \eqref{room} places the
retained space at every wave inside the strictly lower
principal space at $\theta$. The bound in \eqref{cost}
extends to this space even at equality radii by continuing
the strictly lower group alone. For
Theorems~\ref{subcritical}(3) and~\ref{jetoptimal}, all retained
modes lie in the continued slow cluster with $\rho\to0$
uniformly. Thus the same upper estimate follows, also for a
band subspace coupling waves, by applying the bound at each wave
and summing squares. In each construction the splitting bounds
can be fixed before choosing the slope tolerance in
Proposition~\ref{build}. For Theorem~\ref{jetoptimal} we keep
the specified $\beta$ throughout.
\end{proof}

For example, let $Z$ extract the fast components in
\eqref{vertical}. At $0<\theta<1$ the only retained branch
has scaled eigenvalue $b(\rho)=\rho$ by \eqref{vanish}, so
the principal decay rate in physical time is
$b(\rho)/\eps=j=|k|^2$. The ratio of fast to slow lengths
along this eigenline is $(2-\rho)/(1-\rho)$ for
$0\le\rho<\theta$. Its supremum, hence the infimum in
\eqref{minimum}, equals $1+(1-\theta)^{-1}$. This slope
bound diverges as $\theta\uparrow1$ despite the linear
dispersion law.

\subsection{Recovery for separate diffusion blocks}
Now specialize to $D=\diag(D_f,S)$ with both blocks
symmetric positive definite. Let $s_i$ be the distinct
eigenvalues of $S$, $E_i$ their eigenspaces and $\Pi_i$ the
orthogonal projections onto $E_i$. Assume
\begin{equation}\label{fastbound}
 0\le\theta<a_f:=\inf_{\rho\ge0}\min\Re\spec(A+\rho D_f).
\end{equation}
This tests the fast matrix at all frequencies. The scaled
decay matrix is block upper triangular,
\[
 B(\rho)=
 \begin{pmatrix}A+\rho D_f&-AH\\0&\rho S\end{pmatrix}.
\]
At energy $j$ the slow principal rate in physical time is
$s_i j$. The corresponding scaled eigenvalue is
$\eps s_i j=s_i\rho$. For $s_i\rho<a_f$ the right lift
and left coordinates in \eqref{frames} are
\begin{equation}\label{tri}
 L_i(\rho)v=\binom{K_i(\rho)v}{v},\qquad
 K_i(\rho)=(A+\rho D_f-s_i\rho I)^{-1}AH|_{E_i},
 \qquad W_i=\Pi_i V .
\end{equation}
Indeed, the first row requires
$(A+\rho D_f-s_i\rho I)K_i=AH|_{E_i}$. The second gives
$W_i B(\rho)=s_i\rho W_i$, and $W_i L_i=I$ on $E_i$.
In \cite[(1.2)]{LuClusters} the argument of the response
is the scaled rate $\eps s_i j=s_i\rho$. Every level in
\eqref{fastbound} is regular and satisfies \eqref{angle},
since the slow eigenspaces project onto the distinct
orthogonal summands $E_i$. The inverse curves are
$r_i(t)=t/s_i$. With $g=VF$, the mean \eqref{mean} becomes
\begin{equation}\label{blockmean}
 M_i(v)=\Pi_i\av{g_v(x,Kv)|_{E_i}
                +g_u(x,Kv)K_i(\theta/s_i)} .
\end{equation}
Here $K_i(0)=H|_{E_i}$. Using this value at a positive
level can change the test.

For comparison with \cite[Theorems A--C]{LuClusters} take
the singular fast reaction there to be $-A(u-Hv)$ and the
branch to be $Hv$. The order-one fast term there, linear in
$u$ with coefficients depending on $x$, is included in $F$.
We restrict the comparison to these common hypotheses.
Suppose $P$ commutes with $-S\Delta$. Write $\Lambda_P$ for
the largest retained slow rate and $\tau_P$ for the smallest
omitted slow rate. Assume $\Lambda_P\to\infty$ and
$\eps\Lambda_P\to\theta<a_f$. Call the cuts \emph{balanced}
if $\Lambda_P-\tau_P=O(1)$.

We first show that \eqref{dom} and bounded slopes at zero
require balance. Suppose $\tau_P\le\Lambda_P$. In the
tangent coordinates the generator is $S\Delta|_{\ran P}+O(1)$
since $P$ commutes with the diffusion and the remaining
slow forcing is bounded. For the quotient subtract the
tangent lift of the projected variation. In the resulting
representative $(X,Z)$ with $PZ=0$ the slow equation is
\[
 \dot Z=S\Delta Z+(I-P-L_{\rm om} P)\D g(x,0)(X,Z),
\]
where $L_{\rm om}=(I-P)V\D\Gamma(0)$ is the omitted slow row of
the tangent lift. The vertical and quotient norms are
uniformly equivalent by the slope bound.

Take a unit vector in $\ran P\cap\ker(-S\Delta-\Lambda_P I)$.
It may combine several Fourier waves. By the integral equation
its backward tangent evolution in coordinates differs from the
free evolution by at most $Ct e^{(\Lambda_P+C)t}$. Thus at
all sufficiently small times the inverse tangent norm is at
least $ce^{\Lambda_P t}$, and \eqref{dom} bounds the quotient
norm by $Ce^{-\Lambda_P t}$. Start the vertical representative
at $(0,Z_0)$ with $Z_0$ a unit vector in
$\ker P\cap\ker(-S\Delta-\tau_P I)$. Since the omitted
heat semigroup has norm $e^{-\tau_P t}$ and
$\tau_P\le\Lambda_P$, we have
\[
 \nm{Z(t)-e^{-\tau_P t}Z_0}
 \le C\int_0^t e^{-\tau_P(t-s)}e^{-\Lambda_P s}\di s
 \le Ct e^{-\tau_P t}.
\]
For fixed small $t>0$ this yields
$\tfrac12 e^{-\tau_P t}\le\nm{Z(t)}\le C e^{-\Lambda_P t}$,
which bounds $\Lambda_P-\tau_P$ from above.
If $\tau_P>\Lambda_P$, the next energy for a speed realizing
$\Lambda_P$ bounds the gap by \eqref{three}.

By balance $\Lambda_P=\lambda_{\rank P}+O(1)$. Indeed,
the fast rates exceed the cut, every slow rate strictly
below $\tau_P$ is kept, and the last retained rate is
$\Lambda_P$. We can therefore take $\Lambda_P$ as the
band reference in Theorem~\ref{A}. Lemma~\ref{fulldich}
gives a shift with $|\lambda-\Lambda_P|=O(1)$, and
\eqref{green}--\eqref{closeplanes} apply to the band about
$\Lambda_P$. In coordinates \eqref{tri} the operator
\eqref{matrix} on this band equals
\begin{equation}\label{oldband}
 S\Delta|_b+
 P_b^S\diag_i\Big[\Pi_i\big(g_v(x,0)|_{E_i}
             +g_u(x,0)K_i(\eps\Lambda_P/s_i)\big)\Big]\big|_b
 +o(1),
\end{equation}
where $P_b^S$ projects onto slow diffusion rates within
distance $L$ of $\Lambda_P$. Indeed, the frames vary by
$O(\eps L)$ there and the coupling between distinct speeds
is $o(1)$ by \eqref{sap}, since the corresponding wave
numbers differ by order $\sqrt{\Lambda_P}$. For sufficiently
large fixed $L$, balance ensures that all lower slow spaces
are kept. Since $P$ preserves each slow rate space,
\eqref{lift} requires a bijection
\[
 P:\ran R_+^S\longrightarrow P\ran P_b^S
\]
with uniformly bounded inverse, where $R_+^S$ denotes $R_+$
in slow coordinates \eqref{tri}. This is the band restriction
in \cite[Definition 2.2]{LuClusters}. The $o(1)$ perturbation
in \eqref{oldband} preserves \eqref{exp} with any strict loss
$0<d'<d$. Indeed, the jump construction in Step~2 of
Theorem~\ref{jetoptimal} has contraction bound $o(1)/(d-d')$,
so the one-sided values for unit jumps change by $o(1)$.
This also preserves \eqref{lift} by the argument after
\eqref{closeplanes}. Thus the reduction includes bands with
coupled waves.

For either list of length $p$ in \eqref{program}, put
$v=(1/s_i)_i$ with repetitions as needed. Although
$\mathcal V=V_v$ can strictly contain $\R v$, we may set
$x=0$ in the supremum. Indeed, fix $\mathbf n$ and $x\in V_v$.
Choose a power of two deciding all the gaps, then a modulus
$M$ and residue $w\in V_v\cap\Z^p$ from Lemma~\ref{crt}
preserving the gaps and imposing the required separation.
Write $x=Uy$ in the lattice basis used for the
\hyperlink{waiting}{bounded waiting time}. Translating the
torus target by $y$, for each $\sigma>0$ we find $t$ within
a bounded wait of any large target and
$z\in w+M(V_v\cap\Z^p)$ with $|tv-x-z|_\infty<\sigma$.
Then $\mathbf n+z$ has positive entries with the same gaps and
\[
 G(\mathbf n+z,0)=G(\mathbf n+z,tv)
                 =G(\mathbf n,x)+O(|tv-x-z|).
\]
Thus with any strict loss below a positive optimum we can
keep the displacement of the target rate bounded. Writing
$s_a$ for the speed of entry $a$ and counting the original
eigenspaces $E_i$ for balanced cuts, we obtain
\[
 \begin{aligned}
 G_*&=\sup_{\mathbf n}
 \big[\min_a\{s_a e(n_a)-\beta_a\}
             -\max_a\{s_a n_a-\alpha_a\}\big],\\
 \rank P&=\frac{4\pi}{3}\Lambda_P^{3/2}
                  \sum_i (\dim E_i)s_i^{-3/2}+O(\Lambda_P).
 \end{aligned}
\]
For $S=I$ the whole cut has just one summand. At fixed
$\theta$, with $M_1(v)$ as in \eqref{blockmean}, the largest
gap $e(110)-110=3$ gives
\[
 G_{\rm w}=3-\big(\max\Re\spec M_1(0)-\min\Re\spec M_1(0)\big),
\]
where $v=0$ is the field and the lift is still $K_1(\theta)$.
Setting the level $\theta=0$ replaces that lift by $H$.
At a gap of three Theorem~\ref{ball} subtracts from three the
supremum over $\nm v\le R_{\mathrm{out}}$ of
\[
 \lambda_{\max}(\sym M_1(v))-\lambda_{\min}(\sym M_1(v))
\]
in the chosen metric, with both extrema evaluated at the same
field $v$, matching \cite[Theorem A]{LuScalar}.

On a compact interval of ratios $\eps\Lambda_P$ satisfying
\eqref{fastbound} with a common strict margin in the
prescribed-ball test, use the actual ratio in \eqref{blockmean}.
For $S=I$ we can take the progression from Lemma~\ref{crt}
with $M_0=128$ and seed $110$. At a fixed cut the band indices
are independent of $\eps$. The lifts depend smoothly on $\eps$
by \eqref{tri}, and the estimates are uniform by compactness.
The mixture differs from $B_*$
only for bounded band arguments. Proposition~\ref{joint}
therefore gives joint $C^1$ dependence for positive parameters.
The argument applies also at several speeds with one summand
per speed, a uniform margin and the required wave separation.

For the fast row \eqref{cost} uses the joint norm of the
columns $K_i(\rho)$ with $s_i\rho<\theta$, including one-sided
limits, and gives $\nm H$ at level zero. Subtract the columns
of a constant matrix $C_0$ to compare the fast row with $C_0p$,
as in \cite[Theorem E]{LuClusters} under the common hypotheses
with commuting $P$. Indeed, balance ensures that the strictly
lower slow directions used in Proposition~\ref{slope} are
eventually retained, including constants at level zero.
Thus $PVg-Vg\to0$ on the approximating tangents. For the
upper bound the selected lifts satisfy $VJp=p$, and the
selected cuts in Theorem~\ref{optimal} commute with $-S\Delta$.

For comparison with \cite[Theorem 4.2]{LuClusters}, balance
gives \eqref{core} and $a_P(2)\asymp\Lambda_P^{-1}$.
Tracking follows from \eqref{track} under the interior and
small-error hypotheses of Proposition~\ref{res:track}. The
$H^2$ graph estimates follow from \eqref{response} and
\eqref{grapherror}. On the flow domain of
Theorem~\ref{limits}(2), take $z_0=\Gamma(Pv_0)$. Since
$VU_\eps(t)=E_0(t)V$ and $P$ commutes with $E_0(t)$,
\[
 PVL(t)=E_0(t)(PVz_0-Pv_0)=0.
\]
Thus \eqref{interior} reduces to
$\sup_{0\le t\le T}\nm{P\Phi_0(t)v_0}\le r<R$. This includes
the earlier interior sets where the full reduced flow stays
in a smaller ball. Projecting \eqref{comp} gives
\[
 |\Phi_P(t)P-P\Phi_0(t)|_{1,4}\le C_T(\eps+\Lambda_P^{-1}),
\]
and the remaining bounds are \eqref{weakflow} and
\eqref{strongflow}, with $e^{-\tau_P t}$ in place of the
first fraction by the omitted slow spectrum. For the full
flow of Proposition~\ref{flow} with $Vz_0=v_0$ and
$V\D z_0=\D v_0$, the slow layer and its first variation
vanish, giving an $O(\eps)$ slow error in $H^4$.

The bounds on retained inputs in
\cite[Theorem 13.1]{LuClusters} correspond to \eqref{defect},
\eqref{matched}, and \eqref{sharpinput}--\eqref{sharp} under
their respective hypotheses, where $YDK\ne0$ reduces to
$D_fH-HS\ne0$. For the reconstruction in
\cite[Proposition 13.2]{LuClusters} fix $\sigma_0>0$ with
$(1+\sigma_0)\theta<q<a_f$. On slow rates through
$(1+\sigma_0)\Lambda_P$ the fast row of $\LL_{\eps,q}$ then
uses exactly the columns \eqref{tri} for small $\eps$.
In \eqref{response} we may truncate the actual slow input
$V\Gamma$ there at cost $O(1/\Lambda_P)$ in $|\cdot|_{1,4}$.
Indeed above this rate the slow equation has no band term.
Past integration as in Proposition~\ref{profile} costs
$C/(\sigma_0\Lambda_P-C)$ for the source and first variation.
This gives the earlier reconstruction to any fixed tolerance.

Finally, for graphs from Theorem~\ref{ball} with one summand per
speed, $0<\eta\le1$, and sufficiently small parameters, we also
have on the same flow domain
\[
 |\Gamma\Phi_P(t)P-\LL_{\eps,q}P\Phi_0(t)|_{1,4}
       \le C_T(\eta+\delta_P).
\]
Indeed, \eqref{stage} and $VJ=I$ yield
$|V\Gamma-I|_{1,4}\le(1+R)\eta$ on $P B_R$. Taking $\eps$
small enough that the $H^4$ error in \eqref{response} is at
most $\eta$, we obtain reconstruction from $p$ alone with
error $O(\eta)$. Composition with the graph flow preserves
this order by the projected flow estimate and the uniform
bound on first variations. Applying the bounded lift to
the projected flow error adds $O_T(\delta_P)$.

\subsection{Dependence on cross diffusion and scope}
Under small perturbations of a block-diagonal $D$ with
simple slow speeds and a strict bound \eqref{fastbound},
the individual crossings, their slopes, the frames and the
means continue smoothly. They converge to the expressions
in \eqref{tri}--\eqref{blockmean} by the contour formula
and the implicit function theorem at simple crossings, using
\eqref{slow} at zero. For positive levels the leading rank
coefficient converges by \eqref{count}, since there are
only finitely many exceptional radii at the limiting level.
At zero the coefficient in \eqref{subcount} is continuous
in the speeds.

The optimal gap after selection need not converge. In
\eqref{curved} replace both cross entries $1/2$ by $c$,
$0<|c|<1$. The second coefficient of $r_1$ is then $c^2$.
At $h=\eps^{-3/5}$ the first two Taylor scales diverge and
the third tends to zero. The first two vectors span $\R^2$
for each such $c$, giving exponent supremum three, whereas
$c=0$ gives two. Thus setting the cross block to zero and
optimizing along growing ranks need not commute.

Our reduction uses constant singular relaxation. A spatially
varying derivative multiplied by $\eps^{-1}$ would already
couple the principal Fourier blocks. At positive levels the
converse in Theorem~\ref{attained} assumes
Definition~\ref{transverse}. At zero the rank criterion is
general under \eqref{stable}, while the rate optimization in
Section~\ref{sec:jet} uses limits of the Taylor scales.
Open questions include characterizing attainable levels
outside the transverse class, optimizing the rate for inverse
curves with nonzero constant integer combinations and deciding
existence without domination beyond the obstructions of
Section~\ref{sec:collision}.

%% file: references.tex
\section*{Use of artificial intelligence}
OpenAI Codex was used extensively to develop and check the
mathematical arguments, search the literature, draft and revise
the manuscript, prepare the figures and perform the reproducibility
checks. Antigravity proposed revisions to the prose, proof
presentation and figures. Codex compared those proposals with
the earlier manuscript and incorporated selected changes.